\def\ExpandedEdition{}
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,tabularx,graphicx,placeins,microtype,needspace,tikz}
\definecolor{holdsH}{RGB}{72,212,118}
\definecolor{unknownH}{gray}{0.80}
\definecolor{failsH}{RGB}{192,50,46}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Ht}{\mathcal H}
\DeclareMathOperator{\Imag}{Im}
\DeclareMathOperator{\Real}{Re}
\newif\ifexpanded %
\ifdefined\ExpandedEdition\expandedtrue\fi %
\ifexpanded %
\newcommand{\QuinticPlace}{Section~\ref{sec:quintic} (Theorem~\ref{thm:second})}
\newcommand{\LeanSentence}{The results for the full family are verified in Lean.}
\newcommand{\LeanFootnotePrefix}{Theorem~\ref{thm:main} and all numbered results outside Section~\ref{sec:quintic} and Appendix~\ref{app:sec4} are proved}
\title{Expanded Version of ``Tur\'an's Hermite strip problem (1967) is resolved: the sharp half-width is $0.90366\ldots$''}
\else %
\newcommand{\QuinticPlace}{The expanded version~\cite{companion}}
\newcommand{\CompanionNote}{Expanded version, with further results~\cite{companion}: \url{https://hexagonmath.org/2611.01105}}
\newcommand{\LeanSentence}{These results are verified in Lean.}
\newcommand{\LeanFootnotePrefix}{Proved}
\title{Tur\'an's Hermite strip problem (1967) is resolved: the sharp half-width is $0.90366\ldots$}
\fi %
\author{Dave Goel}
\date{\small First version: November 17, 2026. This version (5.51): December 4, 2026.}
\begin{document}
\maketitle
\ifexpanded %
\noindent{\small\textbf{NOTE:} This is an expanded version of the more focused article~\cite{companion}: \url{https://hexagonmath.org/2611.01106}}\par\medskip
\fi %
\begin{abstract}
Tur\'an asked whether a single strip $|\Imag z|\le c$ contains a zero of every
polynomial $1+2z+aH_n(z)+bH_m(z)$, where $H_j$ is the $j$th Hermite
polynomial (normalized so that $H_1(z)=2z$), $2\le n<m$, and $a,b$ are arbitrary complex numbers. The
question appeared in Hayman's 1967 collection of research problems. For
trinomials ($b=0$), Makai and Tur\'an proved that such a strip exists, and
Schmeisser found its least half-width, $0.52891952\ldots$, in 1971. For the full family we prove that such a strip exists
and find its least half-width,
$0.903669747226\ldots=(\sqrt3/2)\cosh(\log(1+\sqrt2)/3)$.\ifexpanded\else\footnote{\raggedright\CompanionNote}\fi{}
Only two of these polynomials have no zero in the open strip of this
half-width: a cubic with a triple zero, and the cubic obtained by
conjugating its coefficients $a$ and $b$.
\ifexpanded %
If the index pair $(2,3)$ is excluded, the least half-width is
$0.87004537354988\ldots$, attained by exactly two conjugate quintics.
\else %
For every pair $(n,m)$ other than $(2,3)$, each such polynomial has a
zero in the open strip $|\Imag z|<9/10$.
\fi %
A compactness argument, without computation, shows that some disk
$|z|<R$, and so a strip, contains a zero of every such polynomial; this
alone answers Tur\'an's question, but it gives no value of $R$.
The proof of the exact constant combines analytic bounds with exact
arithmetic certificates for finitely many cases; the analytic bounds
are proved in the paper, and the certificates and the programs that
check them are given in a supplement~\cite{records}.
\LeanSentence\footnote{\raggedright
\LeanFootnotePrefix{} in Lean~4 from Lean's three standard axioms and checks in~\cite{records}, checked with \texttt{lake comparator}, and registered on Palomar ({\scriptsize\url{https://palomar-registry.org/entry?id=PALOMAR-2026-11-28-000091&version=1}});\newline
Lean source: {\scriptsize\url{https://github.com/david44hello/paper_turan-1967-hermite-strip/tree/v5.41/lean}}}
\end{abstract}
\par

\section{Introduction}
Let $H_j$ denote the Hermite polynomials, normalized by $H_0=1$, $H_1=2z$
and $H_{j+1}=2zH_j-2jH_{j-1}$. Tur\'an asked whether the Hermite
expansion of a polynomial has a theory corresponding to the
Landau--Fej\'er--Montel theory of polynomials, in which the lowest
coefficients alone locate some of the zeros, whatever the higher terms
are; see~\cite{mt}. Landau proved the first results of this kind, among them that every
polynomial $1+z+az^n+bz^m$ with $1<n<m$ has a zero of modulus less than
an absolute constant, whatever $a$, $b$, $n$ and $m$
are~\cite[Ch.~IV, \S1]{dieudonne}. The first theorem for Hermite
expansions, due to Makai and
Tur\'an~\cite[Theorem~I]{mt}, states
that there is an absolute constant $A$ such that every trinomial
$1+2z+aH_n(z)$, with $n\ge2$ and $a\in\C$, has a zero in the strip
$|\Imag z|\le A$. Schmeisser~\cite[pp.~147--148]{gs} found the least value of $A$,
$K=0.52891952\ldots$, and showed that it is attained only by
two conjugate cubic trinomials.

Tur\'an asked for the next case. For integers $2\le n<m$ and
$a,b\in\C$ put
\[
 F_{n,m}(z)=1+2z+aH_n(z)+bH_m(z).
\]
\emph{Is there an absolute constant $c$ such that every $F_{n,m}$ has at
least one zero in the strip $|\Imag z|\le c$?} According to the tables of~\cite{hl}, the question first appeared in
Hayman's 1967 collection of research problems~\cite{h67}; it is
Problem~4.6 of the fiftieth anniversary edition~\cite{hl}. Tur\'an
stated it again, as Problem~LXX of~\cite[p.~62]{t74}. In 1975
Szeg\H{o} recorded Schmeisser's theorem and added that ``the
corresponding problems for quadrinomials and more general equations
remain open''~\cite[p.~158]{szego}. The 2018 draft of the anniversary
edition states: ``No progress on this problem has been reported to
us''~\cite[Update~4.6]{hl}. We know of no later work on it.

We answer the question and determine the exact constant. Sums with more Hermite terms are not treated here; see the Discussion.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=5.35cm,y=1cm,font=\small]
\pgfmathsetmacro{\Kval}{0.52891952}
\pgfmathsetmacro{\Hval}{0.90366975}
\pgfmathsetmacro{\Hzeroval}{0.87004537}
\pgfmathsetmacro{\Xmax}{1.75}
\pgfmathsetmacro{\Xtip}{1.86}
\ifexpanded
\pgfmathsetmacro{\Yshift}{1.1}
\else
\pgfmathsetmacro{\Yshift}{0.0}
\fi
\node[anchor=base, inner sep=0pt] at (\Kval,4.02+\Yshift) {\footnotesize $K = 0.5289\ldots$};
\node[anchor=base east, inner sep=0pt] at (\Xtip,4.02+\Yshift) {\footnotesize Tur\'an's 1967 question~\cite{h67}: is $h < \infty$?};
\fill[failsH] (0,3.3+\Yshift) rectangle (\Kval,3.8+\Yshift);
\fill[unknownH] (\Kval,3.3+\Yshift) -- (\Xmax,3.3+\Yshift) -- (\Xtip,3.55+\Yshift) -- (\Xmax,3.8+\Yshift) -- (\Kval,3.8+\Yshift) -- cycle;
\draw (0,3.3+\Yshift) -- (\Xmax,3.3+\Yshift) -- (\Xtip,3.55+\Yshift) -- (\Xmax,3.8+\Yshift) -- (0,3.8+\Yshift) -- cycle;
\node[left,inner sep=9pt] at (0,3.55+\Yshift) {Schmeisser 1971~\cite{gs}};
\node[text=white] at (0.264,3.55+\Yshift) {\footnotesize excluded};
\node at (1.14,3.55+\Yshift) {$h \ge 0.5289\ldots$ \ (finiteness open)};
\fill[failsH] (0,2.2+\Yshift) rectangle (\Kval,2.7+\Yshift);
\fill[unknownH] (\Kval,2.2+\Yshift) -- (\Xmax,2.2+\Yshift) -- (\Xtip,2.45+\Yshift) -- (\Xmax,2.7+\Yshift) -- (\Kval,2.7+\Yshift) -- cycle;
\draw (0,2.2+\Yshift) -- (\Xmax,2.2+\Yshift) -- (\Xtip,2.45+\Yshift) -- (\Xmax,2.7+\Yshift) -- (0,2.7+\Yshift) -- cycle;
\node[left,inner sep=9pt] at (0,2.45+\Yshift) {Szeg\H{o} 1975~\cite{szego}};
\node at (1.14,2.45+\Yshift) {$h \ge 0.5289\ldots$ \ (still open)};
\fill[failsH] (0,1.1+\Yshift) rectangle (\Kval,1.6+\Yshift);
\fill[unknownH] (\Kval,1.1+\Yshift) -- (\Xmax,1.1+\Yshift) -- (\Xtip,1.35+\Yshift) -- (\Xmax,1.6+\Yshift) -- (\Kval,1.6+\Yshift) -- cycle;
\draw (0,1.1+\Yshift) -- (\Xmax,1.1+\Yshift) -- (\Xtip,1.35+\Yshift) -- (\Xmax,1.6+\Yshift) -- (0,1.6+\Yshift) -- cycle;
\node[left,inner sep=9pt] at (0,1.35+\Yshift) {Hayman--Lingham, 2018 draft~\cite{hl}};
\node at (1.14,1.35+\Yshift) {$h \ge 0.5289\ldots$ \ (no progress reported)};
\fill[failsH] (0,0+\Yshift) -- (\Xmax,0+\Yshift) -- (\Xtip,0.25+\Yshift) -- (\Xmax,0.5+\Yshift) -- (0,0.5+\Yshift) -- cycle;
\draw (0,0+\Yshift) -- (\Xmax,0+\Yshift) -- (\Xtip,0.25+\Yshift) -- (\Xmax,0.5+\Yshift) -- (0,0.5+\Yshift) -- cycle;
\ifexpanded
\node[left,inner sep=9pt] at (0,0.25+\Yshift) {\textbf{This paper} (all pairs)};
\else
\node[left,inner sep=9pt] at (0,0.25+\Yshift) {\textbf{This paper}};
\fi
\node[text=white, right, inner sep=9pt] at (\Hval,0.25+\Yshift) {\hypersetup{linkcolor=white}$h = 0.90366\ldots$ (Theorem~\ref{thm:main})};
\ifexpanded
\draw[densely dashed, line width=0.8pt] (\Hval,-0.35) -- (\Hval,0+\Yshift);
\draw[densely dashed, line width=0.8pt] (\Hzeroval,-0.35) -- (\Hzeroval,0);
\fill[failsH] (0,0) -- (\Xmax,0) -- (\Xtip,0.25) -- (\Xmax,0.5) -- (0,0.5) -- cycle;
\draw (0,0) -- (\Xmax,0) -- (\Xtip,0.25) -- (\Xmax,0.5) -- (0,0.5) -- cycle;
\node[left,inner sep=9pt] at (0,0.25) {\textbf{This paper} ($(n,m)\neq(2,3)$)};
\node[text=white, right, inner sep=9pt] at (\Hzeroval,0.25) {\hypersetup{linkcolor=white}$h_0 = 0.87004\ldots$ (Theorem~\ref{thm:second})};
\else
\draw[densely dashed, line width=0.8pt] (\Hval,-0.35) -- (\Hval,0);
\fi
\draw[line width=1.8pt] (\Kval,-0.35) -- (\Kval,3.92+\Yshift);
\filldraw[fill=white, draw=black, line width=1.0pt] (\Hval,0.25+\Yshift) circle (5.8pt);
\filldraw[fill=holdsH, draw=black, line width=0.7pt] (\Hval,0.25+\Yshift) circle (4.2pt);
\ifexpanded
\filldraw[fill=white, draw=black, line width=1.0pt] (\Hzeroval,0.25) circle (5.8pt);
\filldraw[fill=holdsH, draw=black, line width=0.7pt] (\Hzeroval,0.25) circle (4.2pt);
\fi
\draw[->,>=stealth,thick] (0,-0.35) -- (\Xtip,-0.35);
\foreach \x/\lbl in {0/$0$, 0.5/$0.5$, 1/$1$, 1.5/$1.5$} {
  \draw (\x,-0.28) -- (\x,-0.42);
  \node[anchor=base] at (\x,-0.72) {\lbl};
}
\draw (\Hval,-0.28) -- (\Hval,-0.42);
\ifexpanded
\draw (\Hzeroval,-0.28) -- (\Hzeroval,-0.42);
\node[anchor=base east, inner sep=1pt] at (\Hzeroval,-0.72) {$h_0$};
\node[anchor=base west, inner sep=1pt] at (\Hval,-0.72) {$h$};
\else
\node[anchor=base] at (\Hval,-0.72) {$h$};
\fi
\node[below, font=\footnotesize] at (0.93,-0.86) {Candidate value of the least half-width};
\end{tikzpicture}
\caption{What is known about the least strip half-width $h$ of the quadrinomial family $F_{n,m}(z)=1+2z+aH_n(z)+bH_m(z)$ ($2\le n<m$, $a,b\in\C$), to scale. In each row the red parts are excluded as the least half-width, and the grey part is where the least half-width may still lie; the pointed bars continue without bound. The black vertical line marks Schmeisser's 1971 trinomial lower bound $K=0.52891952\ldots$ (the case $b=0$); no finite upper bound was known. Szeg\H{o}~\cite{szego} recorded the quadrinomial problem as open in 1975, and the 2018 draft of Hayman and Lingham~\cite{hl} still reported ``No progress on this problem has been reported to us.'' Theorem~\ref{thm:main} shrinks the unbounded grey region to the single point $h=0.903669747226\ldots$ (green dot), so every closed strip $|\Imag z|\le C$ with $C\ge h$ contains a zero of every $F_{n,m}$.\ifexpanded{} Excluding the extremal index pair $(2,3)$, Theorem~\ref{thm:second} pins down the second sharp threshold $h_0=0.87004537354988\ldots$ (bottom row, green dot), attained only by two conjugate $(3,5)$ quintics.\fi}\label{fig:guarantee}
\end{figure}

\needspace{11\baselineskip}
\begin{theorem}\label{thm:main}
Every $F_{n,m}$ has a zero in the closed strip $|\Imag z|\le h$, where
\[
 h=\frac{\sqrt3}{2}\cosh\!\left(\frac{\log(1+\sqrt2)}3\right)
 =0.903669747226\ldots .
\]
The constant $h$ is sharp. Exactly two of the polynomials
$F_{n,m}$ have no zero in the open strip $|\Imag z|<h$, namely the cubic
\[
 F_{2,3}(z)=8b\,\bigl(z+\tfrac12-W\bigr)^3,\qquad
 b=(12W^2-12W+9)^{-1},\quad a=(3-6W)b,
\]
and the cubic with the conjugate coefficients $\bar a,\bar b$. Here
$W=u+ih$, and $u$ is the positive solution of $32u^3+6u=1$, so that
$h^2=3/4+3u^2$; equivalently, $W$ is the zero of $4w^3+3w+1$ in the
upper half-plane.
\end{theorem}

Thus the answer to Tur\'an's question is yes. This answer alone,
without the value of the constant, follows from
Proposition~\ref{prop:disk}, which uses no computation. As with
trinomials, the extremal polynomials are cubics. All three zeros of an extremal cubic lie
at one point, at distance $h$ from the real axis.

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.21\linewidth}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{The family $F_{n,m}$} & \textbf{Before this paper} & \textbf{This paper}\\ \midrule
Does one strip contain a zero of every $F_{n,m}$? &
Open: Tur\'an's question \mbox{\cite[Problem~4.6]{hl}}. &
Yes, without computation \mbox{(Proposition~\ref{prop:disk})}.\\[3pt]
The least half-width &
At least $K=0.52891952\ldots$, because $b=0$ is allowed and
Schmeisser's cubic trinomials attain $K$~\cite{gs}. &
Exactly $h=0.903669747226\ldots$\\[3pt]
The polynomials that attain it &
Not known. &
Exactly two conjugate cubics, each with a triple zero.\\
\bottomrule
\end{tabularx}
\end{center}

For a nonconstant polynomial $F$ let
\[
 \Ht(F)=\min_{F(\zeta)=0}|\Imag\zeta|
\]
be the distance from the real axis to the nearest zero of $F$. We call
$|\Imag\zeta|$ the \emph{height} of a zero $\zeta$, and $\Ht(F)$ the
height of $F$. Theorem~\ref{thm:main} says that the largest value of $\Ht(F_{n,m})$ is
$h$ and that it is attained only for the index pair $(2,3)$. For the
uniqueness statement we prove that every other pair stays below $9/10$.

\begin{proposition}\label{prop:gap}
For every index pair $(n,m)\ne(2,3)$ and all $a,b\in\C$ we have
$\Ht(F_{n,m})<9/10$. Moreover, $\Ht(F_{n,m})<87/100$ for every pair
outside $\{(2,3),(3,5)\}$.
\end{proposition}

\QuinticPlace{} shows that the largest height among the pairs other than
$(2,3)$ is the real algebraic number $h_0=0.87004537354988\ldots$ of
degree $114$, and it is attained by exactly two conjugate quintics with
the index pair $(3,5)$. Theorem~\ref{thm:main} does not use
this.

\paragraph{Plan of the proofs, and the part played by computation.}
Section~\ref{sec:exist} proves, by compactness and without computation,
that one disk $|z|<R$ contains a zero of every $F_{n,m}$
(Proposition~\ref{prop:disk}). This already answers the existence part
of Tur\'an's question, but it gives no value of $R$. For the pair $(2,3)$ the polynomial has
degree at most three, and Section~\ref{sec:cubic} proves by hand that
$\Ht(F_{2,3})\le h$, with equality only for the two cubics of
Theorem~\ref{thm:main}. Section~\ref{sec:gap} proves
Proposition~\ref{prop:gap} in three ranges. For $m\ge450$ we use analytic
estimates; one of them (Lemma~\ref{app:tailA:rect}) uses a finite
certificate for the trinomials with $4\le n\le79$. For $7\le m\le449$,
exact certificates cover all $100{,}118$ pairs. For the nine pairs with
$m\le6$ other than $(2,3)$, five have written proofs (four with steps in
exact arithmetic), and four have certificates.
Since $9/10<h$, Theorem~\ref{thm:main} follows.

Thus Proposition~\ref{prop:disk} and the case $(2,3)$ of
Theorem~\ref{thm:main} are proved by hand. Proposition~\ref{prop:gap},
and through it the rest of Theorem~\ref{thm:main}, also uses exact
computations, recorded in the supplement~\cite{records}. It holds the
certificates, their input data and the programs that check them; its
file READ\_FIRST lists, for each computed statement, the records that
prove it.
Section~\ref{sec:gap} states what each kind of certificate asserts and
why it suffices. The analytic estimates are proved in this paper; the
longer proofs are in the Appendix.

\section{Existence: one disk contains a zero of every \texorpdfstring{$F_{n,m}$}{F(n,m)}}\label{sec:exist}

\begin{proposition}\label{prop:disk}
There is a radius $R$ such that every $F_{n,m}$ has a zero in the disk
$|z|<R$. In particular every $F_{n,m}$ has a zero in the strip
$|\Imag z|<R$.
\end{proposition}

\begin{proof}
Since $1+2z=H_0+H_1$, every polynomial of the family is a sum of at most
four Hermite terms $cH_k$ with $c\ne0$. We call these terms its
\emph{slots}; two of them are $H_0$ and $H_1$. Throughout the proof we
pass to subsequences without further comment.

Suppose that no radius $R$ has the stated property. Then there are
polynomials $f_j$ of the family such that $f_j$ has no zero in
$|z|<R_j$, where $R_j\to\infty$. We may assume that the number of slots
of $f_j$ does not depend on $j$, and that the index $k_{v,j}$ of each
slot $v$ is either independent of $j$ or tends to infinity with $j$.

We use the operator $T=\partial_z^2-2z\partial_z$, for which
$TH_k=-2kH_k$. Write $\lambda_{v,j}=2k_{v,j}$. For $\lambda>0$ the
operator $1+T/\lambda$ multiplies $H_k$ by $1-2k/\lambda$: it removes
the Hermite term with $2k=\lambda$ and multiplies every other Hermite
term by a nonzero number. We call a product of such operators a
\emph{filter}.

\emph{The main step.} Let $f_j$ be sums of a fixed number $s\le4$ of
slots, among them $H_0$ and $H_1$ with arbitrary nonzero coefficients.
Assume that for every $R$ the polynomial $f_j$ has no zero in $|z|\le R$
once $j$ is large, and that the largest index tends to infinity. Put
\[
 \Lambda_j=\max_v\lambda_{v,j},\qquad \Omega_j=\sqrt{\Lambda_j},\qquad
 \gamma_v=\lim_{j\to\infty}\lambda_{v,j}/\Lambda_j\in[0,1],
\]
and form the filter
\[
 \Theta_j=\prod_{\gamma_v>0}(1+T/\lambda_{v,j}).
\]
It removes the slots with $\gamma_v>0$. A slot $v$ with $\gamma_v=0$ is
multiplied by $\prod_{\gamma_{v'}>0}(1-\lambda_{v,j}/\lambda_{v',j})$,
which tends to one.
\emph{We claim that for every $R$ the polynomial $\Theta_jf_j$ has no zero in
$|z|\le R$ once $j$ is large.} The coefficients of the slots of $f_j$ can
have arbitrarily different sizes, so the two polynomials cannot be
compared term by term. Instead we show that $\Theta_jf_j/f_j\to1$ uniformly
on every circle $|z|=R$; the claim then follows from Rouch\'e's theorem.

\emph{Step 1 (a growth bound).} Each operator $T+\lambda_{v,j}$
annihilates its own slot, and these operators commute. Hence
\begin{equation}\label{eq:ode}
 \prod_v\Bigl(\frac{T}{\Omega_j^2}+\frac{\lambda_{v,j}}{\Lambda_j}\Bigr)f_j=0 .
\end{equation}
With $D=\Omega_j^{-1}\partial_z$ we have $T/\Omega_j^2=D^2-(2z/\Omega_j)D$, so
\eqref{eq:ode} is a linear differential equation which is monic of order
$2s\le8$ in $D$. Expand the product in \eqref{eq:ode} and move each $D$
to the right of the factors $-2z/\Omega_j$; each move adds the term
$D(-2z/\Omega_j)=-2/\Omega_j^2$. So the coefficients are polynomials in
$z/\Omega_j$, $1/\Omega_j^2$ and the numbers $\lambda_{v,j}/\Lambda_j\in[0,1]$,
and they stay bounded on each fixed disk. Multiply $f_j$ by a constant so that the largest
of the numbers $|f_j^{(\ell)}(0)|/\Omega_j^\ell$, $0\le\ell<2s$, equals one.
Such a constant exists, because a solution of \eqref{eq:ode} whose
derivatives of order less than $2s$ all vanish at the origin is
identically zero. The vector $(f_j,Df_j,\dots,D^{2s-1}f_j)$ satisfies a
first-order linear system whose coefficients are $O(\Omega_j)$ on each fixed
disk. Integrating along radii (Gronwall's inequality) yields
\[
 |f_j(z)|\le\exp(C_R\Omega_j)\qquad(|z|\le R),
\]
with a constant $C_R$ that depends only on $R$ and $s$.
In the other direction, some $\ell<2s$ has
$|f_j^{(\ell)}(0)|=\Omega_j^\ell\ge1$ once $\Omega_j\ge1$, and Cauchy's estimate
gives $\sup_{|z|\le1}|f_j(z)|\ge1/(2s-1)!$.

\emph{Step 2 (a harmonic limit).} For large $j$ the function
$u_j=\Omega_j^{-1}\log|f_j|$ is harmonic on $|z|<R$, and $u_j\le C_R$ there by
Step~1. By the last estimate of Step~1 the supremum of $u_j$ over the
unit disk is at least $-\Omega_j^{-1}\log(2s-1)!$, which tends to zero.
Harnack's inequality for the positive harmonic functions $C_R-u_j$ now
shows that the $u_j$ are bounded on every compact subset of $|z|<R$.
Hence a diagonal subsequence converges, locally uniformly in the plane,
to a harmonic function $u$.

\emph{Step 3 (the limit is symmetric).} We show that $u(\bar z)=u(z)$,
although the coefficients of $f_j$ may be complex. The operator
\[
 \prod_{v'\ne v}\frac{T+\lambda_{v',j}}{\lambda_{v',j}-\lambda_{v,j}}
\]
maps $f_j$ to its slot $v$. The differences
$|\lambda_{v',j}-\lambda_{v,j}|$ are at least two. By Cauchy's estimate,
the value of this operator applied to $f_j$ at a point $z$ is bounded by
the supremum of $|f_j|$ on the disk $|w-z|\le\epsilon$, times a fixed
power of $1+\Lambda_j$ and a constant depending on $z$ and $\epsilon$.
Each slot has the same modulus at $z$ and at $\bar z$, because $H_k$ has
real coefficients. Summing over the slots, taking logarithms, dividing
by $\Omega_j$, letting $j\to\infty$ and using $\log(1+\Lambda_j)/\Omega_j\to0$ gives
$u(\bar z)\le\sup_{|w-z|\le\epsilon}u(w)$. Now
let $\epsilon\to0$ and interchange $z$ and $\bar z$.

\emph{Step 4 (the limit is constant).} Put $\Phi=u_x-iu_y$, an entire
function. Derivatives of harmonic functions converge with the functions, so
$f_j'/(\Omega_jf_j)=(\partial_x-i\partial_y)u_j\to\Phi$ locally uniformly. By induction
\[
 \frac{f_j^{(k)}}{\Omega_j^kf_j}\to\Phi^k\qquad(k\ge1),
\]
locally uniformly: the derivative of the quotient for $k$, divided by
$\Omega_j$, tends to zero, and it differs from the quotient for $k+1$ by the
product of the quotient for $k$ with $f_j'/(\Omega_jf_j)$. Dividing
\eqref{eq:ode} by $f_j$ and letting $j\to\infty$ (the terms with a factor
$z/\Omega_j$ or $1/\Omega_j^2$ tend to zero, since the quotients
$D^kf_j/f_j$ converge) gives
\[
 \prod_v(\Phi^2+\gamma_v)=0 .
\]
On the real axis $\Phi$ is real, by Step~3, and every $\gamma_v$ is
nonnegative. Hence $\Phi$ vanishes on the real axis, and therefore
everywhere.

\emph{Step 5 (proof of the claim).} By Step~4, for every fixed $k\ge1$
the quotient $(T/\Omega_j^2)^kf_j/f_j$ tends to zero locally uniformly. For
the slots $v$ with $\gamma_v>0$ the numbers $\Omega_j^2/\lambda_{v,j}$ stay bounded.
Expanding the product $\Theta_j$ therefore gives $\Theta_jf_j/f_j\to1$ uniformly
on each circle $|z|=R$, and Rouch\'e's theorem shows that $\Theta_jf_j$, like
$f_j$, has no zero in $|z|\le R$ once $j$ is large. This proves the
claim.

\emph{End of the proof.} The polynomials $\Theta_jf_j$ again satisfy the
assumptions of the main step, with fewer slots, unless all their indices
are bounded. We apply the main step again in the first case. Since
there are at most two slots besides $H_0$ and $H_1$, after at most two
applications we reach polynomials $g_j$ with the following properties:
all indices of $g_j$ are independent of $j$; for every $R$ the polynomial
$g_j$ has no zero in $|z|\le R$ once $j$ is large; and, up to a common
constant factor, the coefficients of $H_0$ and $H_1$ in $g_j$ tend to
one. (If the indices of the $f_j$ were bounded from the start, take
$g_j=f_j$.) Remove the common constant factor, and let $\tilde g_j$ be
$g_j$ divided by its Hermite coefficient of largest modulus. A
subsequence of the $\tilde g_j$ converges to a polynomial $g$. If the
Hermite coefficients of $g_j$ in the slots other than $H_0$ and $H_1$
stay bounded along a subsequence, then the coefficient of $H_1$ in $g$
is not zero, as that of $H_1$ in $g_j$ tends to one. Otherwise the coefficients of $H_0$ and $H_1$ in $g$
vanish, and the coefficient of at least one $H_k$ with $k\ge2$ in the
Hermite expansion of $g$ has modulus one. In both cases $g$ is not constant, so it has a
zero. By Hurwitz's theorem $\tilde g_j$, and so $g_j$, has a zero near
it for all large $j$, a contradiction.
\end{proof}

\section{The cubic case and the constant \texorpdfstring{$h$}{h}}\label{sec:cubic}
We prove the case $(2,3)$ of Theorem~\ref{thm:main}: $\Ht(F_{2,3})\le h$,
with equality exactly for the two cubics given there. Throughout this
section $u$ is the positive solution of $32u^3+6u=1$, and
$h=\sqrt{3/4+3u^2}$ and $W=u+ih$, as in Theorem~\ref{thm:main}.

\begin{lemma}\label{lem:W}
The zeros of $4w^3+3w+1$ are $-2u$, $W$ and $\overline W$. Moreover
$0<u<1/6$, $|W|^2=1/(8u)$, and
$h=(\sqrt3/2)\cosh\bigl(\tfrac13\log(1+\sqrt2)\bigr)$.
\end{lemma}
\begin{proof}
The number $-2u$ is a zero by the definition of $u$, and $6u<1$. The
polynomial is increasing on the real axis, so its other two zeros are
conjugate, say $w_1$ and $\bar w_1$ with $\Imag w_1>0$. The
three zeros have sum $0$, sum of products of pairs $3/4$ and product
$-1/4$. Hence $\Real w_1=u$, $|w_1|^2=3/4+4u^2$ and
$|w_1|^2=1/(8u)$. The first two relations give
$(\Imag w_1)^2=3/4+3u^2=h^2$, so $w_1=W$. Finally write
$2u=\sinh t$ with $t>0$. Then $\sinh3t=4\sinh^3t+3\sinh t=1$, so
$t=\tfrac13\log(1+\sqrt2)$, and $h^2=\tfrac34(1+\sinh^2t)=\tfrac34\cosh^2t$.
\end{proof}

\paragraph{A relation between the zeros.}
Put $w=z+1/2$; this does not change imaginary parts. In the variable $w$,
\[
 F_{2,3}=2w+a(4w^2-4w-1)+b(8w^3-12w^2-6w+5).
\]
If $a=b=0$ the only zero is real. If $b=0$ and $a\ne0$, the two zeros
have product $-1/4$, so one of them has modulus at most $1/2$, and
$\Ht(F_{2,3})\le1/2<h$. Let $b\ne0$, and divide by $8b$. The resulting
polynomial $w^3+Aw^2+Bw+C$ has $A+4C=1$. In terms of its zeros $x,y,v$
this reads
\begin{equation}\label{eq:cubicroots}
 4xyv+x+y+v+1=0.
\end{equation}
By Lemma~\ref{lem:W} the triple $x=y=v=W$ satisfies
\eqref{eq:cubicroots}. It comes from a polynomial of our family:
comparing the coefficients of $8b(w-W)^3$ with the display above gives
$a=(3-6W)b$ and $b\,(12W^2-12W+9)=1$, and then the constant terms agree
by Lemma~\ref{lem:W}. The number $12W^2-12W+9$ is not zero, because both
zeros of $12w^2-12w+9$ have real part $1/2$, while $\Real W=u<1/6$.
This is the first cubic of Theorem~\ref{thm:main}; its only zero is
$z=W-1/2$, of height $h$. Conjugating $a$ and $b$ gives the second one.
No other $F_{2,3}$ has the triple zero $w=W$, or $w=\overline W$: a monic
cubic is determined by its zeros, and $a,b$ by the comparison of
coefficients just made. If $\Ht(F_{2,3})\ge h$ and
$b\ne0$, the three zeros $x,y,v$ satisfy the hypotheses of the next
proposition; so the case $(2,3)$ of Theorem~\ref{thm:main} follows from
it.

\begin{figure}[htbp]
\centering\includegraphics[width=.78\linewidth]{cubic.pdf}
\caption{The two extremal cubics of Theorem~\ref{thm:main}. Each panel
shows all three zeros of one of them, at a single point. The dashed
lines $|\Imag z|=h$ bound the sharp closed strip.}\label{fig:cubic}
\end{figure}

\begin{proposition}\label{prop:cubic}
Let $x,y,v$ be complex numbers that satisfy \eqref{eq:cubicroots} and
have $|\Imag x|,|\Imag y|,|\Imag v|\ge h$. Then $x=y=v=W$ or
$x=y=v=\overline W$.
\end{proposition}

\emph{Reduction.} Two of the three numbers lie on the same side of the
real axis. Since
\eqref{eq:cubicroots} has real coefficients, we may conjugate all three
and rename them, and so assume that $\Imag x\ge h$ and $\Imag y\ge h$.
We must show that $x=y=v=W$. The proof has two steps: first $x$ and $y$
are replaced by one double zero, without leaving the half-plane
$\Imag w\ge h$; then the third zero is a function of the double zero
alone, and it is studied on the boundary of that half-plane.

\begin{lemma}\label{lem:merge}
Let $x,y,v$ satisfy \eqref{eq:cubicroots}, with $\Imag x\ge h$ and
$\Imag y\ge h$. Then $v\ne0$, and with $\tau=-1/(4v)$ there is a number
$w$ such that
\[
 (w-\tau)^2=(x-\tau)(y-\tau),\qquad \Imag w\ge h ,
\]
and the triple $w,w,v$ satisfies \eqref{eq:cubicroots}. If $\Imag\tau<h$
and $\Imag w=h$, then $x=y=w$.
\end{lemma}
\begin{proof}
If $v=0$, then \eqref{eq:cubicroots} gives $x+y=-1$, which is impossible
because $\Imag(x+y)\ge2h$. For fixed $v\ne0$, relation
\eqref{eq:cubicroots}, divided by $4v$, says that
$(x-\tau)(y-\tau)=\tau^2-(v+1)/(4v)$, a number depending only on $v$. So $w,w,v$ satisfies \eqref{eq:cubicroots} for
both solutions $w=\tau\pm\sigma$ of $(w-\tau)^2=(x-\tau)(y-\tau)$. If
$\Imag\tau\ge h$, one of the two has $\Imag w\ge h$. Let
$\Imag\tau<h$, and put $U=x-\tau$, $V=y-\tau$, so that $\sigma^2=UV$
and $\Imag U,\Imag V\ge h-\Imag\tau>0$. The Cauchy--Schwarz inequality
in the real plane gives $|U||V|\ge\Real U\,\Real V+\Imag U\,\Imag V$, hence
\[
 (\Imag\sigma)^2=\frac{|U||V|-\Real(UV)}2\ \ge\ \Imag U\,\Imag V
 \ \ge\ (h-\Imag\tau)^2 .
\]
Choose the sign of $\sigma$ so that $\Imag\sigma>0$. Then
$\Imag w=\Imag\tau+\Imag\sigma\ge h$.

Suppose in addition that $\Imag w=h$. Then both inequalities in the last
display are equalities. The second shows that
$\Imag U=\Imag V=h-\Imag\tau$. The first shows that $U$ and $V$, as
vectors in the real plane, point in the same direction. Hence $U=V$,
that is, $x=y$. Then $w$ is $x$ or its reflection $2\tau-x$, and the
reflection has imaginary part $2\Imag\tau-\Imag x<h$. So $w=x$.
\end{proof}

\begin{lemma}\label{lem:third}
The function $f(w)=-(2w+1)/(4w^2+1)$ is analytic in the half-plane
$\Imag w\ge h$ and satisfies $|\Imag f(w)|\le h$ there. Equality holds
only at $w=W$, where $f(W)=W$.
\end{lemma}
\begin{proof}
The poles $\pm i/2$ of $f$ lie outside the half-plane, since $h>1/2$.
On its boundary write $w=s+ih$ with $s$ real. A direct expansion gives
\[
 |4w^2+1|^2\,\bigl(h\mp\Imag f(w)\bigr)=h\,q_\mp(s),
\]
where
\[
 q_-(s)=16(s^2+h^2)^2-16h^2-8s+3,\qquad
 q_+(s)=16(s^2+h^2)^2+16s^2+8s-1 .
\]
The polynomial $q_-$ is strictly convex. Its derivative
$64s(s^2+h^2)-8$ vanishes at $s=u$, because $u^2+h^2=|W|^2=1/(8u)$ by
Lemma~\ref{lem:W}. Since $4W^3+3W+1=0$ we have $f(W)=W$, so
$\Imag f(W)=h$ and $q_-(u)=0$. Thus $q_-(s)>0$ for $s\ne u$. Also
$q_+(s)\ge16h^4-2>0$, because $16s^2+8s-1\ge-2$ and $h^4>1/8$. So on the
boundary line $-h<\Imag f\le h$, with equality on the right only at
$w=W$.

The harmonic function $\Imag f$ tends to zero at infinity. Applying the
maximum principle to $\pm\Imag f$ on large half-disks gives
$|\Imag f|\le h$ in the half-plane, and by the strong maximum principle
the values $\pm h$ are not taken at an interior point.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:cubic}]
Let $\Imag x,\Imag y\ge h$ and $|\Imag v|\ge h$, as arranged above, and
let $w$ and $\tau$ be as in Lemma~\ref{lem:merge}. Since $w,w,v$ satisfies
\eqref{eq:cubicroots} and $4w^2+1\ne0$, solving \eqref{eq:cubicroots}
for $v$ gives $v=f(w)$.
Lemma~\ref{lem:third} gives $|\Imag v|\le h$. Hence $|\Imag v|=h$, and
by the same lemma $w=W$ and $v=W$. Now $\tau=-1/(4W)$ has imaginary part
$h/(4|W|^2)=2uh<h$, and $\Imag w=h$. The last statement of
Lemma~\ref{lem:merge} gives $x=y=w=W$.
\end{proof}

\section{Excluding all other index pairs}\label{sec:gap}
We prove Proposition~\ref{prop:gap} in three parts: $m\ge450$,
$7\le m\le449$, and $m\le6$; Figure~\ref{fig:pairs} shows which method
bounds each pair. We write $F$
with $\psi_j=H_j/\sqrt{2^j j!}$ in place of $H_j$; since $\psi_j$ is a
positive multiple of $H_j$, this only rescales $a$ and $b$.

\begin{figure}[!tb]
\centering\includegraphics[width=.98\linewidth]{pairs.pdf}
\caption{The index pairs $(n,m)$, $2\le n<m$, and the method that bounds
the height for each. The pair $(2,3)$, marked by a star, is the only pair
whose height reaches $h$ (Section~\ref{sec:cubic}). Every other pair has height less
than $9/10$ (Proposition~\ref{prop:gap}); for $m\ge450$ by
Lemma~\ref{lem:tail}. In the legend, (a)--(d) are the four kinds of
certificate of Section~\ref{sec:gap} (under ``The indices $7\le m\le449$''),
and the three-chart certificates are described under ``The indices
$m\le6$''. Left: the pairs with $m\le30$. Right: all pairs.}\label{fig:pairs}
\end{figure}

\paragraph{The indices $m\ge450$.}
\begin{lemma}\label{lem:tail}
If $m\ge450$, then $\Ht(F_{n,m})<87/100$ for every $n<m$ and all $a,b$.
\end{lemma}
\begin{proof}
Suppose that $m\ge450$ and that $F=1+2z+a\psi_n+b\psi_m$ has no zero in
the open strip $|\Imag z|<0.87$. We derive a contradiction, in two
cases.

\emph{Case $n\le m/2$.} On a small circle about a real zero of $\psi_m$
far from the origin, both $\psi_n$ and $1+2z$ are much smaller than $\psi_m$; so $b$
must be very small, or $F$ would have a zero inside that circle (Steps 1--3). But at
a zero $c$ of the trinomial $1+2z+a\psi_n$ near the origin we have
$F(c)=b\,\psi_m(c)$, and this number cannot be so small, because all
zeros of $F$ stay away from $c$ (Step 4).

\emph{Step 1: a lower bound for $\psi_m$ on a circle.} Put
$\phi_m(z)=e^{-z^2/2}\psi_m(z)$, so that
$\phi_m''+(2m+1-z^2)\phi_m=0$. On the real interval
$[\sqrt{9m/5},\sqrt{9m/5}+3\pi/\sqrt m]$ the coefficient $2m+1-t^2$
exceeds $0.14m$, and Sturm's comparison theorem supplies a zero $x$ of
$\phi_m$, that is, of $\psi_m$, in this interval. On $[0,x]$ the
function
\[
 \phi_m(t)^2+\frac{\phi_m'(t)^2}{2m+1-t^2}
\]
is nondecreasing, since its derivative is
$2t\,\phi_m'(t)^2/(2m+1-t^2)^2$, and its value at $t=0$ is at least
$1/(2m+2)$, because $\psi_m(0)^2=\binom{m}{m/2}2^{-m}\ge1/(m+1)$ for
even $m$ and $\psi_m'(0)=\sqrt{2m}\,\psi_{m-1}(0)$ for odd $m$. At $t=x$,
where $\phi_m(x)=0$, this gives
$\phi_m'(x)^2\ge(2m+1-x^2)/(2m+2)>0.14m/(2m+2)$, so
$|\phi_m'(x)|>0.26$ (as $m\ge450$). On
$[x-1/\sqrt m,x+1/\sqrt m]$ the coefficient $2m+1-t^2$ is at most $m/4$,
and Sturm's comparison theorem, applied with the solution of
$y''+(m/4)y=0$ that has the same value and slope at $x$, gives
$|\phi_m(x\pm1/\sqrt m)|\ge|\phi_m'(x)|\sin(1/2)/(\sqrt m/2)>1/(5\sqrt m)$. Finally, if $p$ is a polynomial
with only real zeros, then the minimum of $|e^{-z^2/2}p(z)|$ on a circle
centered on the real axis is attained at one of the two real points of
the circle: as functions of the cosine of the polar angle, the
logarithm of each factor $|z-s|$ with $s$ real is concave, and so is
the logarithm of $|e^{-z^2/2}|$. Therefore
\[
 |\phi_m(z)|>\frac1{5\sqrt m}\qquad\text{on the circle }
 \Gamma:\ |z-x|=1/\sqrt m .
\]

\emph{Step 2: $\psi_n$ and $1+2z$ are small on $\Gamma$.} For
$z=X+iY$, Mehler's formula with parameter $1/5$ gives
(Lemma~\ref{app:tailA:mehler})
\[
 |\psi_n(z)|e^{-X^2/2}
 \le (1-1/25)^{-1/4}
 \exp\{-X^2/3+Y^2/4+(n/2)\log5\}.
\]
On $\Gamma$ we have $X^2-Y^2\ge1.8m-2.7$ and $|Y|\le1/\sqrt m$, and
$|\psi_m|=e^{(X^2-Y^2)/2}|\phi_m|$. Together
with Step~1, $n\le m/2$ and $0.6-\tfrac14\log5>0.197$, this gives
\[
 |\psi_n|<20\sqrt m\,e^{-0.197m}\,|\psi_m|,\qquad
 |1+2z|<20\sqrt m\,e^{-0.197m}\,|\psi_m|\qquad\text{on }\Gamma .
\]
For the second inequality note that $|1+2z|\le2.8\sqrt m$ on $\Gamma$,
so that $|1+2z|<55m\,e^{-0.9m}|\psi_m|$ there, which is stronger.

\emph{Step 3: $b$ is small.} If
$|b|>20\sqrt m\,e^{-0.197m}(1+|a|)$, then
$|b\psi_m|>|1+2z|+|a\psi_n|$ on $\Gamma$ by Step~2. By Rouch\'e's
theorem $F$ then has as many zeros inside $\Gamma$ as $b\psi_m$, which
has the zero $x$. But $\Gamma$ lies in the strip $|\Imag z|<0.87$.
Hence
\begin{equation}\label{eq:bsmall}
 |b|\le20\sqrt m\,e^{-0.197m}(1+|a|).
\end{equation}

\emph{Step 4: $b$ is not small.} The trinomial $1+2z+a\psi_n$ has a
zero $c$ with $|\Real c|\le2$ and $|\Imag c|<0.76$, by Lemma~\ref{app:tailA:rect}. At this point
$F(c)=b\,\psi_m(c)$. Every zero of $F$ is at distance greater than
$0.11$ from $c$, because $|\Imag c|<0.76$ and $F$ has no zero in
$|\Imag z|<0.87$. Since $F$ has degree at most $m$, this gives
$|F^{(\ell)}(c)/F(c)|\le(100m/11)^\ell$ for every $\ell$. Set $E_*=\partial^2/2-z\partial$ (this is $T/2$, with $T$ as in
Section~\ref{sec:exist}) and $L_j=1+E_*/j$. Since
$E_*\psi_j=-j\psi_j$, the operator $L_j$ annihilates $\psi_j$, and it
multiplies $2z$ by $1-1/j$. Therefore
\[
 (L_nL_mF)'=2(1-1/n)(1-1/m),\qquad
 L_mF=L_m(1+2z)+a\,(1-n/m)\,\psi_n .
\]
The left sides are combinations of derivatives of $F$ of order at most
five, with polynomial coefficients. So at $c$ they are bounded by
$|F(c)|$ times powers of $100m/11$. In this way the first identity
bounds $1/|F(c)|$, and the second identity and its derivative bound
$|a|\max(|\psi_n(c)|,|\psi_n'(c)|/\sqrt{2n})$ by a multiple of
$|F(c)|$. Since $\psi_n$ and $\psi_n'$ have only real zeros, their
moduli at $c$ are at least their moduli at the real point $\Real c$. On
the real axis $\psi_n^2+\psi_n'^2/(2n)$ has the derivative
$2t\,\psi_n'^2/n$, so it is smallest at $t=0$, where it is at least
$1/(n+1)$ by the two facts used in Step~1, with $n$ in place of $m$.
Hence the larger of $|\psi_n(c)|$ and $|\psi_n'(c)|/\sqrt{2n}$ is at
least $1/\sqrt{2n+2}\ge1/\sqrt{m+2}$. With explicit constants, these estimates give
(Lemma~\ref{app:tailA:recover})
\[
 1+|a|<110000\,m^{9/2}\,|F(c)| .
\]
Finally $|\psi_m(c)|\le e^{8+0.76\sqrt{2m}}$: on the
real interval $|t|\le2$ the function $\psi_m^2+\psi_m'^2/(2m)$ is at
most $e^{2t^2}$, and the bound is carried from $\Real c$ to $c$ by the
first-order system for $(\psi_m,\psi_m'/\sqrt{2m})$ along the vertical
segment (Lemma~\ref{app:tailA:vertical}). Inserting \eqref{eq:bsmall} and the last two
bounds in $|F(c)|=|b|\,|\psi_m(c)|$ gives
\[
 1<2200000\,m^5\exp(8+0.76\sqrt{2m}-0.197m).
\]
The logarithm of the right side is below $-12$ at $m=450$ and decreases
thereafter. This is a contradiction.

\emph{Case $m/2\le n<m$.} Put $w_0=-1/2$, the zero of $1+2z$, and
\[
 U_n=\frac{a\,\psi_n}F,\qquad U_m=\frac{b\,\psi_m}F .
\]
These functions are analytic in the strip $|\Imag z|<0.87$, and
$U_n(w_0)+U_m(w_0)=1$ because $1+2w_0=0$. We show that $|U_n(w_0)|<1/2$ and
$|U_m(w_0)|<1/2$, which is absurd. The reason is that $U_j$ ($j=n$ or
$j=m$) vanishes at the real zeros of $\psi_j$, many of which are close
to $w_0$, while it is not too large on two horizontal lines.

\emph{Step 1: a bound on the lines $|\Imag z|=y_*$, $y_*=7/11$.} \emph{The derivatives.} Let $z_0$
lie on one of these lines, and put $\Omega=\sqrt{2m+16(\Real z_0)^2}$. The
disk about $z_0$ of radius $7/\Omega$ has radius at most $7/30$, so it lies
in the strip $|\Imag z|<0.87$, where $F$ has no zero. The operator $E_*$
multiplies $1$, $z$, $\psi_n$ and $\psi_m$ by $0$, $-1$, $-n$ and $-m$,
so that
\[
 E_*(E_*+1)(E_*+n)(E_*+m)F=0 .
\]
As in Steps~1 and~2 of the proof of Proposition~\ref{prop:disk}, this
differential equation bounds $|F|$ on the disk in terms of the
derivatives of $F$ at $z_0$. Cauchy's estimates bound these derivatives
by the maximum of $|F|$ on a smaller concentric disk. Harnack's and
Carath\'eodory's inequalities for the nonnegative harmonic function $C-\log|F|$ (with a
suitable constant $C$) then bound the derivatives of $\log F$ at $z_0$. On the scale $1/\Omega$ of the disk (the role of $1/\Omega_j$ in
Section~\ref{sec:exist}) the constants are absolute, and one obtains
(Lemma~\ref{app:tailB:deriv})
\[
 |F^{(\ell)}(z_0)/F(z_0)|\le(11\Omega)^\ell\qquad(1\le\ell\le4).
\]

\emph{The identity.} Put $P_n=L_n(1+2z)$, $P_{nm}=L_nL_mF=1+2(1-1/n)(1-1/m)z$ and
$\Xi=P_n/P_{nm}$; the polynomial $P_{nm}$ has no zero off the real axis.
Then
\[
 (n-m)\,b\,\psi_m=(1-\Xi)(E_*+n)F-\frac{\Xi}m\,E_*(E_*+n)F ,
\]
because $(E_*+n)F=nP_n+(n-m)\,b\,\psi_m$, $E_*P_n=m(P_{nm}-P_n)$ and
$E_*\psi_m=-m\psi_m$. Exchanging $n$ and $m$ gives the corresponding
identity for $(m-n)\,a\,\psi_n$. After division by $F$ these identities
express $U_m$ and $U_n$ through $E_*F/F$ and $E_*^2F/F$, which contain
the quotients $F^{(\ell)}/F$ with $\ell\le4$ only. For $j\in\{n,m\}$ let
$j'$ be the other index, put $P_m=L_m(1+2z)$ and $\Xi_j=P_{j'}/P_{nm}$,
so that $\Xi_m=\Xi$. On the two lines $|\Xi_j-1|<5/j$. Hence
$|U_j(z_0)|\le4200\,\Omega^4/(j(m-n))$ for $j=n$ and $j=m$
(Lemma~\ref{app:tailB:lines}).

\emph{The maximum principle.} This bound grows
with $|\Real z_0|$. But the polynomial $(1-4iz/\sqrt{2m})^4$ has no zero
in the strip $|\Imag z|\le y_*$, and at the point $z_0$ its modulus is at
least $(1-4y_*/\sqrt{2m})^4\Omega^4/(4m^2)$. So the quotient of $U_j$ by this
polynomial is bounded on the two lines by an absolute constant times
$m^2/(j(m-n))$, and it tends to zero as $\Real z\to\pm\infty$ in the
strip. Finally, for real $s$ the function $\tanh(\pi(z-s)/(4y_*))$ maps
the strip $|\Imag z|<y_*$ onto the unit disk; it has modulus one on the
two lines and vanishes only at $s$. We divide also by these functions,
for finitely many real zeros $s$ of $\psi_j$, and apply the maximum
principle in the strip. This gives (Lemma~\ref{app:tailB:Ubound}), for $j=n$ and $j=m$,
\begin{equation}\label{eq:Ubound}
 |U_j(w_0)|\le\frac{25000\,m^2}{j\,(m-n)}\prod_s
 \Bigl|\tanh\frac{\pi(w_0-s)}{4y_*}\Bigr| ,
\end{equation}
where $s$ runs through the real zeros of $\psi_j$ in $[w_0-3,w_0+3]$.

\emph{Step 2: the zeros of $\psi_j$ near $w_0$.} On $[w_0-3,w_0+3]$ the
coefficient $2j+1-t^2$ is at least $2j-11.25$. By Sturm's theorem
consecutive zeros of $\psi_j$ in this interval are at most
$\pi/\sqrt{2j-11.25}$ apart. Pairing the zeros on the two sides of $w_0$
and using the convexity of $\log\coth$ gives (Lemma~\ref{app:tailB:nodes})
\[
 -\log\prod_s\Bigl|\tanh\frac{\pi(w_0-s)}{4y_*}\Bigr|
 >0.608\sqrt{2j-11.25}-0.315 .
\]

\emph{Step 3: comparison.} By \eqref{eq:Ubound} and Step~2 it is enough
to show that
\[
 0.608\sqrt{2j-11.25}-0.315>\log\frac{50000\,m^2}{j\,(m-n)}
 \qquad(j=n,\ j=m).
\]
The case $j=m$ follows from the case $j=n$, because the left side
increases with $j$ and the right side decreases. For $j=n$ the
difference of the two sides is a concave function of $n$. At $n=m/2$
the right side is $\log200000$, and at $n=m-1$ it is at most
$\log(50200m)$. At both ends the inequality holds for $m=450$ and
persists for larger $m$, by differentiation. Thus $|U_n(w_0)|<1/2$ and
$|U_m(w_0)|<1/2$, a contradiction.
\end{proof}

\paragraph{The indices $7\le m\le449$.}
There are $\sum_{m=7}^{449}(m-2)=100{,}118$ such pairs. For each of
them the records~\cite{records} contain a \emph{certificate}: finitely
many strict inequalities between rational numbers which together prove
that, for all complex $a$ and $b$, the polynomial
$F=1+2z+a\psi_n+b\psi_m$ has a zero in the open strip $|\Imag z|<87/100$.
Below we write the inequalities for $\psi_j$; the records use other real
multiples of $H_j$, such as $128^jH_j$ in (a), which only rescale $a$ and
$b$, and replace irrational numbers, such as $\sqrt{2m}$, by rational
bounds in the direction that keeps each inequality valid. The
certificates were found by numerical search; only the exact
inequalities enter the proof. There are four kinds of certificate,
(a)--(d) below; the table gives the number of index pairs of each kind.
\begin{center}\small
\begin{tabular}{@{}lr@{}}
\toprule
Certificate & Index pairs\\\midrule
(a) Circles & 96,816\\
(b) Ratio charts & 429\\
(c) Transfer from the trinomial, one inequality for each pair & 2,524\\
(c) Transfer from the trinomial, square by square & 75\\
(d) Winding rectangles (for $n=2,3$ some boxes use disks) & 274\\\midrule
Total & 100,118\\\bottomrule
\end{tabular}
\end{center}

All four kinds apply Rouch\'e's theorem or the argument principle on
circles and rectangles inside the strip. They use three elementary
facts.

\emph{(i) A dominant coefficient.} Let $p$ be a polynomial, or any
entire function, and let
$p(\xi+\rho v)=\sum_kA_kv^k$. If $|A_\ell|>\sum_{k\ne\ell}|A_k|$ for
some $\ell\ge1$, then $p$ has exactly $\ell$ zeros in the disk
$|z-\xi|<\rho$, by Rouch\'e's theorem. The disk lies in the strip if
$|\Imag\xi|+\rho<87/100$. When the coefficients of $p$ depend on
parameters in a box, it is enough that a lower bound for $|A_\ell|$ on
the whole closed box exceeds the sum of upper bounds for the other
$|A_k|$.

\emph{(ii) A circle about a real zero of $\psi_j$.} If $\psi_j$ has
opposite signs at the two real points $\xi\pm\rho$ of the circle
$|z-\xi|=\rho$, then it has a zero inside the circle, and on the circle
$|\psi_j|$ is at least the smaller of its absolute values at these two
points. This follows from the concavity argument in Step~1 of the proof
of Lemma~\ref{lem:tail}, because the zeros of $\psi_j$ are real.

\emph{(iii) The circle about $-1/2$.} On $|z+1/2|=\rho$ we have
$|1+2z|=2\rho$.

Suppose that $F$ has no zero in the strip, and consider a circle inside
the strip. By Rouch\'e's theorem, if a part $P$ of $F$ has a zero inside
the circle, then $|P|\le|F-P|$ at some point of the circle. Each certificate derives a contradiction from finitely many
statements of this form.

\emph{(a) Circles.} Each circle that is centered on the real axis and
has radius less than $87/100$ gives one linear inequality between $|a|$
and $|b|$. By (iii), a circle about $-1/2$ gives
$2\rho\le|a|M_n+|b|M_m$, where $M_j$ is an upper bound for $|\psi_j|$
on the circle. By (ii), a circle at whose two real points $\psi_n$ has
opposite signs gives $|a|\beta\le M_0+|b|M_m$, where $\beta$ is the
lower bound of (ii) and $M_0$ is an upper bound for $|1+2z|$; in the
same way a circle at whose real points $\psi_m$ has opposite signs gives
$|b|\beta\le M_0+|a|M_n$. Two
further types apply (i) with $\ell=1$ on a disk $|z-\xi|\le\rho$ with
real center $\xi$. There the coefficients $\delta_n$ and $\delta_m$ of
$v$ in the expansions of $\psi_n$ and $\psi_m$ are real; let $e_j$ be
the sum of the moduli of the other coefficients of $\psi_j$. If
$\Real(a\bar b)\,\delta_n\delta_m\ge0$, then
$|a\delta_n+b\delta_m|\ge\sigma|a\delta_n|+\tau|b\delta_m|$ for all
$\sigma,\tau\ge0$ with $\sigma^2+\tau^2\le1$. If $F$ has no zero in the
disk, the term of first order of $a\psi_n+b\psi_m$ cannot dominate the
rest of $F$, and Rouch\'e's theorem gives, as in (i),
\[
 |a|\,(\sigma|\delta_n|-e_n)+|b|\,(\tau|\delta_m|-e_m)
 \le|1+2\xi|+2\rho .
\]
The second type is the same inequality for $e^{-z^2/2}F$, which has the
same zeros as $F$; every term of this inequality has the positive
factor $e^{-\xi^2/2}$, which the certificates divide out. In this type $\delta_j$ is the
coefficient of $v$ in the expansion of $\phi_j=e^{-z^2/2}\psi_j$, the
right side is a bound for $e^{-z^2/2}(1+2z)$ on the circle, and $e_j$
is replaced by the bound
\[
 \cosh\bigl(\sqrt{Q_j}\bigr)\,|\phi_j(\xi)|
 +\Bigl(\frac{\sinh\sqrt{Q_j}}{\sqrt{Q_j}}-1\Bigr)|\delta_j|,
 \qquad Q_j=\rho^2\bigl(|2j+1-\xi^2|+2|\xi|\rho+\rho^2\bigr),
\]
for the rest of $\phi_j$ on the circle. It follows from the
differential equation $\phi_j''+(2j+1-z^2)\phi_j=0$ by iterating the
equivalent integral equation along the radii of the
disk (Lemma~\ref{app:tailA:volterra}). Finally,
Giroux's inequality~\cite{giroux}, which we quote
from~\cite[Theorem~B]{gs02}, bounds the sum of the heights of the zeros
of a polynomial by the coefficients of its orthogonal expansion. For
$F$ with $b\ne0$ it states (in the $\psi$-basis,
$1+2z=\psi_0+\sqrt2\,\psi_1$) that the heights of the $m$ zeros have a sum
of at most $\sqrt{m/2}\,\sqrt{3+|a|^2}/|b|$. If $F$ has no zero in the
strip, each of these heights is at least $87/100$, and
$\sqrt{3+|a|^2}\le\sqrt3+|a|$, so that
\[
 \tfrac{87}{100}\sqrt{2m}\,|b|\le\sqrt3+|a| .
\]
This holds trivially when $b=0$. A certificate lists a few circles for each of the two cases
$\Real(a\bar b)\ge0$ and $\Real(a\bar b)\le0$, such that in each case
the inequalities have no common solution with $|a|,|b|\ge0$; this is
decided by eliminating $|b|$ and then $|a|$ from these linear
inequalities (Fourier--Motzkin elimination) in exact arithmetic.

\emph{(b) Ratio charts.} If $a=b=0$, the zero is $-1/2$. Otherwise
multiply $\psi_n$ and $\psi_m$ by fixed positive constants, and divide
$F$ by the larger in modulus of its two coefficients with respect to
these multiples. This gives
\begin{equation}\label{eq:chart}
 \Psi_1+\chi\Psi_2+\kappa\,(1+2z),\qquad |\chi|\le1,\quad\kappa\in\C,
\end{equation}
where $\Psi_1$ and $\Psi_2$ are the two multiples, in one of the two
orders. Conjugation allows us to assume that $\Imag\chi\ge0$. The certificate
covers this half-disk of $\chi$ by squares, and for each square it
gives two disks with real centers and radii less than $87/100$. The
first disk is centered at $-1/2$. By (iii), if the polynomial has no
zero in it, then $|\kappa|$ is at most an explicit bound. The second is
a disk in which, for every $\chi$ of the square and every $\kappa$
within this bound, one coefficient of positive order dominates as in
(i). Here (i) is applied to the product of the polynomial with
$e^{-z^2/2}$, as in the second type of (a). The Taylor coefficients of $e^{-z^2/2}\Psi_1$ and $e^{-z^2/2}\Psi_2$ up to
order ten are computed exactly from their differential equation. The sum of the moduli of all the others is
bounded by Cauchy's estimate on the disk of twice the radius, on which
the same equation bounds $|\phi_j|$. So there is a
zero in one of the two disks.

\emph{(c) Transfer from the trinomial, for $n\le7$.} The trinomial part
of $F$ has a zero in the strip that no small perturbation removes, and
the term with $\psi_m$ is shown to be small. A constant
multiple of $F$ has the form $F_0+b_0\psi_m$, where $b_0\in\C$ and the
trinomial part is $F_0=(1+2z)+\vartheta\Psi$ or
$F_0=\Psi+\vartheta\,(1+2z)$ with $|\vartheta|\le1$; here $\Psi$ is a
fixed real multiple of $\psi_n$. Conjugating $F$ if necessary, we may
assume that $\Imag\vartheta\ge0$. For each $n$ the records contain a
subdivision of the rectangle $|\Real\vartheta|\le1$,
$0\le\Imag\vartheta\le1$ into squares and, for each
square, a disk which lies in the strip and in $|z|\le5/4$, and on which
a coefficient of $F_0$ of positive order dominates as in (i), by a
margin greater than $1/64$. So $F_0+g$ has a zero in this disk for
every polynomial $g$ with $|g|<1/64$ on $|z|\le5/4$. On the other hand,
choose a circle as in (ii) for $\psi_m$, of radius less than
$87/100$. If $F$ has no zero in the strip, then by (ii) the number $|b_0|$
is at most the maximum of $|F_0|$ on this circle divided by the lower
bound of (ii). The certificate verifies that this bound gives
$|b_0\psi_m|<1/64$ on $|z|\le5/4$, a contradiction. One such inequality for each pair
suffices when $n=2,\dots,7$ and $m$ is at least $24,26,29,30,33,34$,
respectively. For the $75$ pairs with smaller $m$, down to
$16,18,14,17,17,19$, respectively, the same argument is carried out on
each square separately, with a disk and a circle chosen for that
square. The $58$ pairs with $n\le7$ and still smaller $m$ are covered
by (d).

\emph{(d) Winding rectangles.} Bring $F$ to the form \eqref{eq:chart}
again (the normalizing constants differ from those of (b)). By (iii), a
circle about $-1/2$ again bounds $|\kappa|$, if $F$ has no zero in the
strip. The certificate
covers the set of these pairs $(\chi,\kappa)$ by boxes, and for each
box it gives a rectangle with vertices $x_1\pm iy'$ and $x_2\pm iy'$,
where $x_1<x_2$ are real and $y'\le55/64$. The boundary of the rectangle is cut
into short segments. For each segment an exact inequality shows that,
for all $(\chi,\kappa)$ in the box, the values of the polynomial
\eqref{eq:chart} on the segment lie in a disk that does not contain the
origin. In particular the disk contains the values of the polynomial of
the box's center at the two endpoints, and so the chord joining them. As the disk does not contain the
origin, the image of the boundary winds about the origin as often as the
closed polygon through these endpoint values. The winding number of
this polygon, computed exactly, is positive, and the argument principle
gives a zero in the rectangle. For some boxes, which occur only for
$n=2$ and $n=3$, the certificate instead subdivides the box and applies
(i) on a disk.

The classes of the table are disjoint and together contain all
$100{,}118$ pairs~\cite{records}. Every inequality is checked in exact rational arithmetic by two separately written programs
in~\cite{records}; its file READ\_FIRST names them for each class.
In (b), (c) and (d) the squares and boxes are the leaves of dyadic
subdivisions of a few fixed closed squares and boxes that cover the region of the
parameters, and the programs visit every leaf; so no part of the region
is left out.

\paragraph{Equal-value points.}
Several pairs with $m\le6$ are treated with real points of the
following kind. Let $\nu<\nu'$ be real numbers, different from $-1/2$,
at which $H_n/(2z+1)$ takes equal values and $H_m/(2z+1)$ takes equal
values. Then $F/(2z+1)=1+aH_n/(2z+1)+bH_m/(2z+1)$ takes equal values at
$\nu$ and $\nu'$ for all $a,b$. So, if $F$ has no real zero,
$F(\nu')/F(\nu)=(2\nu'+1)/(2\nu+1)$. For a nonreal point $z=x+iy$ put
\[
 \theta(z)=\int_\nu^{\nu'}\frac{y\,dt}{(t-x)^2+y^2} .
\]
Its absolute value is the angle that the interval $[\nu,\nu']$
subtends at $z$, and it has the sign of $y$. As $t$ runs from $\nu$ to
$\nu'$, the argument of $t-z$ changes by $\theta(z)$. Hence the argument
of $F(t)$ changes by $\sum_k\theta(z_k)$, the sum over the zeros of $F$
with multiplicity, and this sum is an odd multiple of $\pi$ if
$-1/2$ lies between $\nu$ and $\nu'$, and an even multiple otherwise.
If the interval has midpoint $\mu$ and half-length $s$, then
\begin{equation}\label{eq:cot}
 \cot|\theta(x+iy)|=\frac{(x-\mu)^2+y^2-s^2}{2|y|s} .
\end{equation}

\paragraph{The indices $m\le6$.}
For $m\le6$ the pair $(2,3)$ has been treated in
Section~\ref{sec:cubic}; the bounds below not given by certificates are
proved in Appendices~\ref{app:small} and~\ref{app:p25}. For the other nine pairs, and all $a,b$, we
have: $\Ht(F)<\sqrt3/2$ for $(2,4)$; $\Ht(F)<5/7$ for $(3,4)$;
$\Ht(F)<87/100$ for $(2,5)$; $\Ht(F)<29491/32768$ for $(3,5)$;
$\Ht(F)<17/20$ for $(4,5)$; $\Ht(F)<57016/65536$ for $(2,6)$, $(3,6)$
and $(4,6)$; and $\Ht(F)<43/50$ for $(5,6)$. For $(2,4)$, Lemma~\ref{app:small:lem:24} shows that the largest height is attained by the quartics with the zeros $z_*,z_*,z_*,-3z_*$,
where $z_*$ is a nonreal zero of $12z^4+16z^3+12z^2-3$; their height
is $|\Imag z_*|=0.8286\ldots<\sqrt3/2$. For $(3,4)$,
$(4,5)$ and $(5,6)$ we use equal-value points. For $(3,4)$,
Lemma~\ref{app:small:lem:34} compares the changes of the argument of $F$
along three intervals $[\nu,\nu']$. For $(4,5)$
and $(5,6)$, if $F$ has no real zero, each pair $\nu<\nu'$ of equal-value
points gives $\prod_k(\nu'-z_k)/(\nu-z_k)=(2\nu'+1)/(2\nu+1)$ over the
zeros $z_k$ of $F$, with multiplicity; combining two, respectively five,
such pairs fixes the product of $|\mathcal K|$ over the
zeros of $F$, for a rational function $\mathcal K$ with real zeros and poles. For
$(4,5)$ this product exceeds $240^5$, while $|\mathcal K|<240$ wherever
$|\Imag z|\ge17/20$; for $(5,6)$ it exceeds $(181/100)^6$, while
$|\mathcal K|<181/100$ wherever $|\Imag z|\ge43/50$
(Lemmas~\ref{app:small:lem:45} and~\ref{app:small:lem:56}). Since $F$ has
at most five, respectively six, zeros, one of them lies in the strip.

For the three sextic pairs and for $(3,5)$ we use three charts. For a
sextic pair, write $F$ in a fixed basis of the span of $1+2z$, $H_n$
and $H_6$, given in~\cite{records}, and divide by its coefficient of largest
modulus in this basis. For $(3,5)$,
write $F$ in the basis $P_1=z+1/2$, $P_3=z^3+3/4$, $P_5=z^5+15/8$, by
$1+2z=2P_1$, $H_3=8P_3-12P_1$ and $H_5=32P_5-160P_3+120P_1$, and divide
by its coefficient of largest modulus in this basis. In each chart the
two other coefficients have modulus at most one. The certificates cover
each chart by boxes and apply (i) above on a disk for each box. The
centers $\xi$ and radii $\rho$ of these disks have denominator $65536$,
and $|\Imag\xi|+\rho$ is at most $57016/65536$ for the sextic pairs and
at most $58982/65536=29491/32768$ for $(3,5)$~\cite{records}.

For $(2,5)$ we use one interval of equal-value points. If $b=0$, then
$F$ has the real zero $-1/2$ or is a trinomial, and $\Ht(F)\le K$ by
Schmeisser's theorem~\cite{gs}. If $b\ne0$, let $S$ be the zero of
$2S^3-5S^2-4S+1$ in $(0,1/4)$. The real interval with midpoint
$X=(S-1)/2$ and half-length $s_*=\sqrt{1+S^2}/2$ contains $-1/2$, and
its endpoints are equal-value points for $(2,5)$. If the strip
$|\Imag z|<0.87$ contained no zero, then, after conjugation, the signed
angles $\theta(z_k)$ would have a sum of at least $\pi$, while by
\eqref{eq:cot} each of them is less than
$\theta_*=\operatorname{arccot}(5/9)$ in absolute value. Counting these
angles, with the identities $\sum z=0$ and $\sum z^2=10$ for the five
zeros, shows that exactly three zeros are upper (in the upper half-plane), that their angles have
a sum less than $3\theta_*$, and that the two lower angles each exceed
$\arctan(1/35)$ in absolute value. Since
$\tan(3\theta_*-\pi)=27/545<1/20<\tan(2\arctan(1/35))$, the signed sum is
less than $\pi$, a contradiction. Lemma~\ref{app:p25:25} gives the
details.

Together the three ranges prove Proposition~\ref{prop:gap}. With
Section~\ref{sec:cubic}, this completes the proof of
Theorem~\ref{thm:main}.

\ifexpanded %

\section{The exceptional quintic}\label{sec:quintic}
By Proposition~\ref{prop:gap}, every index pair other than $(2,3)$ has
height less than $9/10$. This section finds the exact largest height of
these pairs.

\begin{theorem}\label{thm:second}
Among the pairs $(n,m)\ne(2,3)$ the largest value of $\Ht(F_{n,m})$ is
\[
 h_0=0.87004537354988188745\ldots,
\]
a real algebraic number specified exactly below. It is attained by
exactly two polynomials, which are conjugate, have Hermite indices
$(3,5)$ and have degree five. One of them has a double zero on the upper
boundary line of the strip $|\Imag z|\le h_0$ and a simple zero on the
lower one; its two remaining zeros have absolute imaginary part strictly
greater than $h_0$.
\end{theorem}

It is necessary to exclude the whole index pair $(2,3)$ and not only the
two extremal cubics, because cubics near an extremal one have nearest
zeros at distances arbitrarily close to $h$, by the continuity of the
zeros of a polynomial of fixed degree. Since every pair outside
$\{(2,3),(3,5)\}$ has height less than $87/100$
(Proposition~\ref{prop:gap}), and $87/100<h_0$, it remains to prove the
case $(3,5)$: the largest value of $\Ht(F_{3,5})$ is $h_0$, attained
exactly by two conjugate quintics.
If $b=0$, then $F_{3,5}$ is a trinomial or has a real zero, and
$\Ht(F_{3,5})\le K<0.87$ by Schmeisser's theorem~\cite{gs}. So let $b\ne0$.
The proof runs as follows. We bring the polynomial to a normal form and
define $h_0$ as the height of one explicit quintic, the candidate. Four
real points (Lemma~\ref{lem:nodes}) show that a quintic of height at least $0.87$ has three zeros on
one side of the real axis, two on the other, and all of them in a fixed
disk; so a quintic of largest height exists. Such a quintic touches the
boundary of its zero-free strip in exactly three zeros, counted with
multiplicity, two on one line and one on the other. An exact computation places these three zeros
near those of the candidate, and a local estimate shows that there the
candidate is the only quintic of height at least $h_0$.

\paragraph{A normal form.}
Dividing $F_{3,5}$ by $32b$ gives the monic quintic
\begin{equation}\label{eq:normal}
 P(z)=G(z)+CA(z)+EB(z),\qquad
 G=z^5-15z/4,\quad A=z^3-3z/2,\quad B=2z+1 ,
\end{equation}
where $E=1/(32b)$ and $C=a/(4b)-5$. Conversely, all complex numbers $C$
and $E\ne0$ occur, with $b=1/(32E)$ and $a=4b(C+5)$. Written out,
$P=z^5+Cz^3+(2E-3C/2-15/4)z+E$. The coefficients of $z^4$ and $z^2$
vanish. Hence the zeros $z_1,\dots,z_5$ of $P$ satisfy
\begin{equation}\label{eq:powersums}
 z_1+\dots+z_5=0,\qquad z_1^3+\dots+z_5^3=0 .
\end{equation}
In this section a \emph{quintic} is a polynomial \eqref{eq:normal} with
$E\ne0$, and its height is $\Ht(P)$. We call the zeros of a quintic
with positive imaginary part \emph{upper} and those with negative
imaginary part \emph{lower}. If the quintic has height $y>0$, its zeros
on the two lines $|\Imag z|=y$ are its \emph{contacts}.

\paragraph{The number $h_0$.}
If $r$ is a double zero of $P$, eliminating $E$ from $P(r)=P'(r)=0$ gives
\[
 L=16r^3+12r^2-6,\quad N=15-20r^4-32r^5,\quad
 C=N/L,\quad E=4r^5+2Cr^3 ,
\]
and $P(z)=(z-r)^2Q(r,z)$ with
$Q(r,z)=z^3+2rz^2+(3r^2+C)z+4r^3+2rC$. Here $L(r)\ne0$: we have
$C\,L(r)=N(r)$, and $L$ and $N$ have no common zero, since
$(192r^4+8r^3+186r^2+40r-27)L+(96r^2+16r+86)N=1452$. So the quintics with a double
zero form a family with the one complex parameter $r$. In this family we
look for a quintic whose double zero $r=x+iy$ and one simple zero
$\zeta=s-iy$ lie on the two lines at the same height $y$, and for which
this height cannot be increased by moving $r$. Define $(x_0,h_0,s_0)$ as
the unique real solution $(x,y,s)$ of
\begin{equation}\label{eq:local}
 \Real Q(r,\zeta)=\Imag Q(r,\zeta)=0,\qquad
 \Imag\!\left(Q_r(r,\zeta)\overline{Q_z(r,\zeta)}\right)=0
\end{equation}
in the closed cube of radius $10^{-8}$ in the maximum norm about
\[
 ( -0.707163467293,\quad 0.870045373550,\quad 1.639753235047 ).
\]
Here $C=N/L$ is a function of $r$, and $Q_r$ includes its derivative. The first two
equations say that $\zeta$ is a zero of the quintic. The last equation
says that the derivative $-Q_r/Q_z$ of the simple zero $\zeta$ with
respect to the double zero $r$ is real; if it were not real, a small
change of $r$ would increase both heights. At the candidate it is
positive (proof of Lemma~\ref{lem:peak}). The cube and the equations
define $h_0$ exactly; the digits above are rounded.

That \eqref{eq:local} has exactly one solution in the cube is proved by
exact arithmetic~\cite{records}, as follows. We replace $Q$ by the
polynomial $LQ$; since $(LQ)_r=LQ_r$ and $(LQ)_z=LQ_z$ where $Q=0$, this
multiplies the last equation by $|L|^2$. We map the cube affinely onto
$[-1,1]^3$ and write the system so obtained as $\Xi=0$. Summing absolute
values of coefficients shows that on $[-1,1]^3$ each component of
$\mathrm{id}-\Xi'(0)^{-1}\Xi$ has
absolute value less than $1/2$, and so has each absolute row sum of its
derivative. So this map is a contraction of $[-1,1]^3$ into itself, and
its unique fixed point is the only zero of $\Xi$ there.
The same calculation isolates the two remaining zeros of this quintic in
disks of radius $10^{-5}$ centered at $-0.721582+0.919236i$ and
$0.496156-1.789281i$; they are simple and have height greater than
$h_0$. Thus the formulas for $C,E,a,b$ above give a polynomial $F_{3,5}$
of height $h_0>0.87$, which we call the \emph{candidate}. The number
$h_0^2$ is algebraic of degree 57: it is the only zero in
$[7569/10000,81/100]$ of an irreducible polynomial of degree 57 with
integer coefficients, which is computed by exact elimination
in~\cite{records}.
Appendix~\ref{sec:algebraic} describes the elimination.
The norm of $h_0^2$ is negative~\cite{records}, so $h_0^2$ is not a
square in the number field that it generates, and $h_0$ has degree 114.

\begin{figure}[htbp]
\centering\includegraphics[width=.91\linewidth]{quintic.pdf}
\caption{The extremal quintic of Theorem~\ref{thm:second}. Of its five
zeros counted with multiplicity, exactly three lie on the dashed lines
$|\Imag z|=h_0$. The enlargement separates the double zero from a nearby
simple zero strictly above it. Conjugation gives the second extremal
quintic.}
\label{fig:quintic}
\end{figure}

\paragraph{Four real nodes.}
The next lemma holds for all quintics at once. It is the source of every
bound on their zeros in this section.

\begin{lemma}\label{lem:nodes}
There are real numbers $\nu_1<\nu_2<\nu_3<\nu_4$, lying respectively in the
intervals
\[
 (-1.596,-1.595),\quad(-0.258,-0.257),\quad(-0.173,-0.172),\quad
 (1.587,1.588),
\]
such that every polynomial \eqref{eq:normal} satisfies
\[
 P(\nu_2)\,B(\nu_1)=P(\nu_1)\,B(\nu_2),\qquad
 P(\nu_4)\,B(\nu_3)=P(\nu_3)\,B(\nu_4),
\]
and $B(\nu_2)/B(\nu_1)<0$ and $B(\nu_4)/B(\nu_3)>0$.
\end{lemma}
\begin{proof}
Let $\nu\ne \nu'$ be two points, different from $-1/2$, at which $A/B$
takes the same value and $G/B$ takes the same value. Then
$P/B=G/B+C\,A/B+E$ takes the same value at $\nu$ and at $\nu'$, for all
$C$ and $E$. Write $S=\nu+\nu'$ and $p=\nu \nu'$. Clearing denominators in
$A(\nu)/B(\nu)=A(\nu')/B(\nu')$ and dividing by $\nu-\nu'$ gives
$p\,(2S-1)=3/2-S^2$. Doing the same for $G$ and substituting $p$ gives
\[
 10S^4-27S^2+12S-3=0 .
\]
This quartic has two real roots, $S=-1.853\ldots$ and $S=1.414\ldots$,
and two nonreal roots, of modulus less than $0.35$. For each real root,
$\nu$ and $\nu'$ are the roots of $z^2-Sz+p$; they are real and lie in
the stated intervals. Finally $B(z)=2z+1$ changes sign only at $-1/2$,
which lies between $\nu_1$ and $\nu_2$ and to the left of $\nu_3$.
\end{proof}

Put $I=[\nu_1,\nu_2]$ and $J=[\nu_3,\nu_4]$. Let $m_I$ be the midpoint of
$I$ and $s_I$ its half-length; then $s_I<0.67$. For a nonreal point
$z=x+iy$ put
\[
 \theta_I(z)=\int_I\frac{y\,dt}{(t-x)^2+y^2} .
\]
Its absolute value is the angle that $I$ subtends at $z$, and it is
positive above the real axis and negative below. Define $\theta_J$ in
the same way.

\begin{lemma}\label{lem:parity}
Let $P$ be a polynomial \eqref{eq:normal} without real zeros. Then
$\sum_k\theta_I(z_k)$ is an odd multiple of $\pi$, and
$\sum_k\theta_J(z_k)$ is an even multiple of $\pi$.
\end{lemma}
\begin{proof}
As $t$ runs through $I$, the argument of $t-z_k$ changes by
$\theta_I(z_k)$. So $\sum_k\theta_I(z_k)$ is the change of the argument
of $P(t)$ along $I$. By Lemma~\ref{lem:nodes} the quotient
$P(\nu_2)/P(\nu_1)$ is a negative real number, and the change is an odd
multiple of $\pi$. On $J$ the quotient is positive.
\end{proof}

\begin{lemma}\label{lem:split}
Let $P$ be a quintic of height at least $0.87$. Then three of its zeros
lie on one side of the real axis and two on the other. All five zeros
lie in $|z|<5.6$, and $|E|\ge0.87^5$.
\end{lemma}
\begin{proof}
The imaginary parts of the zeros have sum zero by
\eqref{eq:powersums}, so the zeros do not all lie on one side.
Suppose that four lie above the real axis and one below; the opposite
case follows by conjugating the coefficients. The sum
$\sum_k\theta_I(z_k)$ is greater than $-\pi$, because its only negative
term has absolute value less than $\pi$. By Lemma~\ref{lem:parity} it is
at least $\pi$. Now $I+10/7\subset J$, and for $y\ge4/5$ and real $v$
\[
 5(v^2+y^2)>(v+10/7)^2+y^2 ,
\]
by completing the square. Hence $\theta_J(z)>\theta_I(z)/5$ for every
$z$ with $\Imag z\ge4/5$, and the four upper zeros contribute more than
$\pi/5$ to $\sum_k\theta_J(z_k)$. The fifth zero has height at least
$4\cdot0.87$, since the imaginary parts sum to zero, and so
$|\theta_J|$ is at most $|J|/(4\cdot0.87)<\pi/5$ for it. Thus
$\sum_k\theta_J(z_k)>0$, and by Lemma~\ref{lem:parity} it is at least
$2\pi$. Altogether the four upper zeros have
$\sum(\theta_I+\theta_J)\ge3\pi$. But $I\cup J\subset[-1.6,1.6]$, so
at a point of height at least $0.87$ the two intervals together subtend
an angle of at most $2\arctan(1.6/0.87)<3\pi/4$, so the four upper
zeros give less than $3\pi$. This is a contradiction, and the zeros
split three to two.

Conjugating if necessary, let three zeros lie above the real axis. At a
point $x+iy$ the angle $\theta$ subtended by $I$ satisfies
\[
 \cot\theta=\frac{(x-m_I)^2+y^2-s_I^2}{2|y|s_I} .
\]
For $|y|\ge0.87$ this is greater than $13/50$, so
$|\theta_I(z_k)|<M=\operatorname{arccot}(13/50)<\pi/2$ for all five
zeros. The two lower zeros contribute more than $-2M>-\pi$ to
$\sum_k\theta_I(z_k)$. By Lemma~\ref{lem:parity} this sum is at least
$\pi$, so the three upper angles have sum at least $\pi$, and each of
them exceeds $\pi-2M>0$. The points of the upper half-plane at which
$I$ subtends an angle $\theta$ form an arc of the circle with center
$m_I+is_I\cot\theta$ and radius $s_I\csc\theta$. Hence the three upper
zeros lie in a bounded set. Let $U$ be their sum; then
$|\Imag U|\ge3\cdot0.87=2.61$. By \eqref{eq:powersums} the two lower
zeros have sum $-U$, and the sum of their cubes is known as well, which
gives their product after division by $3U$. So the lower zeros are
bounded too. Made explicit, these estimates give $|z_k|<5.6$
for all $k$ (Lemma~\ref{app:sec4:roots}). Finally $|z_k|\ge0.87$ for each $k$, and
$E=-z_1\cdots z_5$.
\end{proof}

By Lemma~\ref{lem:split} the quintics of height at least $0.87$ form a
compact set of polynomials, on which $E$ stays away from zero. It
contains the candidate. Hence $\Ht$ attains a largest value on the
quintics, and this value is at least $h_0$. It remains to show that a
quintic of largest height is the candidate or its conjugate.

\paragraph{The contacts of a quintic of largest height.}
From now on let $P$ be a quintic of largest height, and let $y$ be its
height; thus $y\ge h_0>0.87$. By Lemma~\ref{lem:split} we may assume,
after conjugating the coefficients, that three zeros of $P$ are upper
and two are lower.

\begin{lemma}\label{lem:contacts}
Counted with multiplicity, $P$ has exactly two upper contacts and one
lower contact.
\end{lemma}
\begin{proof}
\emph{At least three contacts.} When the coefficients change by small
amounts $dC,dE$, a simple zero $z$ of $P$ moves, to first order, by
$-(A(z)\,dC+B(z)\,dE)/P'(z)$. Suppose first that the only contact is a
simple zero. Since $B$ does not vanish there, a suitable $dE$ moves it
away from the real axis. Suppose next that the contacts are two distinct
simple zeros $\alpha,\beta$. If the vectors $(A(\alpha),B(\alpha))$ and
$(A(\beta),B(\beta))$ are linearly independent, suitable $dC,dE$ move
both contacts away from the real axis. If they are dependent, then
$A/B$ takes the same value at $\alpha$ and $\beta$, and so does $G/B$,
because $P(\alpha)=P(\beta)=0$. By the proof of Lemma~\ref{lem:nodes},
$S=\alpha+\beta$ is then a root of $10S^4-27S^2+12S-3$. If $\alpha$ and
$\beta$ lie on the same line, then $|\Imag S|=2y>1.74$, but the nonreal
roots of the quartic have modulus less than $0.35$. If they lie on
opposite lines, then $S$ is real, and $\alpha,\beta$ are two of the real
numbers of Lemma~\ref{lem:nodes}. Both cases are impossible. Suppose
finally that the only contact is a double zero $r$. Then $L(r)\ne0$, as
shown before \eqref{eq:local}. So the coefficients $C=N/L$ and $E$ are analytic
functions of the double zero near $r$, and the double zero can be moved
away from the real axis. In all three cases the zeros that are not
contacts stay farther from the real axis than the contacts, by
continuity, so the height increases. This contradicts the choice of $P$.

\emph{Not two lower contacts.} The imaginary parts of the zeros sum to
zero. Two lower zeros of height $y$ cannot balance three upper zeros of
height at least $y$.

\emph{Not three upper contacts.} Any two upper contacts of $P$ can be
written $x\pm\sqrt q+iy$ with $x$ real and $q\ge0$. Since the three
upper angles $\theta_I$ have sum at least $\pi$, the cotangent formula in the proof of Lemma~\ref{lem:split} gives, for every such
pair (Lemma~\ref{app:sec4:pair}),
\begin{equation}\label{eq:pairangle}
 (x-m_I)^2<3s_I^2-y^2,\qquad q<3s_I^2-y^2<0.591 .
\end{equation}
In particular $y^2<3s_I^2<1.35$, which also follows from
$3\cdot2\arctan(s_I/y)>\pi$. Suppose now that all three upper zeros are
contacts. Let $\mu$ be their mean, so that $\Imag\mu=y$, let
$\varepsilon_1,\varepsilon_2,\varepsilon_3$ be their real parts minus
$\Real\mu$, and write the two lower zeros as $-3\mu/2\pm\omega$; this is
possible by the first relation of \eqref{eq:powersums}. The second
relation of \eqref{eq:powersums} then reads
\[
 \varepsilon_1\varepsilon_2\varepsilon_3
 =\tfrac54\mu^3+3\mu\omega^2
 -\mu\,(\varepsilon_1^2+\varepsilon_2^2+\varepsilon_3^2).
\]
Its left side is real. Taking imaginary parts, and using
\eqref{eq:pairangle} for the three pairs of upper zeros and
$|\Imag\omega|\le y/2$ (both lower zeros have height at least $y$),
gives a bound for $\Real\mu$ and for $\Real\omega$, which puts the real
parts $-\tfrac32\Real\mu\pm\Real\omega$ of both lower zeros in
$[-3,3]$ (Lemma~\ref{app:sec4:lower}). The imaginary parts of the lower zeros are
$-ky$ and $-(3-k)y$ with $1\le k\le3/2$.
The numbers
$\varepsilon_j$ are real and have sum zero, so they are the roots of the
cubic $t^3-\tfrac12\Sigma_2\,t-\Pi$, where
$\Sigma_2=\varepsilon_1^2+\varepsilon_2^2+\varepsilon_3^2$ and
$\Pi=\varepsilon_1\varepsilon_2\varepsilon_3$. The imaginary and the
real part of the last display express $\Sigma_2$ and $\Pi$ through
$\mu$ and $\omega$, that is, through the two lower zeros. Since the
cubic has three real roots, $\Sigma_2^3\ge54\,\Pi^2$.
Two further real equations hold: the real and
the imaginary part of the relation, contained in \eqref{eq:normal},
that the coefficient of $z$ in $P$ is $2E-\tfrac32C-\tfrac{15}4$. So
the four real parameters (the real parts of the two lower zeros, $k$ and
$y^2$) satisfy one inequality and two equations. An exact
computation~\cite{records} shows, by sign bounds on a subdivision of
their box $[-3,3]^2\times[1,3/2]\times[0.7569,1.35]$, that these three
conditions cannot hold together on the closed box, including the case
of a repeated $\varepsilon_j$. Two independent programs do this, with
$1{,}540$ and $9{,}868$ boxes.

Thus there are at least three contacts, at most one of them lower and
at most two upper.
\end{proof}

\paragraph{Reduction to a neighborhood of the candidate.}
By Lemma~\ref{lem:contacts} the contacts of $P$ are two upper zeros
$r\pm\sqrt q$ and one lower zero $\zeta$, where
\[
 r=x+iy,\qquad q\ge0,\qquad \zeta=s-iy .
\]
The case $q=0$ is a double upper contact.

\begin{lemma}\label{lem:box}
The contacts of $P$ satisfy
\[
 |x+0.707163467293|\le0.05999,\qquad
 y\le0.870045373550+0.00999,\qquad q\le1/50 .
\]
\end{lemma}
\begin{proof}
Let $e_1=2r+\zeta$, $e_2=r^2-q+2r\zeta$ and $e_3=(r^2-q)\zeta$ be the
elementary symmetric functions of the three contacts; note that
$\Imag e_1=y$. By \eqref{eq:powersums} the two remaining zeros have sum
$-e_1$ and product $e_2-e_3/e_1$. Expressing that $P$ has the form
\eqref{eq:normal} gives the complex equation
\begin{equation}\label{eq:contactid}
 (4e_2+8e_3+6)(e_1e_2-e_3)+e_1\{-4e_1e_3+6(e_2-e_1^2)+15\}=0 .
\end{equation}
Let $\delta=e_1^2-4(e_2-e_3/e_1)$ be the square of the difference of the
two remaining zeros. One of them is upper, of height at least $y$. The
other is lower, and its height is at least $2y$, because the imaginary
parts of all five zeros sum to zero. So their imaginary parts differ by
at least $3y$, which gives
\begin{equation}\label{eq:separation}
 (\Imag\delta)^2\ge36y^2(\Real\delta+9y^2).
\end{equation}
By Lemmas~\ref{lem:split} and~\ref{app:sec4:pair}, the point
$(x,s,q,y^2)$ lies in the box
\[
 [-1.70,-0.15]\times[-5.6,5.6]\times[0,0.6]\times[0.7569,1.35].
\]
After denominators are cleared, \eqref{eq:contactid} and
\eqref{eq:separation} become polynomial conditions in $(x,s,q,y^2)$. An
exact computation~\cite{records} subdivides the box into $11{,}299$
cells and writes these polynomials in Bernstein form on each cell. On a
cell, a polynomial lies between the least and the greatest of its
Bernstein coefficients, since the basis is nonnegative and sums to
one; so a polynomial that must vanish has no zero on a closed cell where all
its coefficients have one strict sign, and a polynomial that must be
nonnegative is negative on a closed cell where all its coefficients are
negative. This
excludes $11{,}180$ cells. The other $119$ cells lie in the stated
neighborhood.
\end{proof}

\paragraph{The local peak.}
The last lemma compares $P$ with the candidate inside the neighborhood
of Lemma~\ref{lem:box}. Write $r_0=x_0+ih_0$, and consider quintics with two zeros $r\pm d$
near $r_0$, where $r=r_0+\xi+i\eta$ and $d\ge0$ is real.

\begin{lemma}\label{lem:peak}
Let a quintic have two zeros $r\pm d$ as above, with $|\xi|\le0.06$,
$0\le\eta\le0.01$ and $d^2\le1/50$. Then it has a lower zero
$\gamma$ with
\[
 \Imag\gamma+h_0\ \ge\ 0.005\,\eta+0.25\,\xi^2+0.35\,d^2 .
\]
In particular its height is at most $h_0$, with equality only for the
candidate.
\end{lemma}
\begin{proof}
For $|\xi|\le0.06$, $0\le\eta\le0.01$ and $q=d^2$ in the disk
$|q|\le1/50$, the quintic with the zeros $r\pm d$ is determined by $r$
and $q$. Dividing it by $(z-r)^2-q$ leaves a cubic which has exactly one
zero $\gamma(r,q)$ in the disk of radius $1/10$ about
$1.639753235047-0.870045373550i$, and $\gamma$ is analytic in $r$ and
$q$~\cite{records}. At the candidate, $\gamma(r_0,0)=s_0-ih_0$. The exact calculation
on the cube of \eqref{eq:local} also gives
$\Real\gamma_r(r_0,0)>0.04$~\cite{records}, and the third equation of
\eqref{eq:local} gives $\Imag\gamma_r(r_0,0)=0$. A second exact
calculation~\cite{records} divides this region of $r$ into $96$ equal
rectangles and proves on each that
\begin{align*}
 1.9&<\Imag\gamma_{rr}<3.5, & |\Real\gamma_{rr}|&<1.4 &&\text{at }q=0,\\
 0.35&<\Imag\gamma_q && &&\text{for }|q|\le1/50 .
\end{align*}
Integrate $\gamma_{rr}$ along the segment from $r_0$ to $r$ at $q=0$,
and then $\gamma_q$ along the real segment from $0$ to $d^2$ at fixed
$r$. With $r-r_0=\xi+i\eta$ this gives
\[
 \Imag\gamma+h_0\ \ge\ 0.04\,\eta+0.95\,\xi^2-1.4\,|\xi|\eta-1.75\,\eta^2
 +0.35\,d^2 .
\]
Completing the square in $|\xi|$ shows that the right side is at least
$0.04\,\eta-2.45\,\eta^2+0.25\,\xi^2+0.35\,d^2$, and
$2.45\,\eta^2\le0.035\,\eta$ for $\eta\le0.01$. This is the stated
inequality. If its right side is positive, the lower zero $\gamma$ has
height less than $h_0$. Otherwise $\eta=\xi=d=0$, and the
quintic has the double zero $r_0$; it is the candidate.
\end{proof}

\paragraph{End of the proof for the pair $(3,5)$.}
Let $P$ be a quintic of largest height $y\ge h_0$, with three upper
zeros. By Lemmas~\ref{lem:contacts} and~\ref{lem:box} its upper
contacts are $r\pm d$ with $d=\sqrt q$ real, $|x+0.707163467293|\le
0.05999$, $q\le1/50$ and $h_0\le y\le0.870045373550+0.00999$. Since
$(x_0,h_0)$ differs from $(-0.707163467293,0.870045373550)$ by at most
$10^{-8}$ in each coordinate, $P$ satisfies the hypotheses of
Lemma~\ref{lem:peak} with $\eta=y-h_0$. Hence $y\le h_0$, so
$y=h_0$, and $P$ is the candidate. Undoing the conjugation gives the
second extremal quintic. With Proposition~\ref{prop:gap} this proves
Theorem~\ref{thm:second}.

\fi %

\section*{Discussion}\label{sec:discussion}
Before this paper the strip problem was solved only for the trinomials $1+2z+aH_n(z)$~\cite[Theorem~I]{mt},
\cite[pp.~147--148]{gs}. Szeg\H{o} recorded the quadrinomial case as open in 1975~\cite[p.~158]{szego}.
Theorem~\ref{thm:main} settles the quadrinomials; as for
trinomials, the extremal polynomials are two conjugate cubics. One correction of the record: Tur\'an~\cite[p.~62]{t74}
quotes $1/2$ as Schmeisser's value, but $1/2$ is the least constant for $n=2$ alone, and Schmeisser's constant for all
$n$ is $K=0.52891952\ldots$~\cite[pp.~147--148]{gs}.

Several natural questions remain.

\medskip\noindent\textbf{Conjecture (More Hermite terms).} \emph{There exists an absolute constant $h_3<\infty$ such that every five-term Hermite sum $1+2z+aH_n(z)+bH_m(z)+cH_k(z)$ with $2\le n<m<k$ and $a,b,c\in\C$ has at least one zero in the closed strip $|\Imag z|\le h_3$.}

\smallskip\noindent
We expect that the proof of Proposition~\ref{prop:disk}, with five slots in place
of four, gives a disk, and so a strip, containing a zero of every such polynomial; this paper does not carry this out (a general form of the argument is in a note of the
supplement~\cite{records}). Assuming this conjecture, what is the least half-width $h_3$ of a closed strip
$|\Imag z|\le h_3$ with this property? These polynomials are the simplest of Szeg\H{o}'s ``more general equations''~\cite[p.~158]{szego}; the closest settled cases are
Theorem~\ref{thm:main} for two higher Hermite terms and Schmeisser's theorem for one.

\medskip\noindent\textbf{The other index pairs.} \QuinticPlace{} shows that the largest value of $\Ht(F_{n,m})$ over all pairs
other than $(2,3)$ is $h_0=0.87004537354988\ldots$, attained only for the pair $(3,5)$. What is the supremum of
$\Ht(F_{n,m})$ over the pairs outside $\{(2,3),(3,5)\}$? Lemma~\ref{app:small:lem:24} gives the largest height
$0.8286\ldots$ for the pair $(2,4)$, and Proposition~\ref{prop:gap} bounds every height for these pairs by $87/100$.

\medskip\noindent\textbf{A sharp disk.} Proposition~\ref{prop:disk} shows, by compactness, that some disk $|z|<R$ contains a zero
of every $F_{n,m}$, but it gives no value of $R$. What is the infimum of such $R$?

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author takes full responsibility for the paper.

\appendix

\section{Written proofs}\label{app:proofs}
This appendix proves the analytic estimates that Section~\ref{sec:gap}
states without proof, and gives the written proofs for the five pairs
with $m\le6$%
\ifexpanded %
; Appendix~\ref{app:sec4} proves the steps of Section~\ref{sec:quintic} for the pair $(3,5)$%
\fi %
. Exact computations with explicit rational numbers
(root enclosures, signs of explicit polynomials, lists of Rouch\'e
disks) are checked by programs in the supplement and marked~\cite{records}.
A letter introduced inside a proof is local to that proof.

\subsection{Estimates for the case \texorpdfstring{$n\le m/2$}{n <= m/2} of Lemma~\ref{lem:tail}}\label{app:tailA}

We prove the estimates that Steps~2 and~4 of the case $n\le m/2$ of the
proof of Lemma~\ref{lem:tail} quote, and, at the end, the bound used by
the second type of circle in~(a). The notation is that of
Section~\ref{sec:gap}.

\begin{lemma}[Mehler's bound]\label{app:tailA:mehler}
For every integer $n\ge0$ and every $z=X+iY\in\C$,
$|\psi_n(z)|e^{-X^2/2}\le(1-1/25)^{-1/4}\exp\{-X^2/3+Y^2/4+(n/2)\log5\}$.
\end{lemma}

\begin{proof}
Mehler's formula states that, for real $z_1,z_2$ and $0\le r<1$,
$\sum_{k\ge0}r^k\psi_k(z_1)\psi_k(z_2)
=(1-r^2)^{-1/2}\exp\{(2z_1z_2r-(z_1^2+z_2^2)r^2)/(1-r^2)\}$; see~\cite[(18.18.28)]{dlmf}, where $\psi_k(z_1)\psi_k(z_2)$ is
written $H_k(z_1)H_k(z_2)/(2^kk!)$. Cauchy's estimate for the generating function
$\sum_kH_k(z)t^k/k!=e^{2zt-t^2}$ on $|t|=\sqrt k$, and $k!\le k^k$, give
$|\psi_k(z)|\le(e/\sqrt2)^ke^{2|z|\sqrt k}$ for $k\ge1$ and complex $z$. So for
$r=1/5$ the $k$th term is at most $(e^2/10)^ke^{2\sqrt k(|z_1|+|z_2|)}$,
with $e^2/10<0.74$; so the series converges uniformly on bounded subsets
of $\C^2$, both sides are entire in $(z_1,z_2)$, and as they agree on
$\R^2$ they agree on $\C^2$. Take $z_1=z$, $z_2=\bar z$, $r=1/5$. As $\psi_k$ has real
coefficients, the $k$th term is $5^{-k}|\psi_k(z)|^2\ge0$, and the sum is
at least its term with $k=n$. As $z\bar z=X^2+Y^2$ and
$z^2+\bar z^2=2(X^2-Y^2)$, the exponent is
$\frac{2r}{1+r}X^2+\frac{2r}{1-r}Y^2=X^2/3+Y^2/2$. Hence
$5^{-n}|\psi_n(z)|^2\le(1-1/25)^{-1/2}e^{X^2/3+Y^2/2}$; take square roots
and multiply by $e^{-X^2/2}$.
\end{proof}

\paragraph{The arithmetic of Step~2.} Let $z=X+iY\in\Gamma$. By Step~1,
$\sqrt{9m/5}\le x\le\sqrt{9m/5}+3\pi/\sqrt m$, so $|Y|\le1/\sqrt m$,
$X\ge x-1/\sqrt m>0$ and
$X^2-Y^2\ge(x-1/\sqrt m)^2-1/m=x^2-2x/\sqrt m\ge1.8m-2\sqrt{1.8}>1.8m-2.7$,
the second inequality as $t^2-2t/\sqrt m$ increases for $t\ge1/\sqrt m$.
Lemma~\ref{app:tailA:mehler} gives
$|\psi_n|\le(25/24)^{1/4}e^{X^2/6+Y^2/4+(n/2)\log5}$, Step~1 gives
$|\psi_m|>e^{(X^2-Y^2)/2}/(5\sqrt m)$, and
$X^2/6+Y^2/4-(X^2-Y^2)/2=-(X^2-Y^2)/3+5Y^2/12$. With $Y^2\le1/m$,
$n\le m/2$ and $m\ge450$, it follows that
$|\psi_n/\psi_m|<5(25/24)^{1/4}\sqrt m\,e^{-(0.6-\frac14\log5)m+0.9+5/(12m)}$,
where the exponent is less than $-0.197m+0.901$, as
$0.6-\frac14\log5=0.19764\ldots$; and $5(25/24)^{1/4}e^{0.901}<12.5$, so
$|\psi_n|<12.5\sqrt m\,e^{-0.197m}|\psi_m|$.
Next, $|z|\le x+1/\sqrt m$ gives
$|1+2z|\le(2\sqrt{1.8}+1/\sqrt m+(6\pi+2)/m)\sqrt m<2.78\sqrt m$, so
$|1+2z|/|\psi_m|<2.8\sqrt m\cdot5\sqrt m\,e^{-(1.8m-2.7)/2}
=14e^{1.35}m\,e^{-0.9m}<55m\,e^{-0.9m}$, and
$55m\,e^{-0.9m}<20\sqrt m\,e^{-0.197m}$ because $2.75\sqrt m<e^{0.703m}$
for $m\ge450$.

\begin{lemma}[a zero of the trinomial]\label{app:tailA:rect}
For every integer $n\ge2$ and every $a\in\C$, the trinomial
$G=1+2z+a\psi_n$ has a zero $c$ with $|\Real c|\le2$ and
$|\Imag c|<0.76$.
\end{lemma}

\begin{proof}
Put $w_0=-1/2$. If $a=0$, take $c=w_0$. Let $a\ne0$, and let
$\zeta_1,\dots,\zeta_n$ be the zeros of $G$. Comparing $G(w_0)=a\psi_n(w_0)$
with the leading coefficient $a2^n/\sqrt{2^nn!}$ of $G$ gives
$\prod_k|\zeta_k-w_0|=2^{-n}|H_n(w_0)|$.

\emph{$n=2$.} As $H_2(w_0)=-1$, some zero has $|\zeta-w_0|\le1/2$, and it
lies in the rectangle.

\emph{$n=3$.} As $H_3(w_0)=5$, the product is $5/8$. Suppose that no zero
lies in the rectangle. Then every factor is at least $0.76$, and a factor
with $|\Real\zeta|>2$ exceeds $3/2$; so, since $1.5\cdot0.76^2=0.8664>5/8$,
$|\Imag\zeta_k|\ge0.76$ for $k=1,2,3$. As $\psi_3$ is odd,
$\zeta_1+\zeta_2+\zeta_3=0$; two imaginary parts have the same sign, so
the third has modulus at least $1.52$, and the product is at least
$0.76^2\cdot1.52=0.877952>5/8$, a contradiction.

\emph{$4\le n\le79$.} Let $N=\lceil\sqrt{2n}\rceil$, and let $\Psi$ be the
real multiple of $\psi_n$ with $\Psi(0)=1$ if $n$ is even and
$\Psi'(0)=N$ if $n$ is odd. A constant multiple of $G$ is
$N(z-w_0)+\vartheta_0\Psi$. Dividing by $\vartheta_0$ if $|\vartheta_0|>1$,
and passing to conjugate coefficients if the parameter has negative
imaginary part (this conjugates the zeros, and the rectangle is
symmetric about $\R$), we may take $G$ of the form
$N(z-w_0)+\vartheta\Psi$ or $\vartheta N(z-w_0)+\Psi$ with
$\vartheta\in[-1,1]+i[0,1]$. For each $n$ and each form the
records~\cite{records} divide $[-1,0]+i[0,1]$ and $[0,1]+i[0,1]$, by
repeated quartering, into closed squares ($6{,}598$ in all), and give for
each square a center $\omega$ with real and imaginary parts in
$\frac1{16384}\mathbb Z$, a radius
$\varrho\in\{\frac14,\frac38,\frac12,\frac34,1,\frac32,2\}/N$ and an order
$k\in\{1,2,3,4\}$. Exact rational arithmetic~\cite{records} verifies:
$|\omega|+\varrho<9/10$; $|\Imag\omega|+\varrho<0.76$ (the largest value
is $7753/10240$); and, for every $\vartheta$ in the square, the
coefficient of order $k$ of the polynomial in powers of
$(z-\omega)/\varrho$ exceeds in modulus the sum of the moduli of the
others. The coefficients of order at most $12$ are bounded by their
values at the midpoint of the square, computed with outward rounding,
plus their change over the square; the higher ones through
$l!\,|\gamma_l|\le2^l\max(|\gamma_0|,|\gamma_1|)$ for the Taylor
coefficients $\gamma_l$ of $\Psi(\omega+u/N)$ in $u$, which follows by induction from the recursion
$(l+2)!\gamma_{l+2}=\frac{2\omega}N(l+1)!\gamma_{l+1}+\frac{2(l-n)}{N^2}l!\gamma_l$
of the Hermite equation, whose coefficients have modulus at most $1$,
as $2|\omega|\le N$, $2n\le N^2$ and $\gamma_l=0$ for $l>n$. By Rouch\'e's
theorem, as in~(i) of Section~\ref{sec:gap}, $G$ has $k$ zeros in
$|z-\omega|<\varrho$, and by the first two checks they lie in the
rectangle.

\emph{$n\ge80$.} We show that $G$ has a zero in the disk $|z-w_0|<0.76$,
where $|\Real z|<1.26$ and $|\Imag z|<0.76$. Suppose not. Then neither has
$G^*=1+2z+\bar a\psi_n$, since $G^*(z)=\overline{G(\bar z)}$.

(A) On the circle $|z-w_0|=0.65$ every zero of $G$ or $G^*$ is at distance
at least $0.11$, and $|z|\le1.15$. So $|G'/G|\le n/0.11$ and
$|G''/G|\le n(n-1)/0.11^2$, and, as $L_nG=G+(G''/2-zG')/n$,
$|L_nG/G|\le1+1.15/0.11+(n-1)/(2\cdot0.11^2)<43n$. As $L_n$ annihilates
$\psi_n$, $L_nG=1+2(1-1/n)z=2(1-1/n)(z-w_0)+1/n$; on the circle
$|1+2z|=1.3$ and $|L_nG|\ge1.3(1-1/n)-1/n$, so
$|(1+2z)/L_nG|\le0.65/(0.65(1-1/n)-1/(2n))\le0.65/0.635625<1.03$. The
same holds for $G^*$, as $L_nG^*=L_nG$.

(B) As $G^*=(\bar a/a)G+(1-\bar a/a)(1+2z)$ and $|\bar a/a|=1$, (A) gives
$|G^*/G|\le1+2|(1+2z)/L_nG|\,|L_nG/G|<1+2\cdot1.03\cdot43n<90n$ on the
circle, and likewise $|G/G^*|<90n$.

(C) The function $f=\log(G/G^*)$ has an analytic branch in $|z-w_0|<0.76$.
By (B) and the maximum principle for the harmonic function
$\Real f=\log|G/G^*|$, $|\Real f|<\log(90n)$ on
$|z-w_0|\le0.65$. For real $t$, $G^*(t)=\overline{G(t)}$, so $\Real f(t)=0$
and $f'(t)=2i\frac d{dt}\arg G(t)$. Fix a real $t$ with $|t-w_0|<0.65$ and
put $f_t=\pi(f-f(t))/(4\log(90n))$; then $|\Real f_t|<\pi/4$. As $\tan$
maps $|\Real\zeta|<\pi/4$ into the unit disk, with $\tan0=0$ and
$\tan'0=1$, the Schwarz--Pick lemma for $\tan f_t$ on $|z-w_0|<0.65$ gives
$|f_t'(t)|\le0.65/(0.65^2-(t-w_0)^2)$, that is,
$|\frac d{dt}\arg G(t)|\le(2\log(90n)/\pi)\cdot0.65/(0.65^2-(t-w_0)^2)$
for $|t-w_0|<0.65$.

(D) For $|t-w_0|\le0.25$ the coefficient $2n+1-t^2$ in the equation of
$\phi_n$ exceeds $2n$, and $\beta_n=\pi/\sqrt{2n}\le\pi/\sqrt{160}<0.25$.
By Sturm's comparison theorem with $\sin(\sqrt{2n}\,t)$, every interval
of length $\beta_n$ in $[w_0-0.25,w_0+0.25]$ contains a zero of $\psi_n$. Let
$s_1$ be the largest zero of $\psi_n$ in $[w_0-\beta_n,w_0]$ and $s_2$ the
smallest in $[w_0,w_0+\beta_n]$. As $G(w_0)=a\psi_n(w_0)\ne0$, $s_1<w_0<s_2$, and
$\psi_n$ has no zero in $(s_1,s_2)$; so the comparison on
$[s_1,s_1+\beta_n]$ gives $s_2-s_1<\beta_n$.

(E) $G(s_1)=2(s_1-w_0)<0<2(s_2-w_0)=G(s_2)$. If $a$ is real, $G$ has a zero
in $(s_1,s_2)$, which is excluded. Otherwise $\Imag G=(\Imag a)\psi_n$ has one strict sign
on $(s_1,s_2)$, so $\arg G$ changes by exactly $\pi$ in modulus there.
The function $J(u)=\operatorname{artanh}(u/0.65)$ has derivative
$0.65/(0.65^2-u^2)$ and is convex with $J(0)=0$, so
$J(u_1)+J(u_2)\le J(u_1+u_2)$. Integrating the bound of (C) over
$[s_1,s_2]$ gives
$\pi\le\frac{2\log(90n)}\pi(J(w_0-s_1)+J(s_2-w_0))\le\frac{2\log(90n)}\pi
J(\beta_n)$, that is,
$\pi^2\le2\log(90n)\operatorname{artanh}(\beta_n/0.65)$. At $n=80$ the
right side is $2\log7200\cdot\operatorname{artanh}(0.382099\ldots)
=2\cdot8.8818\ldots\cdot0.40251\ldots<7.2$, and it decreases in $n$:
$\operatorname{artanh}(u)/u$ increases, so
$\operatorname{artanh}(\beta_n/0.65)\le\sqrt{80/n}\operatorname{artanh}(\beta_{80}/0.65)$,
and $\log(90n)/\sqrt n$ decreases. As $\pi^2>9.8$, this is a
contradiction.
\end{proof}

\begin{lemma}[the coefficient $a$ at the zero $c$]\label{app:tailA:recover}
Let $m\ge450$ and $2\le n\le m/2$, let $F=1+2z+a\psi_n+b\psi_m$ have no
zero in the strip $|\Imag z|<0.87$, and let $c$ be a zero of
$1+2z+a\psi_n$ with $|\Real c|\le2$ and $|\Imag c|<0.76$. Then
$F(c)\ne0$, $1<9000\,m^4|F(c)|$ and $1+|a|<110000\,m^{9/2}|F(c)|$.
\end{lemma}

\begin{proof}
As $c$ lies in the strip, $F(c)\ne0$; and $|c|<\sqrt{4+0.76^2}<2.14$.
Put $\varpi=100m/11\ge4090$. By Step~4,
$|F^{(\ell)}(c)/F(c)|\le\varpi^\ell$ for all $\ell$. All quotients below
are taken at $c$. Direct differentiation gives
$(E_*F)'=\frac12F'''-zF''-F'$,
$E_*^2F=\frac14F^{(4)}-zF'''+(z^2-1)F''+zF'$ and
$(E_*^2F)'=\frac14F^{(5)}-zF^{(4)}+(z^2-2)F'''+3zF''+F'$. With $|c|<2.2$,
$|c^2-2|<6.84$ and
$2.2/\varpi+6.84/\varpi^2+6.6/\varpi^3+1/\varpi^4<0.001$,
\[
 \Bigl|\frac{(E_*F)'}F\Bigr|\le\frac{\varpi^3}2+2.2\varpi^2+\varpi
 <0.501\,\varpi^3,\quad
 \Bigl|\frac{(E_*^2F)'}F\Bigr|
 \le\frac{\varpi^5}4+2.2\varpi^4+6.84\varpi^3+6.6\varpi^2+\varpi
 <0.251\,\varpi^5 .
\]

\emph{The bound for $1/|F(c)|$.} Insert
$L_nL_m=1+(1/n+1/m)E_*+E_*^2/(nm)$ in the first identity of Step~4,
divide by $F(c)$, and use $2(1-1/n)\ge1$ and $n\ge2$:
$(1-1/m)/|F(c)|\le\varpi+(\frac12+\frac1m)0.501\,\varpi^3
+0.251\,\varpi^5/(2m)$. In units of $m^4$ the three terms are at
most $10^{-6}$, $0.50223\cdot0.501\cdot(100/11)^3/m<0.43$ and
$0.251(100/11)^5/2<7792.6$; none of them increases with $m$, and
$1/(1-1/m)\le1.0023$. So $1/|F(c)|<7811\,m^4$, and $1<9000\,m^4|F(c)|$.

\emph{The bound for $|a|$.} As $L_mF=F+E_*F/m$, the bounds above give
$|L_mF/F|\le1+(\varpi^2/2+2.2\varpi)/m=(100/11)^2m/2+21<41.33m+21<43m$
and $|(L_mF)'/F|\le\varpi+0.501\,\varpi^3/m<376.41m^2+9.1m<390m^2$.
By the second identity of Step~4,
$a(1-n/m)\psi_n=L_mF-L_m(1+2z)$, where $L_m(1+2z)=1+2(1-1/m)z$ has
modulus at most $1+2|c|<5.4$ at $c$, and its derivative has modulus at
most $2$. With $1<9000\,m^4|F(c)|$ this gives
$|a|(1-n/m)|\psi_n(c)|<43m|F(c)|+5.4<(43m+48600m^4)|F(c)|$ and
$|a|(1-n/m)|\psi_n'(c)|<390m^2|F(c)|+2<(390m^2+18000m^4)|F(c)|$. As
$1-n/m\ge1/2$ and $\sqrt{2n}\ge2$, it follows that
$|a||\psi_n(c)|<(86m+97200m^4)|F(c)|$ and
$|a||\psi_n'(c)|/\sqrt{2n}<(390m^2+18000m^4)|F(c)|$; both bounds are less
than $100000\,m^4|F(c)|$. By Step~4 the larger of $|\psi_n(c)|$ and
$|\psi_n'(c)|/\sqrt{2n}$ is at least $1/\sqrt{m+2}$, so
$|a|<100000\,m^4\sqrt{m+2}\,|F(c)|$. With $1<9000\,m^4|F(c)|$,
$1+|a|<(9000/\sqrt m+100000\sqrt{1+2/m})\,m^{9/2}|F(c)|
<100650\,m^{9/2}|F(c)|<110000\,m^{9/2}|F(c)|$, since
$9000/\sqrt{450}<424.3$ and $100000\sqrt{1+2/450}<100222$.
\end{proof}

\begin{lemma}[$\psi_m$ near the real axis]\label{app:tailA:vertical}
If $m\ge1$, $|\Real c|\le2$ and $|\Imag c|<0.76$, then
$|\psi_m(c)|\le e^{8+0.76\sqrt{2m}}$.
\end{lemma}

\begin{proof}
The Hermite equation $H_m''=2zH_m'-2mH_m$ gives
$\psi_m''=2z\psi_m'-2m\psi_m$. For
real $t$ let $I(t)=\psi_m(t)^2+\psi_m'(t)^2/(2m)$. Then
$I'(t)=2t\,\psi_m'(t)^2/m\le4tI(t)$ for $t\ge0$, so
$I(t)\le I(0)e^{2t^2}$ for $t\ge0$, and for $t\le0$ as $I$ is even. By
the facts at $t=0$ quoted in Step~1, and as $\psi_m$ has the parity of
$m$, $I(0)=\binom m{m/2}2^{-m}\le1$ for even $m$ and
$I(0)=\psi_{m-1}(0)^2\le1$ for odd $m$; so $I\le e^8$ on
$[-2,2]$. The vector $V=(\psi_m,\psi_m'/\sqrt{2m})$ satisfies $V'=CV$
with $C=\bigl(\begin{smallmatrix}0&\sqrt{2m}\\-\sqrt{2m}&2z
\end{smallmatrix}\bigr)$, whose operator norm is at most
$\sqrt{2m}+2|z|$. Write $c=X+iY$. On the segment from $X$ to $c$,
$|z|<2.14$, and Gronwall's inequality gives
$|\psi_m(c)|\le|V(c)|\le|V(X)|e^{(\sqrt{2m}+4.28)|Y|}
\le e^4e^{0.76\sqrt{2m}+3.26}<e^{8+0.76\sqrt{2m}}$, as $|V(X)|=\sqrt{I(X)}\le e^4$ and
$4.28\cdot0.76<3.26$.
\end{proof}

\paragraph{The last inequality of Step~4.} Its constant is
$2200000=20\cdot110000$ (after cancelling $|F(c)|\ne0$). At $m=450$
the logarithm $\log2200000+5\log m+8+0.76\sqrt{2m}-0.197m$ of its right
side is, to four decimals, $14.6040+30.5462+8+22.8-88.65=-12.6998$, and its
derivative $5/m+0.76/\sqrt{2m}-0.197$ decreases and is
$-289/1800$ at $m=450$.

\begin{lemma}[circles of the second type]\label{app:tailA:volterra}
Let $j\ge0$ be an integer, $\xi$ real, $\rho>0$, $Q_j$ as in~(a) of
Section~\ref{sec:gap}, and $\delta_j=\rho\,\phi_j'(\xi)$, the coefficient
of $v$ in $\phi_j(\xi+\rho v)$. Then for $|v|\le1$,
$|\phi_j(\xi+\rho v)-\delta_jv|\le\cosh(\sqrt{Q_j})|\phi_j(\xi)|
+(\sinh(\sqrt{Q_j})/\sqrt{Q_j}-1)|\delta_j|$.
\end{lemma}

\begin{proof}
Let $u(v)=\phi_j(\xi+\rho v)$. Then $u''=-qu$ with
$q(v)=\rho^2(2j+1-\xi^2-2\xi\rho v-\rho^2v^2)$, so $|q|\le Q_j$ on
$|v|\le1$, and Taylor's formula with integral remainder along the radius
from $0$ to $v$ gives
\[
 u(v)=u(0)+\delta_jv-v^2\int_0^1(1-\lambda)\,q(\lambda v)\,u(\lambda v)\,d\lambda .
\]
Let $u_0(v)=u(0)+\delta_jv$, and let $u_{k+1}$ be the integral term with
$u_k$ in place of $u$. As
$\int_0^1(1-\lambda)\lambda^\ell d\lambda/\ell!=1/(\ell+2)!$, induction
gives $|u_k(v)|\le Q_j^k(|u(0)||v|^{2k}/(2k)!+|\delta_j||v|^{2k+1}/(2k+1)!)$
on $|v|\le1$. So $\sum_ku_k$ converges uniformly and solves the integral
equation. The difference of two solutions satisfies it without the term
$u_0$, and the same induction bounds it by its maximum times
$Q_j^k/(2k)!$ for every $k$; so $u=\sum_ku_k$, and
$|u(v)-\delta_jv|=|u(0)+\sum_{k\ge1}u_k(v)|\le|u(0)|\sum_{k\ge0}Q_j^k/(2k)!
+|\delta_j|\sum_{k\ge1}Q_j^k/(2k+1)!$. The two sums are
$\cosh\sqrt{Q_j}$ and $\sinh(\sqrt{Q_j})/\sqrt{Q_j}-1$.
\end{proof}

\subsection{The case \texorpdfstring{$m/2\le n<m$}{m/2 <= n < m} of Lemma~\ref{lem:tail}}\label{app:tailB}

This part proves the estimates that Steps~1 and~2 of the case
$m/2\le n<m$ of the proof of Lemma~\ref{lem:tail} cite, and it gives the
numbers of its Step~3. We keep the assumptions and the notation of that
case. Let $j$ be one of $n$ and $m$, and $j'$ the other one. Put
$\beta_n=a$ and $\beta_m=b$, so that $U_j=\beta_j\psi_j/F$. Then
$|j-j'|=m-n$, $j\ge m/2\ge225$, $j'\le m$ and $\sqrt{2m}\ge30$; and for
every point $z_0$, with $\Omega=\sqrt{2m+16(\Real z_0)^2}$ as in Step~1, we
have $\Omega^2\ge2m\ge900$ and $|\Real z_0|\le\Omega/4$.

\begin{lemma}\label{app:tailB:deriv}
If $|\Imag z_0|\le y_*$, then $|F^{(\ell)}(z_0)/F(z_0)|\le(11\Omega)^\ell$
for $1\le\ell\le4$.
\end{lemma}

\begin{proof}
Let $D=\Omega^{-1}\partial_z$, as in Step~1 of the proof of
Proposition~\ref{prop:disk}, and let $\|g\|_r$ be the maximum of $|g|$ on
the disk $|z-z_0|\le r/\Omega$. Since $7/11+7/30<0.87$, $F$ has no zero on the
disk $|z-z_0|\le7/\Omega$ (Step~1 of that case). On it $|z|\le\Omega/4+y_*+7/\Omega$, so that
$|2z/\Omega|\le2(1/4+7/330+7/900)=1381/2475<0.56$.

\emph{Growth.} Put $k_0=0$, $k_1=1$, $k_2=n$, $k_3=m$, $G_0=F$ and
$G_{\nu+1}=2\Omega^{-2}(E_*+k_\nu)G_\nu
=(D^2-(2z/\Omega)D+2k_\nu/\Omega^2)G_\nu$. The operators $E_*+k_\nu$
commute, and $E_*+k_\nu$ annihilates the term of $F$ of index $k_\nu$
(Step~1 of that case); so $G_4=0$. Also $0\le2k_\nu/\Omega^2\le1$. Let $\mathbf G$ be
the vector of the eight functions $G_\nu$ and $DG_\nu/1.75$
($0\le\nu\le3$), and $|\mathbf G|$ the largest modulus of its entries.
Since
\[
 D\,G_\nu=1.75\cdot\frac{DG_\nu}{1.75},\qquad
 D\,\frac{DG_\nu}{1.75}=\frac{G_{\nu+1}}{1.75}
 +\frac{2z}{\Omega}\cdot\frac{DG_\nu}{1.75}
 -\frac{2k_\nu}{1.75\,\Omega^2}\,G_\nu
\]
and $2/1.75+0.56<1.75$, every entry of $D\mathbf G$ has modulus at most
$1.75|\mathbf G|$ on the disk $|z-z_0|\le7/\Omega$. Along a radius, the
derivative of $\mathbf G$ in $\rho=\Omega|z-z_0|$ is $D\mathbf G$ times a
number of modulus one, and Gronwall's inequality gives $|\mathbf G(z)|\le
e^{1.75\Omega|z-z_0|}|\mathbf G(z_0)|$; so $\|F\|_7\le
e^{12.25}|\mathbf G(z_0)|$.

\emph{Cauchy's estimates.} For $1/2\le r\le7$, Cauchy's estimates on the
disks of radius $1/(2\Omega)$ give $\|Dg\|_{r-1/2}\le2\|g\|_r$ and
$\|D^2g\|_{r-1/2}\le8\|g\|_r$; hence $\|G_{\nu+1}\|_{r-1/2}\le
(8+2\cdot0.56+1)\|G_\nu\|_r\le11\|G_\nu\|_r$. So
$\|G_\nu\|_{2-\nu/2}\le11^\nu\|F\|_2$ for $\nu\le3$, and Cauchy's estimate
on the disk $|z-z_0|\le(2-\nu/2)/\Omega$ gives $|DG_\nu(z_0)|\le
11^\nu\|F\|_2/(2-\nu/2)$. The largest of these eight bounds is the one for
$DG_3(z_0)/1.75$, namely $(2\cdot11^3/1.75)\|F\|_2=(10648/7)\|F\|_2$.
Thus $|\mathbf G(z_0)|<1600\,\|F\|_2$.

\emph{Harnack's inequality.} The function
$\Upsilon=\log(e^{12.25}|\mathbf G(z_0)|/|F|)$ is harmonic and, by the
growth bound, nonnegative on the disk $|z-z_0|\le7/\Omega$. At a point
$z_1$ with $|z_1-z_0|\le2/\Omega$ and $|F(z_1)|=\|F\|_2$ it satisfies
$\Upsilon(z_1)<12.25+\log1600<19.628$. Harnack's inequality gives
$\Upsilon(z_0)\le\frac{7+2}{7-2}\Upsilon(z_1)<35.34$.

\emph{The derivatives of $\log F$.} Let $\log F$ be a branch on
$|z-z_0|<7/\Omega$, and $g=\log(e^{12.25}|\mathbf G(z_0)|)-\log F$, so
that $\Real g=\Upsilon\ge0$. Carath\'eodory's inequality
$|D^\ell g(z_0)|\le2\,\ell!\,\Real g(z_0)/7^\ell$ gives, for
$\mu_\ell=D^\ell\log F(z_0)$,
\[
 |\mu_\ell|\le\frac{\ell!\,\Delta}{7^{\ell-1}}\quad(\ell\ge1),\qquad
 \Delta=\frac{2\Upsilon(z_0)}7<\frac{2\cdot35.34}7<10.1 .
\]
By Fa\`a di Bruno's formula, at $z_0$, $DF/F=\mu_1$,
$D^2F/F=\mu_1^2+\mu_2$, $D^3F/F=\mu_1^3+3\mu_1\mu_2+\mu_3$ and
$D^4F/F=\mu_1^4+6\mu_1^2\mu_2+4\mu_1\mu_3+3\mu_2^2+\mu_4$. So their moduli
are at most $\Delta$, $\Delta^2+\frac27\Delta$,
$\Delta^3+\frac67\Delta^2+\frac6{49}\Delta$ and
$\Delta^4+\frac{12}7\Delta^3+\frac{36}{49}\Delta^2+\frac{24}{343}\Delta$.
Each coefficient of the $\ell$th bound is at most the corresponding
coefficient of $(\Delta+3/7)^\ell$ (binomial theorem). Since
$\Delta+3/7<11$ and $D^\ell F/F=\Omega^{-\ell}F^{(\ell)}/F$, the lemma
follows.
\end{proof}

\begin{lemma}\label{app:tailB:lines}
If $|\Imag z_0|=y_*$, then $|U_j(z_0)|\le4200\,\Omega^4/(j\,(m-n))$, for
$j=n$ and $j=m$.
\end{lemma}

\begin{proof}
For $j\in\{n,m\}$ let $P_j=L_j(1+2z)=1+2(1-1/j)z$ and $\Xi_j=P_{j'}/P_{nm}$;
thus $\Xi_m=\Xi$. The identity of Step~1 and its form with $n$ and $m$
exchanged read
\begin{equation}\label{app:tailB:ident}
 (j'-j)\,\beta_j\psi_j=(1-\Xi_j)(E_*+j')F-\frac{\Xi_j}{j}\,E_*(E_*+j')F .
\end{equation}
\emph{The quotient $\Xi_j$.} The zero $x_*=-1/(2(1-1/n)(1-1/m))$ of $P_{nm}$
satisfies $|x_*|\le1/(1-1/m)\le450/449$. Since
$P_{j'}-P_{nm}=-E_*P_{j'}/j=2(1-1/j')z/j$ and
$P_{nm}=2(1-1/j')(1-1/j)(z-x_*)$, we have $\Xi_j-1=z/((j-1)(z-x_*))$. On
the two lines $|z-x_*|\ge y_*$, so
$|z/(z-x_*)|\le1+|x_*|/y_*\le1+(450/449)(11/7)<2.575$;
with $1/(j-1)\le(225/224)/j$ and $2.575\cdot225/224<2.59$ this gives
$|\Xi_j-1|<5/j$ and $|\Xi_j|<1+5/j\le46/45$.

\emph{The quotients of $F$.} We have $|z_0|/\Omega\le1/4+7/330<0.272$.
Lemma~\ref{app:tailB:deriv}, $E_*^2=\partial^4/4-z\partial^3+(z^2-1)\partial^2+z\partial$
(a direct computation) and $\Omega^2\ge900$ give, at $z_0$,
$|E_*F/F|\le(11\Omega)^2/2+11|z_0|\Omega<(60.5+11\cdot0.272)\Omega^2<64\,\Omega^2$
and
\[
 \Bigl|\frac{E_*^2F}{F}\Bigr|
 \le\Bigl(\frac{11^4}{4}+11^3\cdot0.272+11^2\Bigl(0.272^2+\frac1{900}\Bigr)
 +\frac{11\cdot0.272}{900}\Bigr)\Omega^4<4035\,\Omega^4 ,
\]
where the four terms are $3660.25$, $362.032$, less than $9.087$ and
less than $0.004$.

\emph{Conclusion.} Divide \eqref{app:tailB:ident} by $F$, and use
$E_*(E_*+j')F=E_*^2F+j'E_*F$ and $j'\le m\le\Omega^2/2$. At $z_0$,
\[
 (m-n)|U_j|\le|1-\Xi_j|\Bigl(\Bigl|\frac{E_*F}F\Bigr|+j'\Bigr)
 +\frac{|\Xi_j|}{j}\Bigl(\Bigl|\frac{E_*^2F}F\Bigr|
 +j'\Bigl|\frac{E_*F}F\Bigr|\Bigr)
 \le\frac5j\cdot64.5\,\Omega^2+\frac{46}{45j}(4035+32)\,\Omega^4 ,
\]
which is at most $(322.5/900+46\cdot4067/45)\Omega^4/j<(0.36+4157.38)\Omega^4/j<4200\,\Omega^4/j$.
\end{proof}

\begin{lemma}\label{app:tailB:Ubound}
Inequality~\eqref{eq:Ubound} holds for $j=n$ and for $j=m$.
\end{lemma}

\begin{proof}
Put $\Pi(z)=(1-4iz/\sqrt{2m})^4$; its zero $-i\sqrt{2m}/4$ has imaginary
part at most $-7.5$. Let $s$ run through the zeros of $\psi_j$ in
$[w_0-3,w_0+3]$; they are real and simple. For $z=X+iY$ with $|Y|\le y_*$
and $\Omega=\sqrt{2m+16X^2}$ we have $4y_*/\sqrt{2m}\le14/165$, and
\[
 \Bigl|1-\frac{4iz}{\sqrt{2m}}\Bigr|^2
 =\Bigl(1+\frac{4Y}{\sqrt{2m}}\Bigr)^2+\frac{16X^2}{2m}
 \ge\Bigl(1-\frac{4y_*}{\sqrt{2m}}\Bigr)^2\frac{\Omega^2}{2m},
 \quad\text{so}\quad
 |\Pi(z)|\ge\Bigl(\frac{151}{165}\Bigr)^4\frac{\Omega^4}{4m^2}.
\]
With Lemma~\ref{app:tailB:lines}, on the two lines
\begin{equation}\label{app:tailB:Vlines}
 |U_j/\Pi|\le4\cdot4200\,(165/151)^4\,m^2/(j\,(m-n))<23952\,m^2/(j\,(m-n)) .
\end{equation}

\emph{The strip factors.} For real $s$ put $\zeta=\pi(z-s)/(4y_*)$. If
$|\Imag z|\le y_*$, then $|\Imag\zeta|\le\pi/4$, so $\Real e^{2\zeta}\ge0$
and $|\tanh\zeta|=|e^{2\zeta}-1|/|e^{2\zeta}+1|\le1$, with equality
exactly on the two lines; and $|\tanh\zeta|\to1$ as $|\Real z|\to\infty$,
uniformly. The zeros of $\tanh\zeta$ are the points of $s+4y_*i\mathbb Z$
and its poles have $|\Imag z|\ge2y_*$; so in the strip $|\Imag z|<0.87$
its only zero is the simple zero $s$, and it has no pole.

\emph{The maximum principle.} Hence
$V_j=U_j/(\Pi\prod_s\tanh(\pi(z-s)/(4y_*)))$ is analytic in the strip
$|\Imag z|<0.87$, where $F$ has no zero and $U_j$ vanishes at each $s$.
The rational function $U_j$ is bounded for large $|z|$, since
$\deg\beta_j\psi_j\le\deg F$ if $\beta_j\ne0$ (and $U_j=0$ if
$\beta_j=0$). As $|\Pi|\to\infty$, $V_j\to0$ as $|\Real z|\to\infty$,
uniformly in $|\Imag z|\le y_*$; on the two lines $|V_j|=|U_j/\Pi|$. The
maximum principle on the rectangles $|\Real z|\le X_1$, $|\Imag z|\le y_*$,
with $X_1\to\infty$, and \eqref{app:tailB:Vlines} give
$|V_j|<23952\,m^2/(j(m-n))$ on $|\Imag z|\le y_*$. At $w_0$ we have
$|\Pi(w_0)|=(1+2/m)^2\le(226/225)^2$ and $23952\,(226/225)^2<24166<25000$;
this proves~\eqref{eq:Ubound}.
\end{proof}

\begin{lemma}\label{app:tailB:nodes}
For $j=n$ and $j=m$, let $s$ run through the real zeros of $\psi_j$ in
$[w_0-3,w_0+3]$. Then
$-\log\prod_s|\tanh(\pi(w_0-s)/(4y_*))|>0.608\sqrt{2j-11.25}-0.315$, where
the left side is $+\infty$ if $\psi_j(w_0)=0$.
\end{lemma}

\begin{proof}
Let $\psi_j(w_0)\ne0$. Put $\alpha=\pi/(4y_*)=11\pi/28$,
$\eta=\pi/\sqrt{2j-11.25}\le\pi/\sqrt{438.75}<0.151$ and
$\omega(v)=\log\coth(\alpha v)$ for $v>0$, so that $s$ contributes
$\omega(|w_0-s|)>0$ to the left side. Since
$\omega'(v)=-2\alpha/\sinh(2\alpha v)$ and
$\omega''(v)=4\alpha^2\cosh(2\alpha v)/\sinh^2(2\alpha v)$, the function
$\omega$ is decreasing and convex; and the series of
$\log(1\pm e^{-2\alpha v})$ give
$\omega(v)=2\sum_{l\ \mathrm{odd}}e^{-2\alpha lv}/l$.

\emph{Sturm's theorem.} On $[w_0-3,w_0+3]=[-7/2,5/2]$ the function
$\phi_j=e^{-t^2/2}\psi_j$ satisfies $\phi_j''+(2j+1-t^2)\phi_j=0$ with
$2j+1-t^2\ge2j-11.25=(\pi/\eta)^2$. By Sturm's comparison theorem, applied
to $\phi_j$ and $\sin(\pi(t-t_1)/\eta)$: if
$[t_1,t_1+\eta]\subset[w_0-3,w_0+3]$, then $\psi_j$ has a zero in
$(t_1,t_1+\eta)$ or vanishes at both ends.

\emph{Pairing.} Let $s_1^+<s_2^+<\dots$ be the zeros of $\psi_j$ larger
than $w_0$ and $s_1^->s_2^->\dots$ those smaller than $w_0$; put
$d_k^\pm=|s_k^\pm-w_0|$ and $N=\lfloor3/\eta\rfloor$, so $N\eta>3-\eta$.
Sturm's theorem on $[w_0,w_0+\eta]$ and $[w_0-\eta,w_0]$ gives $d_1^\pm<\eta$, as
$w_0$ is not a zero; on $[s_1^-,s_1^-+\eta]$ it gives $d_1^++d_1^-\le\eta$,
as the first zero after $s_1^-$ is $s_1^+$. If $1\le k<N$ and
$d_k^+\le d_1^++(k-1)\eta$, then $s_k^++\eta<w_0+(k+1)\eta\le w_0+3$, and
Sturm's theorem on $[s_k^+,s_k^++\eta]$ gives $d_{k+1}^+\le d_k^++\eta$;
the same holds on the left. By induction, for $k\le N$ the zeros
$s_k^\pm$ exist and lie in $[w_0-3,w_0+3]$, and $d_k^++d_k^-\le(2k-1)\eta$. By
convexity and monotonicity
$\omega(d_k^+)+\omega(d_k^-)\ge2\omega((k-\frac12)\eta)$; the other zeros
in $[w_0-3,w_0+3]$ contribute positive terms. With the series of $\omega$
and geometric sums, the left side of the lemma is at least
\[
 2\sum_{k=1}^N\omega\bigl((k-\tfrac12)\eta\bigr)
 =2\sum_{l\ \mathrm{odd}}\frac{1-e^{-2\alpha lN\eta}}{l\,\sinh(\alpha l\eta)} .
\]

\emph{Five terms.} All terms are positive; we keep $l=1,3,5,7,9$. For
them $1-e^{-2\alpha lN\eta}\ge1-e^{-2\alpha\cdot2.849}>0.998$, since
$N\eta>3-\eta>2.849$. For $t>0$,
$1/\sinh t\ge1/t-t/6$: for $t^2<6$ compare the series,
$\sinh t/t\le\sum_k(t^2/6)^k$ since $(2k+1)!\ge6^k$; for $t^2\ge6$ the
right side is not positive. With
$\Sigma=1+\frac19+\frac1{25}+\frac1{49}+\frac1{81}=\frac{117469}{99225}>1.18386$,
the left side of the lemma is therefore at least
\[
 2\cdot0.998\Bigl(\frac{\Sigma}{\alpha\eta}-\frac{5\alpha\eta}6\Bigr)
 \ge\frac{2\cdot0.998\,\Sigma}{\alpha\pi}\sqrt{2j-11.25}-\frac{5\alpha\eta}3 .
\]
Here $\alpha<1.2342$ and $\alpha\pi=11\pi^2/28<3.8774$, so
$2\cdot0.998\,\Sigma/(\alpha\pi)>2.36299/3.8774>0.6094>0.608$ and
$5\alpha\eta/3<5\cdot1.2342\cdot0.151/3<0.3107<0.315$.
\end{proof}

\emph{The numbers of Step~3.} Put
$\mathcal D_m(n)=0.608\sqrt{2n-11.25}-0.315-\log(50000\,m^2/(n(m-n)))$
for real $n\in[m/2,m-1]$. Its second derivative
$-0.608\,(2n-11.25)^{-3/2}-n^{-2}-(m-n)^{-2}$ is negative, so its minimum
is at an end. At $n=m/2$ the function is $0.608\sqrt{m-11.25}-0.315-\log200000$, which increases with $m$ and at
$m=450$ exceeds $12.4203-12.2061>0.214$. At $n=m-1$,
$50000\,m/(m-1)\le50000\cdot450/449<50200$ gives
$\mathcal D_m(m-1)\ge0.608\sqrt{2m-13.25}-0.315-\log(50200\,m)$. At
$m=450$ this exceeds $17.7902-16.9331>0.857$, and its derivative
$0.608/\sqrt{2m-13.25}-1/m$ is positive, because
$0.369664\,m^2-2m+13.25$ has a negative discriminant. So
$\mathcal D_m(n)>0$ for all $m\ge450$ and $m/2\le n\le m-1$, with the
smallest margin $\mathcal D_{450}(225)>0.214$.

\subsection{The index pairs \texorpdfstring{$(2,4)$, $(3,4)$, $(4,5)$ and $(5,6)$}{(2,4), (3,4), (4,5) and (5,6)}}\label{app:small}
We prove the bounds for these pairs stated in the paragraph ``The
indices $m\le6$'' of Section~\ref{sec:gap}. They hold for all
$a,b\in\C$, so we may write $F=1+2z+aH_n+bH_m$.

\paragraph{Nodes.}
As in Section~\ref{sec:cubic} put $w=z+1/2$, which does not change
imaginary parts; $F(w_1)$ means the value of $F$ at $z=w_1-1/2$. With
$q_j(w)=H_j(w-1/2)/w$,
\begin{gather}
 F=w\,\bigl(2+a\,q_n(w)+b\,q_m(w)\bigr),\qquad q_2=4w-4-w^{-1},\qquad q_3=8w^2-12w-6+5w^{-1},\label{app:small:eq:F}\\
 q_4=16w^3-32w^2-24w+40+w^{-1},\qquad q_5=32w^4-80w^3-80w^2+200w+10-41w^{-1}.\notag
\end{gather}
For nonzero $w_1\ne w_2$ with sum $S$ and product $p$, the quotient
$(w_1^k-w_2^k)/(w_1-w_2)$ is $1$, $S$, $S^2-p$, $S^3-2pS$ for
$k=1,2,3,4$ and $-1/p$ for $k=-1$, so the divided differences
$[q_j]=(q_j(w_1)-q_j(w_2))/(w_1-w_2)$ are
\begin{equation}\label{app:small:eq:dd}
 \begin{gathered}
 {}[q_2]=4+\tfrac1p,\qquad [q_3]=8S-12-\tfrac5p,\qquad
 [q_4]=16(S^2-p)-32S-24-\tfrac1p,\\
 [q_5]=32(S^3-2pS)-80(S^2-p)-80S+200+\tfrac{41}p .
 \end{gathered}
\end{equation}
Distinct nonzero real $w_1,w_2$ are a \emph{pair of nodes} for $(n,m)$
if $[q_n]=[q_m]=0$. Then $F/w$ takes the same value at $w_1$ and $w_2$
for all $a,b$, by \eqref{app:small:eq:F}. So, by the paragraph
``Equal-value points'' of Section~\ref{sec:gap}, if $F$ has no real
zero, its argument changes between $w_1-1/2$ and $w_2-1/2$ by an odd
multiple of $\pi$ if $w_1w_2<0$ and by an even one if $w_1w_2>0$, and
$F(w_1)/F(w_2)=w_1/w_2$, that is, for the zeros $\omega_j$ of $F$ in
the variable $w$, with multiplicity,
\begin{equation}\label{app:small:eq:prod}
 \prod_{j=1}^N\frac{w_1-\omega_j}{w_2-\omega_j}=\frac{w_1}{w_2}.
\end{equation}

\paragraph{The pair \texorpdfstring{$(2,4)$}{(2,4)}.}
If $b\ne0$, then $F/(16b)=z^4+c_2z^2+c_1z+c_0$ with $c_2=a/(4b)-3$,
$c_1=1/(8b)$ and $c_0=(c_1-c_2)/2-3/4$, so that
\begin{equation}\label{app:small:eq:con}
 4c_0+2c_2-2c_1+3=0 .
\end{equation}
Conversely, a quartic $z^4+c_2z^2+c_1z+c_0$ with $c_1\ne0$ that
satisfies \eqref{app:small:eq:con} is $F/(16b)$ for $b=1/(8c_1)$,
$a=4b(c_2+3)$; its zeros have sum zero.

Put $f(z)=12z^4+16z^3+12z^2-3$. Since $f'(t)=24t(2t^2+2t+1)$ and
$f(0)=-3$, $f$ has two real zeros $-r_1<0<r_2$ and two conjugate
nonreal zeros; let $z_*$ be the one with $\Imag z_*>0$, and
$h_{24}=\Imag z_*$. The values $f(-\frac{27}{40})=\frac{24243}{640000}$,
$f(-\frac23)=-\frac1{27}$, $f(\frac38)=-\frac{237}{1024}$,
$f(\frac25)=\frac{157}{625}$ give $2/3<r_1<27/40$ and $3/8<r_2<2/5$. The
zeros of $f$ have product $-1/4$ and sum $-4/3$, so
$|z_*|^2=1/(4r_1r_2)\in(25/27,1)$ and
$\Real z_*=(r_1-r_2-4/3)/2\in(-8/15,-31/60)$. So
$h_{24}^2=|z_*|^2-(\Real z_*)^2$ lies between
$25/27-64/225=433/675>16/25$ and $1-1/4$: $16/25<h_{24}^2<3/4$ and
$4/5<h_{24}<\sqrt3/2$. For $u\in\C$ the quartic $(z-u)^3(z+3u)$ has
$c_2=-6u^2$, $c_1=8u^3$, $c_0=-3u^4$, and the left side of
\eqref{app:small:eq:con} is $-f(u)$. So $(z-z_*)^3(z+3z_*)$ is $F/(16b)$
for
\begin{equation}\label{app:small:eq:cand24}
 b=1/(64z_*^3),\qquad a=(12-24z_*^2)\,b ,
\end{equation}
and this $F$, with zeros of heights $h_{24}$ and $3h_{24}$, has height
$h_{24}$; so has the polynomial with the conjugate coefficients.

\begin{lemma}\label{app:small:lem:fd}
Let $\mathcal D(z)=4z^2+4z+2$, $\mathcal N(z)=4z^4-4z^2+3$ and, for real
$d$, $f_d(z)=(2z+d)^2\mathcal D(z)-\mathcal N(z)$. If $d\ne0$, then $f_d$
has no zero $z$ with $\Imag z\ge h_{24}$.
\end{lemma}

\begin{proof}
We have $f_0=f$ and $f'=12z\mathcal D$. The zeros $-1/2\pm i/2$ of
$\mathcal D$ have height $1/2<h_{24}$, so $\mathcal R=\mathcal N/\mathcal D$
is analytic for $\Imag z\ge h_{24}$, and there $f_d(z)=0$ exactly when
$\mathcal R(z)=(2z+d)^2$.

\emph{(a) A polynomial on the line.} For real $\rho_1,\rho_2$,
$X=(\rho_1+i\rho_2)^2$ and $y_0>0$, expansion gives
\begin{equation}\label{app:small:eq:sqrt}
 (\Imag X)^2-4y_0^2(\Real X+y_0^2)=4(\rho_2^2-y_0^2)(\rho_1^2+y_0^2).
\end{equation}
Put $v_*=h_{24}^2$ and $z_s=s-1/2+ih_{24}$ for real $s$. By
\eqref{app:small:eq:sqrt} with $X=\mathcal R(z_s)$ and $y_0=2h_{24}$,
\begin{equation}\label{app:small:eq:Delta}
 \Delta(s):=\frac{|\mathcal D(z_s)|^4}{4v_*}\Bigl(16v_*\bigl(\Real\mathcal R(z_s)+4v_*\bigr)
 -\bigl(\Imag\mathcal R(z_s)\bigr)^2\Bigr)
 =\frac{|\mathcal D(z_s)|^4}{v_*}(4v_*-\rho_2^2)(4v_*+\rho_1^2)
\end{equation}
for either square root $\rho_1+i\rho_2$ of $\mathcal R(z_s)$; so
$\Delta(s)=0$ exactly when these roots have imaginary part
$\pm2h_{24}$. As $|\mathcal D|^2\mathcal R=\mathcal N\overline{\mathcal D}$,
$\Delta$ is a polynomial in $s$; up to terms of degree at most one (the display below is used only for $\Delta''$, in (b)), exact
expansion~\cite{records} gives
\begin{align*}
 \Delta(s)={}&768s^{10}-1536s^9+768(8v_*+1)s^8-256(24v_*+1)s^7+32(528v_*^2+120v_*+25)s^6\\
 &-2304v_*(4v_*-1)s^5+16(1344v_*^3+144v_*^2+76v_*+27)s^4\\
 &-16(384v_*^3-336v_*^2-16v_*+11)s^3+(13056v_*^4-3840v_*^3-1504v_*^2-240v_*+99)s^2 .
\end{align*}

\emph{(b) $\Delta''>0$.} The coefficient of $s^k$ in $\Delta''$ is
$(k+2)(k+1)$ times that of $s^{k+2}$ in $\Delta$, and
$16/25<v_*<3/4$. So the coefficients of $s^8$, $s^7$ in $\Delta''$ are
$69120$, $-110592$; those of $s^6$, $s^4$, $s^2$ increase with $v_*$ and
exceed their values at $16/25$, which are above $260000$, $300000$,
$90000$; those of $s^5$, $s^3$ have absolute values at most
$10752\cdot19<205000$ and $46080\cdot\frac34\cdot2<70000$; that of $s$,
$-96\bigl(v_*^2(384v_*-336)+11-16v_*\bigr)$, has absolute value at most
$96(\frac9{16}\cdot90.24+1)<5500$; and the constant one increases (half
its derivative is at least
$52224(\frac{16}{25})^3-11520(\frac34)^2-3008\cdot\frac34-240>0$), so it
is at least its value $1026.3\ldots$ at $16/25$. With $\sigma=|s|$,
\begin{align*}
 \Delta''(s)\ \ge\ {}&\sigma^6(69120\sigma^2-110592\sigma+50000)
 +\sigma^4(210000\sigma^2-205000\sigma+55000)\\
 &+\sigma^2(245000\sigma^2-70000\sigma+6000)+(84000\sigma^2-5500\sigma+900),
\end{align*}
and these quadratics are positive, as $110592^2<4\cdot69120\cdot50000$,
$205000^2<4\cdot210000\cdot55000$, $70000^2<4\cdot245000\cdot6000$ and
$5500^2<4\cdot84000\cdot900$.

\emph{(c) The only zero of $\Delta$.} Put $s_0=\Real z_*+1/2$, so that
$z_{s_0}=z_*$. From $f(z_*)=0$, $\mathcal R=4z^2-f/\mathcal D$ and
$f'=12z\mathcal D$ we get $\mathcal R(z_*)=4z_*^2$ and
$\mathcal R'(z_*)=8z_*-12z_*=-4z_*$. The analytic square root $\rho$ of
$\mathcal R$ near $z_*$ with $\rho(z_*)=2z_*$ has
$\rho'(z_*)=\mathcal R'(z_*)/(2\rho(z_*))=-1$, so $\rho_2(s)=\Imag\rho(z_s)$
has $\rho_2(s_0)=2h_{24}$ and $\rho_2'(s_0)=0$. By
\eqref{app:small:eq:Delta}, near $s_0$ the polynomial $\Delta$ is
$4v_*-\rho_2^2$, which vanishes with its derivative at $s_0$, times a
smooth function. So $\Delta(s_0)=\Delta'(s_0)=0$, and by (b),
$\Delta(s)>0$ for $s\ne s_0$.

\emph{(d) No zero on the line.} If $d$ is real and $f_d(z_s)=0$, then
$2z_s+d$ is a square root of $\mathcal R(z_s)$ with imaginary part
$2h_{24}$. By (a) and (c), $z_s=z_*$, and
$(2z_*+d)^2=\mathcal R(z_*)=4z_*^2$ gives $d=0$ or $d=-4z_*\notin\R$.

\emph{(e) End of the proof.} The leading coefficient of $f_d$ is $12$
for all $d$, so the zeros of $f_d$ depend continuously on $d$, and by
(d) their number in $\Imag z>h_{24}$ is constant for $d>0$ and for
$d<0$. For large $|d|$ it is zero, by Hurwitz's theorem:
$f_d/d^2\to\mathcal D$ and $f_d(dt)/d^4\to4t^2(3t+1)(t+1)$ locally
uniformly, so two zeros of $f_d$ are near $-1/2\pm i/2$, of height
near $1/2$, and the other
two are $dt$ with $t$ near $-1$ and near $-1/3$, real because each is
the only zero in a disk symmetric under conjugation and $f_d$ is real.
\end{proof}

\begin{lemma}\label{app:small:lem:24}
Every polynomial $F=1+2z+aH_2+bH_4$ satisfies
$\Ht(F)\le h_{24}=0.8286\ldots<\sqrt3/2$, with equality exactly for the
polynomial \eqref{app:small:eq:cand24}, whose zeros are
$z_*,z_*,z_*,-3z_*$, and for the one with the conjugate coefficients.
\end{lemma}

\begin{proof}
\emph{(i)} If $b=0$, then $\Ht(F)\le1/2$, as for $(2,3)$ in
Section~\ref{sec:cubic} (``A relation between the zeros''). Put
$\eta=\sup_{a,b\in\C}\Ht(F)$; by \eqref{app:small:eq:cand24},
$\eta\ge h_{24}>4/5$.

\emph{(ii) If $(a',b')\ne(0,0)$, then $G=a'H_2+b'H_4$ has a zero of
height less than $1/2$.} This is clear if $b'=0$. If $b'\ne0$, the
normal form without the term $1+2z$ gives
$G/(16b')=(z^2-X_1)(z^2-X_2)$ with $(X_1-\frac12)(X_2-\frac12)=-\frac12$.
If $X_1-1/2$ is real, so is $X_2-1/2$, with the opposite sign; so one
$X_k$ exceeds $1/2$, and $G$ has a real zero. Otherwise, conjugating $G$ if necessary,
$X_1-\frac12=\varrho_1e^{i\varphi}$ and
$X_2-\frac12=\varrho_2e^{i(\pi-\varphi)}$ with $0<\varphi<\pi$ and
$\varrho_1\varrho_2=\frac12$. Let $y_0$ be the height of $G$, and
suppose $y_0>0$. The
zeros $\pm\sqrt{X_1}$ have $|\Imag|\ge y_0$, so by
\eqref{app:small:eq:sqrt},
$\varrho_1^2\sin^2\varphi-4y_0^2\varrho_1\cos\varphi-4y_0^2(y_0^2+\frac12)\ge0$.
This quadratic in $\varrho_1$ is negative at $0$, so $\varrho_1$ is at
least its positive root
$\lambda(\varphi)=2y_0\bigl(y_0\cos\varphi+\sqrt{y_0^2+\frac12\sin^2\varphi}\,\bigr)/\sin^2\varphi$.
Likewise $\varrho_2\ge\lambda(\pi-\varphi)$, and
$\frac12=\varrho_1\varrho_2\ge\lambda(\varphi)\lambda(\pi-\varphi)
=4y_0^2(y_0^2+\frac12)/\sin^2\varphi\ge4y_0^2(y_0^2+\frac12)$. So
$8y_0^4+4y_0^2-1\le0$, that is, $y_0^2\le(\sqrt3-1)/4<1/4$.

\emph{(iii) $\eta$ is attained.} Let $F_j=1+2z+a_jH_2+b_jH_4$ with
$\Ht(F_j)\to\eta$. If $M_j=\max(|a_j|,|b_j|)$ were unbounded, a
subsequence of $F_j/M_j$ would tend locally uniformly to some
$a'H_2+b'H_4\ne0$, and by (ii) and Hurwitz's theorem $F_j$ would have a
zero of height less than $1/2<\eta$ for large $j$. So a subsequence of
$(a_j,b_j)$ tends to some $(a,b)$; by Hurwitz's theorem each zero of the
limit $F$ (not constant) is a limit of zeros of the $F_j$, so
$\Ht(F)=\eta$. From now on $F$ is any polynomial of the pair with
$\Ht(F)=\eta=y$; by (i), $b\ne0$ and $F$ has degree four. Its
\emph{contacts} are its zeros of height $y$, with multiplicity.

\emph{(iv) At least three contacts.} By \eqref{app:small:eq:F}, a
nonreal zero $\zeta$ of $F$ satisfies, with $\omega=\zeta+1/2$,
$a\,q_2(\omega)+b\,q_4(\omega)=-2$, and if it is double, also
$a\,q_2'(\omega)+b\,q_4'(\omega)=0$, where $q_2'=4+w^{-2}$ and
$q_4'=48w^2-64w-24-w^{-2}$. Suppose that there are at most two contacts.
Move each contact $\zeta$ to $\zeta+i\epsilon\,\Imag\zeta/|\Imag\zeta|$
($\epsilon>0$ small) and solve these equations at the moved contacts
for $(a_\epsilon,b_\epsilon)$; there is a solution that tends to
$(a,b)$. With one simple contact, the row $(q_2(\omega),q_4(\omega))$ is
not zero, as its product with $(a,b)$ is $-2$; solve for a coefficient
whose entry is not zero. With two simple contacts, the two rows are
independent: if not, they are equal (both have product $-2$ with
$(a,b)$), so $[q_2]=[q_4]=0$, and \eqref{app:small:eq:dd} gives
$p=-1/4$ and $16(S^2-2S-1)=0$; then $\omega_1,\omega_2$, the zeros of
$w^2-Sw-1/4$ with $S$ real, are real, but contacts are not. With a double contact, the rows
$(q_2(\omega),q_4(\omega))$ and $(q_2'(\omega),q_4'(\omega))$ are
independent: if not, the second is zero (its product with $(a,b)$ is
$0$), but $q_2'(\omega)=0$ gives $\omega^2=-1/4$, and then
$q_4'(\omega)=-32-64\omega=0$ gives $\omega=-1/2$. For small $\epsilon$,
$F_\epsilon$ has degree four, the moved contacts as zeros of height
$y+\epsilon$ with the same multiplicities, and its other zeros near the
zeros of $F$ of height greater than $y$; so $\Ht(F_\epsilon)>\eta$,
which is impossible.

\emph{(v) The position of the zeros.} The imaginary parts of the four
zeros have sum zero and absolute values at least $y$, and at least three
are $\pm y$. Up to conjugation, one or two are negative. If one is, it
is minus the sum of the others, at most $-3y$, so the others are $y$
and it is $-3y$. If two are, the positive ones and the absolute values
of the negative ones have equal sums, and three of these four numbers
are $y$, so all are. So, after conjugating $F$ if necessary: (A) two
zeros lie on each line $\Imag z=\pm y$, or (B) three lie on $\Imag z=y$
and one on $\Imag z=-3y$.

\emph{(vi) Case (A) is impossible.} Let $\alpha=x+iy$ be the mean of the two
upper zeros; as the zeros have sum zero, they are $\alpha\pm t_1$, $-\alpha\pm t_2$
with real $t_1,t_2$. With $U=t_1^2+t_2^2$ and $V=t_1^2-t_2^2$ (so
$U\ge|V|$), expansion gives $c_2=-2\alpha^2-U$,
$c_1=-2\alpha V$, $c_0=\alpha^4-\alpha^2U+(U^2-V^2)/4$, and \eqref{app:small:eq:con}
becomes $4\alpha^4-4\alpha^2(1+U)+4\alpha V+U^2-V^2-2U+3=0$. Put $\beta=1+U-2x^2+2y^2$,
$X=4x^2$, $Y=4y^2$. The imaginary part of the left side is
$4y(V-2x\beta)$, so $V=2x\beta$; with this and $U=\beta-1+X/2-Y/2$ the
real part is $-X(\beta^2-2\beta+2+Y)+\beta^2-4\beta+6+2Y$. As
$\beta^2-2\beta+2+Y>0$,
\begin{equation}\label{app:small:eq:X}
 X=2+\frac{2-\beta^2}{\beta^2-2\beta+2+Y},\qquad
 1-X=\frac{2\beta-4-Y}{\beta^2-2\beta+2+Y} ,
\end{equation}
and $U\ge|V|=\sqrt X|\beta|$ reads $2\beta+X-Y-2\ge2\sqrt X|\beta|$. Now
$Y>2$, as $y>4/5$, and $X\le2+2/(1+Y)<Y+2$. So $2\beta\ge Y+2-X>0$,
hence $\beta>0$, and $2\beta(1-\sqrt X)\ge Y+2-X>0$, hence $\sqrt X<1$.
By \eqref{app:small:eq:X},
\[
 Y+2-X\le2\beta(1-\sqrt X)=\frac{2\beta(2\beta-4-Y)}{(1+\sqrt X)(\beta^2-2\beta+2+Y)}<\frac4{1+\sqrt X},
\]
because $4(\beta^2-2\beta+2+Y)-2\beta(2\beta-4-Y)=8+4Y+2Y\beta>0$. But
with $\sigma=\sqrt X\in[0,1)$ we have $Y+2-X>4-\sigma^2$ and
$(4-\sigma^2)(1+\sigma)-4=\sigma(4-\sigma-\sigma^2)\ge0$, so
$Y+2-X>4/(1+\sigma)$, a contradiction.

\emph{(vii) In case (B) an upper zero is repeated.} Let $\alpha=x+iy$ be the
mean of the three upper zeros $\alpha+t_k$, with real $t_k$ of sum zero; the
fourth zero is $-3\alpha$. Write $\prod_k(t-t_k)=t^3-\ell_1t-\ell_0$, with
$\ell_1,\ell_0$ real. Then
$F/(16b)=\bigl((z-\alpha)^3-\ell_1(z-\alpha)-\ell_0\bigr)(z+3\alpha)$, and
\eqref{app:small:eq:con} becomes $(12\alpha-2)\ell_0=-f(\alpha)+(12\alpha^2+4\alpha-2)\ell_1$.
As $\Imag \alpha>0$ and $12\alpha^2+4\alpha-2=(12\alpha-2)(\alpha+\frac12)-1$, this is
$\ell_0=-f(\alpha)/(12\alpha-2)+\bigl(\alpha+\frac12-1/(12\alpha-2)\bigr)\ell_1$, where the
coefficient of $\ell_1$ has imaginary part
$y+12y/|12\alpha-2|^2>0$. So its imaginary part determines $\ell_1$, and then
its real part determines $\ell_0$: for each $\alpha$ with $\Imag \alpha>0$ there is
exactly one real pair $(\ell_1(\alpha),\ell_0(\alpha))$, continuous in $\alpha$. If the $t_k$ were distinct, then
$4\ell_1^3-27\ell_0^2>0$ would persist at $\alpha+i\epsilon$ for small
$\epsilon>0$, and the quartic with the zeros $-3(\alpha+i\epsilon)$ and
$\alpha+i\epsilon+t$, for the three real zeros $t$ of
$t^3-\ell_1(\alpha+i\epsilon)t-\ell_0(\alpha+i\epsilon)$, would satisfy
\eqref{app:small:eq:con} and have a coefficient of $z$ near $c_1\ne0$;
so it would be $F_\epsilon/(16b_\epsilon)$ for a polynomial $F_\epsilon$
of the pair, of height $y+\epsilon>\eta$. Hence the upper zeros are
$\alpha+t,\alpha+t,\alpha-2t$ for a real $t$.

\emph{(viii) End of the proof.} Put $z_0=\alpha+t$ and $d=-3t$. The zeros of
$F$ are $z_0,z_0,z_0+d,-3z_0-d$, and expanding
$(z-z_0)^2(z-z_0-d)(z+3z_0+d)$ shows that the left side of
\eqref{app:small:eq:con} is $-f_d(z_0)$. As $\Imag z_0=y\ge h_{24}$,
Lemma~\ref{app:small:lem:fd} gives $d=0$. Then $f(z_0)=0$ and
$\Imag z_0>0$, so $z_0=z_*$, $F/(16b)=(z-z_*)^3(z+3z_*)$, and $a,b$ are
given by \eqref{app:small:eq:cand24}. Hence $\eta=h_{24}$; and every
polynomial of the pair with height $h_{24}$ has height $\eta$, so by
(iv)--(viii) it is \eqref{app:small:eq:cand24} or, if $F$ was conjugated
in (v), the polynomial with the conjugate coefficients.
\end{proof}

\paragraph{The pair \texorpdfstring{$(3,4)$}{(3,4)}.}
Let $t_1<t_2<t_3$ be the zeros of $5t^3+9t^2-45t-25$. For $S=(t_k+3)/2$
and $p=5/(4t_k)$, \eqref{app:small:eq:dd} gives $[q_3]=4t_k-4t_k=0$ and
$[q_4]=\frac4{5t_k}(5t_k^3+9t_k^2-45t_k-25)=0$. So the zeros of
$w^2-Sw+p$, if real, distinct and nonzero, are a pair of nodes for
$(3,4)$. In the variable $z$ they are the zeros $l_k<r_k$ of
$4t_k(z+\frac12)^2-2t_k(t_k+3)(z+\frac12)+5$; put $I_k=[l_k,r_k]$. Sign
changes give the intervals for $t_k$ in the table below, and exact
rational arithmetic~\cite{records} shows that, for every $t$ in the
interval of $t_k$, this quadratic with $t$ in place of $t_k$ changes
sign on the intervals given for $l_k$ and $r_k$, which therefore
contain them:
\begin{center}\small
\begin{tabular}{@{}llll@{}}
\toprule
$k$ & $10^{12}\,t_k$ & $l_k$ & $r_k$\\\midrule
1 & $(-3815393485570,-3815393485569)$ & $(-1.311446,-1.311445)$ & $(-0.096252,-0.096251)$\\
2 & $(-517404417703,-517404417702)$ & $(-1.553003,-1.553002)$ & $(1.794300,1.794301)$\\
3 & $(2532797903271,2532797903272)$ & $(-0.308319,-0.308318)$ & $(2.074717,2.074718)$\\\bottomrule
\end{tabular}
\end{center}
So the $l_k,r_k$ are real, distinct and not $-1/2$; and $-1/2$ lies in
$I_1$ and $I_2$ and to the left of $I_3$;
$|I_1|<1.215195<10/7$ and $|I_3|<2.383037$, so
$|I_3|^2<300/49=12(5/7)^2$. Let $\theta_k$ be the signed angle $\theta$
of Section~\ref{sec:gap} for $I_k$. The right side of \eqref{eq:cot}
increases with $(x-\mu)^2$, and at $x=\mu$ it is
$(y^2-s^2)/(2|y|s)$, which increases with $|y|$; so at a point of height at
least $y_0$ the angle $\theta_I$ of an interval $I$ of half-length
$\varsigma$ satisfies
$\cot|\theta_I|\ge(y_0^2-\varsigma^2)/(2y_0\varsigma)=\cot\bigl(2\arctan(\varsigma/y_0)\bigr)$.
As $|I_1|/(2y_0)<1$ and $|I_3|/(2y_0)<\sqrt3$ for $y_0=5/7$, we get
$|\theta_1|<\pi/2$ and $|\theta_3|<2\pi/3$ at every point of height at
least $5/7$.

\begin{lemma}\label{app:small:lem:34}
Every polynomial $F=1+2z+aH_3+bH_4$ satisfies $\Ht(F)<5/7$.
\end{lemma}

\begin{proof}
If $b=0$, then $F$ is a trinomial or has a real zero, and
$\Ht(F)\le K<5/7$ by Schmeisser's theorem~\cite{gs}. Let $b\ne0$, and
suppose that every zero of $F$ has height at least $5/7$. Then $F$ has
degree four and no real zero. As $F/(16b)=z^4+\frac a{2b}z^3-3z^2+\dots$,
the two zeros of $F''$ have product $-1/2$. If the four zeros of $F$
lay in one half-plane $\pm\Imag z\ge5/7$, then by the Gauss--Lucas
theorem, applied twice, so would the zeros of $F''$, and their product
would have modulus at least $25/49>1/2$.

The sum $\sum_j\theta_k(z_j)$ over the zeros $z_j$ of $F$ is the change
of the argument of $F$ along $I_k$ (Section~\ref{sec:gap}). As $-1/2$
lies in $I_1$ and $I_2$ but not in $I_3$, it is an odd multiple of $\pi$
for $k=1,2$ and an even one for $k=3$, by the paragraph ``Nodes''. With
two zeros on each side of the real axis, $|\theta_1|<\pi/2$ would put $\sum_j\theta_1(z_j)$ in $(-\pi,\pi)$. So, conjugating $F$ if
necessary, $z_1,z_2,z_3$ are upper and $z_4$ is lower. Each $\theta_k$
lies in $(0,\pi)$ at upper points and in $(-\pi,0)$ at lower ones, so
$\sum_j\theta_1(z_j)$ and $\sum_j\theta_2(z_j)$ lie in $(-\pi,3\pi)$ and
both equal $\pi$; as $|\theta_3|<2\pi/3$, $\sum_j\theta_3(z_j)$
lies in $(-2\pi/3,2\pi)$ and equals $0$. Hence $g_{34}=5\theta_1-4\theta_2+2\theta_3$
satisfies $\sum_jg_{34}(z_j)=\pi$.

\emph{Claim: $-\pi+\arctan\frac1{14}<g_{34}(z)<\arctan\frac1{44}$ for
$\Imag z\ge5/7$.} Let $I_k^+\supset I_k$ and $I_k^-\subset I_k$ be the
intervals formed by the outer and by the inner ends of the intervals in
the table. For $\Imag z>0$
the angle $\theta_I(z)$ is the integral of a positive function over
$I$, so it increases with $I$, and $g^-\le g_{34}\le g^+$ for
$g^\pm=5\theta_{I_1^\pm}-4\theta_{I_2^\mp}+2\theta_{I_3^\pm}$. For
$I=[l,r]$ and real $x$ put $Z_I(x)=(x-r+\frac57i)(x-l-\frac57i)$; at
$z=x+\frac57i$ this is $(z-r)\overline{(z-l)}$, whose argument is
$\theta_I(z)$. So
$Z^\pm=Z_{I_1^\pm}^5\,\overline{Z_{I_2^\mp}}^{\,4}\,Z_{I_3^\pm}^2$ is a
monic polynomial of degree $22$ in $x$ with argument $g^\pm(x+\frac57i)$
modulo $2\pi$. Exact rational arithmetic~\cite{records} shows that the
real polynomials $\Real Z^+-44\,\Imag Z^+$ and $\Real Z^--14\,\Imag Z^-$
have no real zero (Sturm counts) and are positive at $x=0$, so they are
positive. As
$\Real Z^+-44\Imag Z^+=-\sqrt{1937}\,|Z^+|\sin(g^+-\arctan\frac1{44})$,
and $g^+$ is continuous on the line $\Imag z=5/7$ and tends to $0$ at
both ends, $g^+-\arctan\frac1{44}$ stays in $(-\pi,0)$ there, and so
does its supremum on the line; in the same way $g^-$ and its infimum on
the line exceed $\arctan\frac1{14}-\pi$. Each $\theta_I$ is harmonic for $\Imag z>0$, continuous
on $\Imag z\ge5/7$ and tends to zero at infinity, so the maximum
principle on large half-disks, as in the proof of
Lemma~\ref{lem:third}, extends both bounds to $\Imag z\ge5/7$.

As $g_{34}(z_4)=-g_{34}(\bar z_4)$, the claim gives
$\sum_jg_{34}(z_j)<3\arctan\frac1{44}+\pi-\arctan\frac1{14}<\pi$, against
$\sum_jg_{34}(z_j)=\pi$. The last inequality holds as these angles lie in
$(0,\pi/2)$ and $\tan(3\arctan\frac1{44})=(3\cdot44^2-1)/(44^3-3\cdot44)$
$=5807/85052<1/14$, since $14\cdot5807=81298$.
\end{proof}

\paragraph{The pair \texorpdfstring{$(4,5)$}{(4,5)}.}
By \eqref{app:small:eq:dd},
$[q_5]+41[q_4]=16\bigl(2S^3+36S^2-87S-49-4(S+9)p\bigr)$. So for
$S\ne-9$, $[q_4]=[q_5]=0$ exactly when $p=(2S^3+36S^2-87S-49)/(4S+36)$
and, for this $p$, $p\,[q_4]=4(S^6+14S^5-111S^4+228S^3-143S^2-6S+41)/(S+9)^2$
vanishes. The sextic changes
sign on $(-20.1032178007,-20.1032178006)$ and on $(2.910004,2.910005)$;
let $S_1$, $S_2$ be zeros there and $p_1,p_2$ the corresponding $p$,
which are not zero because $S+9$ and $2S^3+36S^2-87S-49$ do not vanish
on these intervals. Let $\alpha_i<\beta_i$ be the zeros of
$w^2-S_iw+p_i$. Exact rational arithmetic~\cite{records} shows that, for
every $S$ in the interval of $S_i$, the quadratic
$(4S+36)(w^2-Sw)+2S^3+36S^2-87S-49$ changes sign on each of the
following intervals of $w$; so $(\alpha_1,\beta_1)$, $(\alpha_2,\beta_2)$
are pairs of nodes for $(4,5)$, and
\begin{equation}\label{app:small:eq:nodes45}
 -20.11<\alpha_1<-20.09,\quad -\tfrac1{125000}<\beta_1<0,\quad
 0.43<\alpha_2<0.45,\quad 2.46<\beta_2<2.48 .
\end{equation}

\begin{lemma}\label{app:small:lem:45}
Every polynomial $F=1+2z+aH_4+bH_5$ satisfies $\Ht(F)<17/20$.
\end{lemma}

\begin{proof}
Put $y_0=17/20$ and
$\mathcal K(w)=(w-\alpha_1)^2(w-\alpha_2)/\bigl((w-\beta_1)^2(w-\beta_2)\bigr)$.
Suppose that every zero of $F$ has height at least $y_0$. Then $F$ has
no real zero; let $\omega_1,\dots,\omega_N$, $N\le5$, be its zeros in
the variable $w$. By \eqref{app:small:eq:prod} for the two pairs of
nodes, the first one twice, and by \eqref{app:small:eq:nodes45},
$\prod_j|\mathcal K(\omega_j)|=|\alpha_1/\beta_1|^2|\alpha_2/\beta_2|
>(20\cdot125000)^2\cdot0.43/2.48>(20\cdot125000)^2/6>240^5$. As $240>1$
and $N\le5$, it is enough to show that $|\mathcal K(w)|<240$ for
$|\Imag w|\ge y_0$.

Let $\mathcal K_0(w)=(w+20.10)^2(w-0.44)/\bigl(w^2(w-2.47)\bigr)$. On the
line $w=x+iy_0$, the inequality $|\mathcal K_0|<225$ is the positivity
of the sextic
$225^2(x^2+y_0^2)^2((x-2.47)^2+y_0^2)-((x+20.10)^2+y_0^2)^2((x-0.44)^2+y_0^2)$,
with leading coefficient $225^2-1$. Exact rational
arithmetic~\cite{records} shows that it has no real zero (a Sturm
count); it is positive at $x=0$. As $\mathcal K_0$ has only real poles
and tends to one at infinity, its modulus on the line is bounded by a
number less than $225$, and the maximum modulus principle on large
half-disks gives $|\mathcal K_0|<225$ for $\Imag w\ge y_0$, and by
symmetry for $\Imag w\le-y_0$. For real $\mu,\mu'$ and
$|\Imag w|\ge y_0$ we have
$|w-\mu|/|w-\mu'|\le1+|\mu-\mu'|/|w-\mu'|\le1+|\mu-\mu'|/y_0$. By
\eqref{app:small:eq:nodes45}, $|\alpha_1+20.10|$, $|\alpha_2-0.44|$,
$|\beta_2-2.47|<0.01=y_0/85$ and $|\beta_1|<1/125000$. Applying the bound
to the factors $|w-\alpha_1|/|w+20.10|$ (twice), $|w-\alpha_2|/|w-0.44|$,
$|w-2.47|/|w-\beta_2|$ and $|w|/|w-\beta_1|$ (twice) of
$|\mathcal K/\mathcal K_0|$ gives
$|\mathcal K(w)|<225(86/85)^4(1+1/106250)^2=235.78\ldots<240$ for
$|\Imag w|\ge y_0$.
\end{proof}

\paragraph{The pair \texorpdfstring{$(5,6)$}{(5,6)}.}
Let $w^2-Sw+p$ have distinct nonzero real zeros $w_1,w_2$, and let
$r_l+s_lw$ be the remainder of $H_l(w-1/2)$ on division by it. Then
$q_l(w_k)=r_l/w_k+s_l$, so $[q_l]=-r_l/p$, and $w_1,w_2$ are a pair of
nodes for $(5,6)$ exactly when $r_5=r_6=0$. Division gives
\begin{align*}
 r_5&=(64S-80)p^2-(32S^3-80S^2-80S+200)p-41,\\
 r_6&=-64p^3+(192S^2-384S-240)p^2-(64S^4-192S^3-240S^2+800S+60)p+31 .
\end{align*}
Let
$\mathcal T(S)=82S^{10}-830S^9+2765S^8-1580S^7-9965S^6+21026S^5-14945S^4+11860S^3-18445S^2+7740S+2592$
and
$p(S)=(-205S^3+635S^2-255S-225)/(32S^6-240S^5+600S^4-540S^3+180S^2-532S+540)$.
Exact arithmetic~\cite{records} shows that the denominator of $p(S)$ is
prime to $\mathcal T$, and that $r_5(S,p(S))$ and $r_6(S,p(S))$, times
the second and the third power of this denominator, are polynomials
divisible by $\mathcal T$. So at a real zero $S$ of $\mathcal T$ the
zeros of $w^2-Sw+p(S)$, if real, distinct and nonzero, are a pair of
nodes for $(5,6)$. For each row of the table below, exact rational
arithmetic~\cite{records} shows that $\mathcal T$ has a zero $S_i$
within $2\cdot10^{-6}$ of $S_i^0$, and that, for every $S$ in a narrow
interval about $S_i$ on which the denominator of $p$ keeps one sign, the
quadratic $w^2-Sw+p(S)$ times this denominator changes sign on the
intervals of radius $2\cdot10^{-6}$ about $\alpha_i^0$ and $\beta_i^0$.
This gives five pairs of nodes $\alpha_i<\beta_i$ with
$|\alpha_i-\alpha_i^0|,|\beta_i-\beta_i^0|<2\cdot10^{-6}$.
\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
$i$ & $1$ & $2$ & $3$ & $4$ & $5$\\\midrule
$10^6S_i^0$ & $-2124505$ & $1102130$ & $1596804$ & $1828872$ & $2688410$\\
$10^6\alpha_i^0$ & $-2048845$ & $-1805569$ & $-626158$ & $-555650$ & $360845$\\
$10^6\beta_i^0$ & $-75660$ & $2907699$ & $2222962$ & $2384521$ & $2327565$\\
$k_i$ & $2$ & $-2$ & $-3$ & $4$ & $1$\\\bottomrule
\end{tabular}
\end{center}

\begin{lemma}\label{app:small:lem:56}
Every polynomial $F=1+2z+aH_5+bH_6$ satisfies $\Ht(F)<43/50$.
\end{lemma}

\begin{proof}
Put $y_0=43/50$. With $k_i$ from the table, let $\gamma_i,\delta_i$ be
$\alpha_i,\beta_i$ if $k_i>0$ and $\beta_i,\alpha_i$ if $k_i<0$, define
$\gamma_i^0,\delta_i^0$ in the same way, and put
$\mathcal K(w)=\prod_{i=1}^5\bigl((w-\alpha_i)/(w-\beta_i)\bigr)^{k_i}
=\prod_i\bigl((w-\gamma_i)/(w-\delta_i)\bigr)^{|k_i|}$. Suppose that
every zero of $F$ has height at least $y_0$. Then $F$ has no real zero;
let $\omega_1,\dots,\omega_N$, $N\le6$, be its zeros in the variable
$w$. Raising \eqref{app:small:eq:prod} for the $i$th pair to the power
$k_i$, multiplying, and using
$|\gamma_i/\delta_i|>(10^6|\gamma_i^0|-2)/(10^6|\delta_i^0|+2)$, we get
$\prod_j|\mathcal K(\omega_j)|=\prod_i|\gamma_i/\delta_i|^{|k_i|}
>38.8>(181/100)^6=35.16\ldots$, the product of the rational lower bounds
being $38.89\ldots$. As $181/100>1$ and $N\le6$, it is enough to show
that $|\mathcal K(w)|<181/100$ for $|\Imag w|\ge y_0$.

Let
$\mathcal K_0=\prod_i\bigl((w-\gamma_i^0)/(w-\delta_i^0)\bigr)^{|k_i|}$.
On the line $w=x+iy_0$ the inequality $|\mathcal K_0|<9/5$ is the
positivity of
$81\prod_i((x-\delta_i^0)^2+y_0^2)^{|k_i|}-25\prod_i((x-\gamma_i^0)^2+y_0^2)^{|k_i|}$,
a polynomial of degree $24$ (as $\sum_i|k_i|=12$) with leading
coefficient $56$. Exact rational arithmetic~\cite{records} shows that it
has no real zero (a Sturm count); it is positive at $x=0$. As in the
proof of Lemma~\ref{app:small:lem:45}, $|\mathcal K_0|<9/5$ for
$|\Imag w|\ge y_0$, and each of the $24$ factors
$(w-\gamma_i)/(w-\gamma_i^0)$ and $(w-\delta_i^0)/(w-\delta_i)$ of
$\mathcal K/\mathcal K_0$, counted with the exponents $|k_i|$, has
modulus at most $1+2\cdot10^{-6}/y_0=1+1/430000$ there. Hence
$|\mathcal K(w)|<\frac95(1+1/430000)^{24}=1.80010\ldots<181/100$ for
$|\Imag w|\ge y_0$.
\end{proof}

\subsection{The pair \texorpdfstring{$(2,5)$}{(2,5)}}\label{app:p25}
This part proves the statements of the paragraph on $(2,5)$ in
Section~\ref{sec:gap}, with its $S$, $X$, $s_*$ and $\theta_*$. Let
$I_*=[X-s_*,X+s_*]$, let $\theta_{I_*}$ be the signed angle $\theta$ of the
paragraph ``Equal-value points'' for $I_*$, and put
$Z_\pm=\tfrac12\bigl(S\pm\sqrt{S^2+1}\bigr)$, so that $X\pm s_*=Z_\pm-\tfrac12$.

\begin{lemma}\label{app:p25:25}
Let $F=1+2z+aH_2+bH_5$ with $a,b\in\C$.
(a) $0<S<0.21$, $-1/2<X<0$ (so $|X|<1/2$), $1/2<s_*<0.511$ and
$Z_-<0<Z_+$.
(b) The endpoints $X\pm s_*$ of $I_*$ are equal-value points for $(2,5)$.
(c) If $b\ne0$, then $F$ has a zero in the open strip $|\Imag z|<0.87$.
\end{lemma}

\begin{proof}
(a) The cubic $2S^3-5S^2-4S+1$ takes the values $1$, $-0.041978$ and
$-9/32$ at $S=0$, $0.21$ and $1/4$. Its derivative $6S^2-10S-4$ is convex
and equals $-4$ at $0$ and $-49/8$ at $1/4$, so it is negative on
$[0,1/4]$. Hence the cubic has exactly one zero in $(0,1/4)$, and it lies
in $(0,0.21)$. So $-1/2<X<0$ and
$1/4<s_*^2=(1+S^2)/4<1.0441/4<0.511^2$; finally $Z_+Z_-=-1/4$ and
$Z_+>Z_-$.

(b) In the notation of Appendix~\ref{app:small}
($q_j(w)=H_j(w-1/2)/w$), $Z_\pm$ have sum $S$ and product $p=-1/4$, and
\eqref{app:small:eq:dd} gives $[q_2]=4-4=0$ and
$[q_5]=32(S^3+\tfrac S2)-80(S^2+\tfrac14)-80S+200-164=16(2S^3-5S^2-4S+1)=0$.
So $Z_\pm$ are a pair of nodes for $(2,5)$, and $X\pm s_*$ are
equal-value points.

(c) \emph{Step 1: the angles.} Suppose that $b\ne0$ and that $F$ has no
zero in the strip. Let $z_1,\dots,z_5$ be the zeros of $F$, counted with
multiplicity, and put $\theta_k=|\theta_{I_*}(z_k)|$; then
$|\Imag z_k|\ge0.87$. As $H_5=32z^5-160z^3+120z$ and $1+2z+aH_2$ has
degree at most two, $F/(32b)=z^5-5z^3+\cdots$, and therefore
\begin{equation}\label{app:p25:moments25}
 \sum_{k=1}^5z_k=0,\qquad \sum_{k=1}^5z_k^2=0^2-2\cdot(-5)=10 .
\end{equation}
As $F$ has no real zero, (a), (b) and the paragraph ``Equal-value
points'' show that $\sum_k\theta_{I_*}(z_k)$ is an odd multiple of $\pi$. Replacing $a,b$ by
$\bar a,\bar b$ conjugates the zeros and negates the angles, so we may
assume that
\begin{equation}\label{app:p25:sum25}
 \sum_{k=1}^5\theta_{I_*}(z_k)\ge\pi .
\end{equation}
The quotient $(y^2-s^2)/(2ys)$ increases with $y>0$ and decreases with
$s>0$. So \eqref{eq:cot}, with $(x-\mu)^2\ge0$, and (a) give
$\cot\theta_k\ge(0.87^2-s_*^2)/(1.74\,s_*)>(0.7569-0.511^2)/(1.74\cdot0.511)>5/9$,
that is,
\begin{equation}\label{app:p25:thetastar}
 \theta_k<\theta_*<\pi/2\qquad(k=1,\dots,5).
\end{equation}
As $\theta_{I_*}(z_k)$ has the sign of $\Imag z_k$ and $2\theta_*<\pi$,
at least three zeros are upper; by \eqref{app:p25:moments25} not all
five are.

\emph{Step 2: three upper angles with sum greater than $\pi$.} If exactly three zeros are upper, their angles have such a sum by
\eqref{app:p25:sum25}. Otherwise let $z_1,\dots,z_4$ be upper and $z_5$
lower, and put $\Sigma_*=\sum_{k\le4}(\Imag z_k)^2$. By
\eqref{app:p25:moments25}, $|\Imag z_5|=\sum_{k\le4}\Imag z_k$, so
$(\Imag z_5)^2\ge\Sigma_*$. Let $\mathbf x,\mathbf y\in\R^5$ be the
vectors of the real and of the imaginary parts of $z_1,\dots,z_5$. By
\eqref{app:p25:moments25}, $\mathbf x$ and $\mathbf y$ are orthogonal to
$\mathbf 1=(1,\dots,1)$ and to each other, and
$|\mathbf x|^2=10+|\mathbf y|^2=10+\Sigma_*+(\Imag z_5)^2$. Hence
$\Real z_5=\mathbf x\cdot\mathbf p$, where $\mathbf p$ is the orthogonal
projection of $(0,0,0,0,1)$ onto the orthogonal complement of $\mathbf 1$
and $\mathbf y$, and
$|\mathbf p|^2=\tfrac45-(\Imag z_5)^2/|\mathbf y|^2$. By the
Cauchy--Schwarz inequality and $(\Imag z_5)^2\ge|\mathbf y|^2/2$,
\begin{equation}\label{app:p25:proj}
 (\Real z_5)^2\le|\mathbf x|^2|\mathbf p|^2
 =10\Bigl(\frac45-\frac{(\Imag z_5)^2}{|\mathbf y|^2}\Bigr)
 +\frac{4\Sigma_*-(\Imag z_5)^2}5\le3+\frac35\Sigma_* .
\end{equation}
By \eqref{eq:cot},
$2s_*|\Imag z_k|\cot\theta_k=(\Real z_k-X)^2+(\Imag z_k)^2-s_*^2$ for
every $k$. We add these identities for $k\le4$, subtract the one for
$k=5$ times the weights $\Imag z_k/|\Imag z_5|$ $(k\le4)$, which have sum
one, and insert
$\sum_{k\le4}\Real z_k=-\Real z_5$ and
$\sum_{k\le4}(\Real z_k)^2=|\mathbf x|^2-(\Real z_5)^2$. This gives
\[
 \sum_{k=1}^4 2s_*\Imag z_k\,(\cot\theta_k-\cot\theta_5)
 =10+2\Sigma_*-2(\Real z_5)^2+4X\Real z_5+3X^2-3s_*^2 .
\]
By \eqref{app:p25:proj}, $|X|<1/2$ and $2\sqrt v\le2+v/2$ $(v\ge0)$, the
right side is at least
$4+\tfrac45\Sigma_*-2\sqrt{3+\tfrac35\Sigma_*}-3s_*^2\ge\tfrac12+\tfrac12\Sigma_*-3s_*^2$.
This is positive, since $\Sigma_*\ge4\cdot0.87^2$, $s_*<0.511$ and
$\tfrac12+1.5138-0.7834>0$. So $\theta_k<\theta_5$ for some $k\le4$,
and by \eqref{app:p25:sum25} the other three upper angles have sum
greater than $\pi$.

\emph{Step 3: a rectangle.} Let $z_1,z_2,z_3$ be upper zeros as in Step~2,
and $z_4,z_5$ the other two zeros. As $\theta_1+\theta_2+\theta_3>\pi$,
\eqref{app:p25:thetastar} gives $\theta_j>\pi-2\theta_*>0$ for $j\le3$.
Since
$\cot(\pi-2\theta_*)=(1-\cot^2\theta_*)/(2\cot\theta_*)=(1-25/81)/(10/9)=28/45$,
\eqref{eq:cot} gives
$(\Real z_j-X)^2<s_*^2+\tfrac{56}{45}s_*\Imag z_j-(\Imag z_j)^2$ for
$j\le3$. The right side increases with $s_*$, and, as
$\tfrac{56}{45}\cdot0.511<0.64<1.74$, it decreases with $\Imag z_j\ge0.87$.
At $s_*=0.511$ it is less than $0.0575<0.28^2$ at $\Imag z_j=0.87$ and
negative at $\Imag z_j=1$. With $|X|<1/2$ this gives
\begin{equation}\label{app:p25:rect}
 |\Real z_j|<\tfrac45,\qquad 0.87\le\Imag z_j<1\qquad(j=1,2,3).
\end{equation}

\emph{Step 4: the other two zeros are lower.} By \eqref{app:p25:moments25},
$\Delta_*=(z_4-z_5)^2=2(z_4^2+z_5^2)-(z_4+z_5)^2
=20-2(z_1^2+z_2^2+z_3^2)-(z_1+z_2+z_3)^2$. By \eqref{app:p25:rect},
$\Real(z_j^2)\le(\Real z_j)^2<16/25$ and
$|\Imag(z_j^2)|=2|\Real z_j|\Imag z_j<8/5$ for $j\le3$, while
$\Real\bigl((z_1+z_2+z_3)^2\bigr)<(12/5)^2$ and
$\bigl|\Imag\bigl((z_1+z_2+z_3)^2\bigr)\bigr|<2\cdot\frac{12}5\cdot3$. Hence
$\Real\Delta_*>20-6\cdot\frac{16}{25}-\frac{144}{25}=10.4$ and
$|\Imag\Delta_*|<6\cdot\frac85+\frac{72}5=24$. So
$(\Real(z_4-z_5))^2\ge\Real\Delta_*>10$ and
$|\Imag(z_4-z_5)|=|\Imag\Delta_*|/(2|\Real(z_4-z_5)|)<24/(2\sqrt{10})<4$.
If one of $z_4,z_5$ were upper, the other would be the only lower zero,
and by \eqref{app:p25:moments25} its height would be the sum of the
imaginary parts of the four upper zeros, at least $4\cdot0.87$; then
$|\Imag(z_4-z_5)|\ge5\cdot0.87>4$. So $z_4$ and $z_5$ are lower.

\emph{Step 5: the lower angles.} By \eqref{app:p25:moments25} and
\eqref{app:p25:rect}, $|\Imag z_4|+|\Imag z_5|=\Imag(z_1+z_2+z_3)<3$, so
$0.87\le|\Imag z_k|<2.13$ for $k=4,5$, and
$\sum_k(\Imag z_k)^2<3+2.13\,(|\Imag z_4|+|\Imag z_5|)<3+2.13\cdot3=9.39$.
The real part of \eqref{app:p25:moments25} gives
$\sum_k(\Real z_k)^2=10+\sum_k(\Imag z_k)^2<20$, so
$|\Real z_k-X|<\sqrt{20}+\tfrac12<5$. By \eqref{eq:cot}, $s_*>1/2$ and
$|\Imag z_k|\ge0.87$,
$\cot\theta_k<(25+2.13^2)/(2\cdot\frac12\cdot0.87)<34<35$, that is,
$\theta_k>\arctan\frac1{35}$.

\emph{Step 6: the contradiction.} By \eqref{app:p25:thetastar} and Step~5,
the sum in \eqref{app:p25:sum25} is
$\theta_1+\theta_2+\theta_3-\theta_4-\theta_5<3\theta_*-2\arctan\frac1{35}$.
As $\tan\theta_*=9/5>\sqrt3$, the angle $3\theta_*-\pi$ lies in
$(0,\pi/2)$, as $2\arctan\frac1{35}$ does, and by the triple-angle formula
its tangent is
$\bigl(3\cdot\frac95-(\frac95)^3\bigr)/\bigl(1-3(\frac95)^2\bigr)
=\frac{27}{545}<\frac1{20}<\frac{35}{612}=\frac{2/35}{1-1/35^2}
=\tan\bigl(2\arctan\frac1{35}\bigr)$.
So the sum is less than $\pi$, contrary to \eqref{app:p25:sum25}.
\end{proof}

\ifexpanded %

\subsection{The pair \texorpdfstring{$(3,5)$}{(3,5)}: steps of Section~\ref{sec:quintic}}\label{app:sec4}
This part proves the steps of Section~\ref{sec:quintic} that the text
does not prove. We use the notation of these two places. In
Lemmas~\ref{app:sec4:roots}--\ref{app:sec4:lower} the interval
$I=[\nu_1,\nu_2]$, its midpoint $m_I$, its half-length $s_I$, the angle
$\theta_I$ and $M=\operatorname{arccot}(13/50)$ are as in
Section~\ref{sec:quintic}. Since $m_I=(\nu_1+\nu_2)/2$ and
$s_I=(\nu_2-\nu_1)/2$, the intervals of Lemma~\ref{lem:nodes} give
\begin{equation}\label{app:sec4:mIsI}
 -0.927<m_I<-0.926,\qquad 0.6685<s_I<0.6695,\qquad s_I^2<0.4489 .
\end{equation}
At a nonreal point $x+iy$ the angle $|\theta_I(x+iy)|$ lies in
$(0,\pi)$, and the cotangent formula of the proof of
Lemma~\ref{lem:split} reads
\begin{equation}\label{app:sec4:cot}
 \cot|\theta_I(x+iy)|=\frac{(x-m_I)^2+y^2-s_I^2}{2|y|\,s_I} .
\end{equation}
For fixed $s>0$ the function $y\mapsto(y^2-s^2)/(2ys)=(y/s-s/y)/2$
increases on $y>0$. For fixed $y>0$ it decreases in $s>0$. Hence
\eqref{app:sec4:cot} gives, for every point $z$ with $|\Imag z|\ge y>0$,
\begin{equation}\label{app:sec4:anglebound}
 \cot|\theta_I(z)|\ \ge\ \frac{y^2-s_I^2}{2y\,s_I} .
\end{equation}
Formulas \eqref{app:sec4:cot} and \eqref{app:sec4:anglebound} hold for
every bounded real interval, with its midpoint and half-length in place
of $m_I$ and $s_I$. The function $\cot$ decreases on $(0,\pi)$; we use
this without further mention.

\begin{lemma}\label{app:sec4:roots}
Let $P$ be a quintic of height at least $0.87$ with three upper zeros
$z_1,z_2,z_3$ and two lower zeros $z_4,z_5$. Then
\[
 |z_1|^2+|z_2|^2+|z_3|^2<14,\qquad
 \sum_{k=1}^5|z_k|^2<\frac{350}9,\qquad
 |z_k|^2<\frac{280}9<5.6^2\quad(k=1,\dots,5).
\]
\end{lemma}

\begin{proof}
\emph{Each upper zero.} Put $\theta_j=\theta_I(z_j)$ for $j=1,2,3$. The
proof of Lemma~\ref{lem:split} shows that $|\theta_I(z_k)|<M$ for all
five zeros and that $\theta_1+\theta_2+\theta_3\ge\pi$. Hence
\begin{equation}\label{app:sec4:thetarange}
 \pi-2M<\theta_j<M<\frac\pi2\qquad(j=1,2,3).
\end{equation}
So $\cot\theta_j>0$ and $\csc\theta_j>0$. By the proof of
Lemma~\ref{lem:split}, $z_j$ lies on the circle with center
$m_I+is_I\cot\theta_j$ and radius $s_I\csc\theta_j$. So
$|z_j|\le\sqrt{m_I^2+s_I^2\cot^2\theta_j}+s_I\csc\theta_j$, and
\eqref{app:sec4:mIsI} gives
\begin{equation}\label{app:sec4:rho}
 |z_j|<\varrho(\theta_j),\qquad
 \varrho(\theta)=\sqrt{0.93^2+0.67^2\cot^2\theta}+0.67\csc\theta .
\end{equation}

\emph{Convexity.} On $(0,\pi/2)$ the functions $\cot$ and $\csc$ are
positive, decreasing and convex, since $\cot''=2\cot\cdot\csc^2$ and
$\csc''=\csc\cdot(\cot^2+\csc^2)$. The function
$v\mapsto\sqrt{0.93^2+0.67^2v^2}$ is convex and increasing for $v\ge0$.
Hence $\varrho$ is positive, decreasing and convex on $(0,\pi/2)$. So is
$\varrho^2$, because $v\mapsto v^2$ is convex and increasing for $v\ge0$.
We have $3M>\pi$, since $\cot M=13/50<1/\sqrt3=\cot(\pi/3)$. The
interval $[\pi-2M,M]$ has length $3M-\pi$. On it the convex function
$\varrho^2$ lies below its chord:
\[
 \varrho(\theta)^2\le\varrho(M)^2+\frac{M-\theta}{3M-\pi}
 \bigl(\varrho(\pi-2M)^2-\varrho(M)^2\bigr)\qquad(\pi-2M\le\theta\le M).
\]
The bracket is nonnegative, because $\varrho$ decreases. Apply this to
$\theta_1,\theta_2,\theta_3$ and add. The numbers $M-\theta_j$ have sum
$3M-(\theta_1+\theta_2+\theta_3)\le3M-\pi$. With \eqref{app:sec4:rho}
this gives
\begin{equation}\label{app:sec4:Tchord}
 |z_1|^2+|z_2|^2+|z_3|^2<\varrho(\pi-2M)^2+2\varrho(M)^2 .
\end{equation}

\emph{The two values.} Since $\cot M=13/50$, the double-angle formulas
give
\[
 \cot(\pi-2M)=\frac{1-\cot^2M}{2\cot M}=\frac{1-(13/50)^2}{26/50}
 =\frac{2331}{1300},\qquad
 \csc(\pi-2M)=\frac{1+\cot^2M}{2\cot M}=\frac{2669}{1300}.
\]
Also $0.93^2+0.67^2(13/50)^2=0.89524564<0.947^2$ and
$\csc^2M=1+(13/50)^2=2669/2500<1.04^2$. Hence
\[
 \varrho(M)<0.947+0.67\cdot1.04=1.6438<1.65 .
\]
Next, $0.93^2+0.67^2(2331/1300)^2<2.3082<1.52^2$ and
$0.67\cdot2669/1300<1.3756$. Hence
\[
 \varrho(\pi-2M)<1.52+1.3756=2.8956<2.92 .
\]
Put $\Sigma_+=|z_1|^2+|z_2|^2+|z_3|^2$. By \eqref{app:sec4:Tchord},
\begin{equation}\label{app:sec4:Tbound}
 \Sigma_+<2.92^2+2\cdot1.65^2=13.9714<14 .
\end{equation}

\emph{The lower zeros.} Let $\mu=(z_1+z_2+z_3)/3$ be the mean of the
upper zeros; thus $3\mu=U$, with $U$ as in the proof of
Lemma~\ref{lem:split}. Each upper zero has imaginary part at least
$0.87$, so $|\mu|\ge\Imag\mu\ge0.87$. Put
\[
 \Sigma_0=\sum_{j=1}^3|z_j-\mu|^2,\qquad
 \Sigma_2=\sum_{j=1}^3(z_j-\mu)^2,\qquad
 \Pi=\prod_{j=1}^3(z_j-\mu).
\]
The three numbers $z_j-\mu$ have sum zero. Expanding
$|z_j|^2=|\mu+(z_j-\mu)|^2$ therefore gives $\Sigma_+=3|\mu|^2+\Sigma_0$.
In particular
\begin{equation}\label{app:sec4:Sigma0}
 \Sigma_0=\Sigma_+-3|\mu|^2\ge0 .
\end{equation}
Clearly $|\Sigma_2|\le\Sigma_0$. The inequality between the geometric and
the arithmetic mean of the three numbers $|z_j-\mu|^2$ gives
$|\Pi|\le(\Sigma_0/3)^{3/2}$. By \eqref{app:sec4:Tbound},
$\Sigma_0\le\Sigma_+<14<27\cdot0.87^2\le27|\mu|^2$, so
$(\Sigma_0/3)^{1/2}<3|\mu|$. Hence
\begin{equation}\label{app:sec4:Pibound}
 |\Sigma_2|\le\Sigma_0,\qquad |\Pi|\le|\mu|\,\Sigma_0 .
\end{equation}
By \eqref{eq:powersums}, $z_4+z_5=-3\mu$ and $z_1^3+\dots+z_5^3=0$. The
sum of the cubes of three numbers with sum zero is three times their
product. So
\[
 z_1^3+z_2^3+z_3^3=\sum_{j=1}^3\bigl(\mu+(z_j-\mu)\bigr)^3
 =3\mu^3+3\mu\Sigma_2+3\Pi .
\]
Also
\[
 z_4^3+z_5^3=(z_4+z_5)^3-3z_4z_5(z_4+z_5)=-27\mu^3+9\mu\,z_4z_5 .
\]
The two sums add up to zero, and $\mu\ne0$. This gives
\[
 z_4z_5=\frac83\mu^2-\frac13\Sigma_2-\frac{\Pi}{3\mu},\qquad
 (z_4-z_5)^2=(z_4+z_5)^2-4z_4z_5=-\frac53\mu^2+\frac43\Sigma_2
 +\frac{4\Pi}{3\mu} .
\]
By \eqref{app:sec4:Pibound},
$|z_4-z_5|^2\le\frac53|\mu|^2+\frac83\Sigma_0$. The parallelogram
identity gives
\[
 |z_4|^2+|z_5|^2=\tfrac12\bigl(|z_4+z_5|^2+|z_4-z_5|^2\bigr)
 \le\tfrac{16}3|\mu|^2+\tfrac43\Sigma_0 .
\]
By \eqref{app:sec4:Sigma0}, $3|\mu|^2\le\Sigma_+$. Hence, with
\eqref{app:sec4:Tbound},
\[
 \sum_{k=1}^5|z_k|^2\le\Sigma_++\tfrac{16}3|\mu|^2
 +\tfrac43\bigl(\Sigma_+-3|\mu|^2\bigr)
 =\tfrac73\Sigma_++\tfrac43|\mu|^2\le\tfrac{25}9\Sigma_+<\tfrac{350}9 .
\]

\emph{Each zero.} By \eqref{eq:powersums}, $z_k=-\sum_{j\ne k}z_j$. The
Cauchy--Schwarz inequality gives $|z_k|^2\le4\sum_{j\ne k}|z_j|^2$, that
is, $5|z_k|^2\le4\sum_{j=1}^5|z_j|^2<1400/9$. So
$|z_k|^2<280/9<31.36=5.6^2$.
\end{proof}

\begin{lemma}\label{app:sec4:pair}
Let $P$ be a quintic of height $y\ge0.87$ with three upper zeros. Let
$x+\sqrt q+iy$ and $x-\sqrt q+iy$, with $x$ real and $q\ge0$, be two
upper contacts of $P$, counted with multiplicity; for $q=0$ this means
one contact of multiplicity at least two. Then
\[
 (x-m_I)^2<3s_I^2-y^2,\qquad q<3s_I^2-y^2<0.591 ,
\]
which is \eqref{eq:pairangle}. Moreover $y^2<3s_I^2<1.35$ and
$-1.70<x<-0.15$.
\end{lemma}

\begin{proof}
\emph{An angle bound.} Put $M_y=2\arctan(s_I/y)$ and
$\Delta=y^2-s_I^2$. By \eqref{app:sec4:mIsI}, $\Delta>0$. The formula for
the cotangent of a double angle gives
$\cot M_y=(1-s_I^2/y^2)/(2s_I/y)=\Delta/(2ys_I)>0$. Every
zero of $P$ has height at least $y$. So \eqref{app:sec4:anglebound} gives
\begin{equation}\label{app:sec4:My}
 |\theta_I(z_k)|\le M_y<\frac\pi2\qquad(k=1,\dots,5).
\end{equation}
Let $\theta_1$ and $\theta_2$ be the angles $\theta_I$ at the two
contacts, and $\theta_3$ the angle $\theta_I$ at the third upper zero,
all counted with multiplicity. As in the proof of
Lemma~\ref{lem:split}, $\sum_k\theta_I(z_k)\ge\pi$. The two lower zeros
contribute negative terms, so $\theta_1+\theta_2+\theta_3>\pi$. With
\eqref{app:sec4:My} this gives
\[
 \pi-M_y<\theta_1+\theta_2\le2M_y<\pi .
\]
Hence
\begin{equation}\label{app:sec4:cotsum}
 \cot(\theta_1+\theta_2)<\cot(\pi-M_y)=-\cot M_y=-\frac{\Delta}{2s_Iy} .
\end{equation}

\emph{The inequality in polynomial form.} Put $t_1=(x-m_I)^2$ and
$t_2=q$. By \eqref{app:sec4:cot},
\[
 \cot\theta_1=\frac{t_1+t_2+\Delta+2(x-m_I)\sqrt q}{2s_Iy},\qquad
 \cot\theta_2=\frac{t_1+t_2+\Delta-2(x-m_I)\sqrt q}{2s_Iy}.
\]
Thus $\cot\theta_1+\cot\theta_2=(t_1+t_2+\Delta)/(s_Iy)>0$ and
$4s_I^2y^2\cot\theta_1\cot\theta_2=(t_1+t_2+\Delta)^2-4t_1t_2$. We
multiply \eqref{app:sec4:cotsum} by the positive number
$4s_I^2y^2(\cot\theta_1+\cot\theta_2)$, and we use
$\cot(\theta_1+\theta_2)=(\cot\theta_1\cot\theta_2-1)/(\cot\theta_1+\cot\theta_2)$.
This gives
\[
 (t_1+t_2+\Delta)^2-4t_1t_2-4s_I^2y^2<-2\Delta\,(t_1+t_2+\Delta),
\]
that is,
\begin{equation}\label{app:sec4:Upsilon}
 \Upsilon(t_1,t_2)<0,\qquad\text{where}\quad
 \Upsilon(t_1,t_2)=(t_1-t_2)^2+4\Delta(t_1+t_2)+3\Delta^2-4s_I^2y^2 .
\end{equation}
We need two facts:
\begin{equation}\label{app:sec4:twofacts}
 \Delta^2+4s_I^2y^2=(y^2+s_I^2)^2,\qquad y^2+s_I^2<4\Delta .
\end{equation}
The first is an identity. The second says $5s_I^2<3y^2$. It holds, since
$5s_I^2<5\cdot0.4489=2.2445$ by \eqref{app:sec4:mIsI} and
$3y^2\ge3\cdot0.7569=2.2707$.

\emph{Solving the inequality.} Let $t_1,t_2\ge0$ satisfy
\eqref{app:sec4:Upsilon}. For fixed $t_2$, $\Upsilon$ is a quadratic
polynomial in $t_1$ with leading coefficient $1$; its derivative in
$t_1$ is $2(t_1-t_2)+4\Delta$. Suppose first that $t_2>2\Delta$. Then
the least value of $\Upsilon(\cdot,t_2)$ on $t_1\ge0$ is taken at
$t_1=t_2-2\Delta$, and by \eqref{app:sec4:twofacts}
\[
 \Upsilon(t_2-2\Delta,t_2)=8\Delta t_2-\Delta^2-4s_I^2y^2
 =8\Delta t_2-(y^2+s_I^2)^2 .
\]
So $8\Delta t_2<(y^2+s_I^2)^2<16\Delta^2$, that is, $t_2<2\Delta$. This
is a contradiction. Hence $t_2\le2\Delta$. Then the derivative is at
least $4\Delta-2t_2\ge0$ for $t_1\ge0$, and by \eqref{app:sec4:twofacts}
\[
 0>\Upsilon(t_1,t_2)\ge\Upsilon(0,t_2)=(t_2+2\Delta)^2-\Delta^2-4s_I^2y^2
 =(t_2+2\Delta)^2-(y^2+s_I^2)^2 .
\]
So $t_2+2\Delta<y^2+s_I^2$, that is, $t_2<3s_I^2-y^2$. The polynomial
$\Upsilon$ is symmetric in $t_1$ and $t_2$, so also $t_1<3s_I^2-y^2$.
Finally, by \eqref{app:sec4:mIsI},
\[
 3s_I^2-y^2<3\cdot0.4489-0.7569=0.5898<0.591 .
\]

\emph{Consequences.} Since $q\ge0$, we get $y^2<3s_I^2<1.3467<1.35$.
Also $|x-m_I|<\sqrt{0.591}<0.77$, and \eqref{app:sec4:mIsI} gives
$-1.697<x<-0.156$.
\end{proof}

\begin{lemma}\label{app:sec4:lower}
Let $P$ be a quintic of height $y\ge0.87$ whose three upper zeros are
all contacts. As in the proof of Lemma~\ref{lem:contacts}, write the
upper zeros $\mu+\varepsilon_j$ $(j=1,2,3)$ and the lower zeros
$-\tfrac32\mu\pm\omega$: here $\mu$ is the mean of the upper zeros, so
that $\Imag\mu=y$, the $\varepsilon_j$ are real with sum zero, and
$|\Imag\omega|\le y/2$. Write $\mu=\mu_1+iy$ and
$\omega=\omega_1+i\omega_2$ with $\mu_1,\omega_1,\omega_2$ real. Then
\[
 \mu_1^2+\Bigl(\omega_1+\frac{\omega_2}y\,\mu_1\Bigr)^2<1.03,\qquad
 \Bigl(-\tfrac32\mu_1\pm\omega_1\Bigr)^2<5.15 .
\]
In particular the real parts $-\tfrac32\Real\mu\pm\Real\omega$ of both
lower zeros lie in $(-3,3)$.
\end{lemma}

\begin{proof}
Put $\Sigma_2=\varepsilon_1^2+\varepsilon_2^2+\varepsilon_3^2$. (Here
$z_j-\mu=\varepsilon_j$ for the upper zeros, so this is the $\Sigma_2$ of
the proof of Lemma~\ref{app:sec4:roots}.)

\emph{A bound for $\Sigma_2$.} Number the $\varepsilon_j$ so that
$\varepsilon_1\le\varepsilon_2\le\varepsilon_3$. The upper zeros
$\mu+\varepsilon_1$ and $\mu+\varepsilon_3$ are contacts of the form
$x\pm\sqrt q+iy$, with $x=\mu_1+(\varepsilon_1+\varepsilon_3)/2$ and
$2\sqrt q=\varepsilon_3-\varepsilon_1$. By Lemma~\ref{app:sec4:pair},
$(\varepsilon_3-\varepsilon_1)^2=4q<4(3s_I^2-y^2)$. The two gaps
$\varepsilon_2-\varepsilon_1$ and $\varepsilon_3-\varepsilon_2$ are
nonnegative and have sum $\varepsilon_3-\varepsilon_1$, so their squares
have sum at most $(\varepsilon_3-\varepsilon_1)^2$. Since
$\varepsilon_1+\varepsilon_2+\varepsilon_3=0$,
\[
 (\varepsilon_1-\varepsilon_2)^2+(\varepsilon_1-\varepsilon_3)^2
 +(\varepsilon_2-\varepsilon_3)^2=3\Sigma_2 .
\]
Hence $3\Sigma_2\le2(\varepsilon_3-\varepsilon_1)^2$, and
\begin{equation}\label{app:sec4:Sigma2}
 \Sigma_2<\tfrac83\,(3s_I^2-y^2) .
\end{equation}

\emph{The imaginary part of the cubic relation.} The proof of
Lemma~\ref{lem:contacts} gives
\[
 \varepsilon_1\varepsilon_2\varepsilon_3
 =\tfrac54\mu^3+3\mu\omega^2-\mu\,\Sigma_2 ,
\]
and the left side is real. Now $\Imag\mu^3=3\mu_1^2y-y^3$,
$\Imag(\mu\omega^2)=y(\omega_1^2-\omega_2^2)+2\mu_1\omega_1\omega_2$ and
$\Imag(\mu\Sigma_2)=y\Sigma_2$. So the imaginary part of the right side
vanishes:
\[
 \tfrac54(3\mu_1^2y-y^3)+3y(\omega_1^2-\omega_2^2)
 +6\mu_1\omega_1\omega_2-y\Sigma_2=0 .
\]
We divide by $3y$ and complete the square in $\omega_1$:
\begin{equation}\label{app:sec4:square}
 \Bigl(\omega_1+\frac{\omega_2}y\,\mu_1\Bigr)^2
 =\frac{\Sigma_2}3-\frac5{12}\bigl(3\mu_1^2-y^2\bigr)
 +\frac{\omega_2^2}{y^2}\bigl(\mu_1^2+y^2\bigr).
\end{equation}

\emph{The bound $1.03$.} Add $\mu_1^2$ to both sides of
\eqref{app:sec4:square}. On the right, the coefficient of $\mu_1^2$
becomes $\omega_2^2/y^2-1/4\le0$, and the coefficient of $y^2$ is
$5/12+\omega_2^2/y^2\le2/3$, because $\omega_2^2\le y^2/4$. With
\eqref{app:sec4:Sigma2}, \eqref{app:sec4:mIsI} and $y^2\ge0.7569$ we get
\[
 \mu_1^2+\Bigl(\omega_1+\frac{\omega_2}y\,\mu_1\Bigr)^2
 \le\frac{\Sigma_2}3+\frac23y^2
 <\frac83s_I^2-\frac29y^2
 <\frac83\cdot0.4489-\frac29\cdot0.7569<1.0289<1.03 .
\]

\emph{The lower real parts.} We have
\[
 -\tfrac32\mu_1\pm\omega_1
 =\pm\Bigl(\omega_1+\frac{\omega_2}y\,\mu_1\Bigr)
 -\Bigl(\tfrac32\pm\frac{\omega_2}y\Bigr)\mu_1 ,
 \qquad \Bigl|\tfrac32\pm\frac{\omega_2}y\Bigr|\le2 .
\]
The Cauchy--Schwarz inequality in $\R^2$ gives
$(-\tfrac32\mu_1\pm\omega_1)^2<(1+2^2)\cdot1.03=5.15<9$.
\end{proof}

\fi %

\ifexpanded %

\section{An algebraic description of the second height}\label{sec:algebraic}
The double contact $r=x+iy$ and the simple contact $\zeta=s-iy$ of
Section~\ref{sec:quintic} satisfy $\zeta=-r+d$ with $d=x+s$ real (this
$d$ is not that of Lemma~\ref{lem:peak}). Set
$Q^*(r,d)=L(r)\,Q(r,-r+d)$, with $L,Q$ as in
Section~\ref{sec:quintic}. It has real coefficients and degree five in
$r$. For a quintic with such contacts, $r$ is a root of $Q^*(\cdot,d)$,
and so is $\bar r$, since $d$ and the coefficients are real.
Compute
\[
 \Delta(d,T)=\left.
 \frac{\operatorname{Res}_r(Q^*(r,d),Q^*(r+v,d))}{v^5}
 \right|_{v^2=-4T}.
\]
Here $\bar r=r+v$ with $v=-2i\,\Imag r$, so that $v^2=-4T$ with
$T=(\Imag r)^2$ (not the operator $T$ of Section~\ref{sec:exist}). An
overall nonzero scalar is immaterial. Over the roots $\rho_i$ of
$Q^*(\cdot,d)$ the resultant is a constant times
$\prod_{i,j}(\rho_i-\rho_j+v)$; the factors with $i=j$ give $v^5$, and
those for $(i,j)$ and $(j,i)$ multiply to $v^2-(\rho_i-\rho_j)^2$. So
the quotient is a polynomial in $v^2$. At the extremal point the
derivative $\gamma_r(r_0,0)$ of the simple contact with respect to $r$
is real and positive (proof of Lemma~\ref{lem:peak}), so
$d=\gamma(r,0)+r$ is a nonsingular local coordinate. Along
real $d$ the contacts remain on opposite lines at a common height
$\Imag r(d)$, and this height is largest at the extremal point, by
Section~\ref{sec:quintic}. So $T$ is stationary there. Since
$\Delta(d,T(d))=0$ along this curve, differentiation gives
$\Delta=\partial_d\Delta=0$ at the extremal point. Form
$\operatorname{Res}_d(\Delta,\partial_d\Delta)$. Exact factorization and
Sturm counts~\cite{records} give a single irreducible factor having a zero in
$[7569/10000,81/100]$, of degree 57 with exactly one zero there.
This construction and interval identify $h_0^2$. The field norm of
that root, which is $-a_0/a_{57}$ for the factor $\sum_ka_kT^k$, is
negative~\cite{records}. So the root is not a square in the number
field that it generates, and $h_0$ has degree 114. The full coefficient arrays and independent
resultant checks accompany the proof records~\cite{records}.

\fi %

\end{document}